\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}
\let\stitle\parttitle
\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}

\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}
\newcommand{\pfs}{\par\noindent\textit{Proof sketch.}\ \ignorespaces}
\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\figcaption}[2]{\par\vspace{2pt}{\small\bd{Figure #1.}\enspace #2\par}\vspace{5pt}}
\newcommand{\fig}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering #2\par}\vspace{7pt}%
  {\small\bd{Figure #1.}\enspace #3\par}\end{minipage}\par\addvspace{9pt}}
\newcommand{\tabcap}[2]{\par\nobreak\vspace{2pt}{\small\bd{Table #1.}\enspace #2\par}\vspace{5pt}}
\newenvironment{leantable}[1][Lean name]{\par\addvspace{6pt}\noindent\begin{minipage}{\linewidth}\centering\small
  \renewcommand{\arraystretch}{1.12}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.77\linewidth}@{\hspace{4mm}}l@{}}\toprule
  {\sffamily\bfseries #1}&{\sffamily\bfseries In this paper}\\\midrule}{\bottomrule\end{tabular}\end{minipage}\par\addvspace{8pt}}
\newcommand{\notebox}[2]{\par\addvspace{4pt}\begingroup\setlength{\fboxsep}{6pt}\noindent
  \colorbox{#1}{\parbox{\dimexpr\linewidth-2\fboxsep}{\small #2}}\endgroup\par\addvspace{4pt}}

\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Counting independent transversals at twice the maximum degree},pdfsubject={Lower bounds for the number of independent transversals, with Lean verification and computer-assisted proofs},pdfkeywords={independent transversals, counting, maximum degree, Lean, Mathlib, computer-assisted proof}}
\field{GRAPH THEORY}\version{Version 13}\paperdate{24 December 2026}
\shorttitle{Counting independent transversals}
\footlinks{\hyperref[sec:1]{Results and status}\slashsep\hyperref[sec:D]{Lean}}
\newcommand{\IT}{\operatorname{IT}}
\newcommand{\SL}{\textcolor{jade}{\sffamily\bfseries Lean}}

\newcommand{\RP}{4}\newcommand{\densefig}{5.1}\newcommand{\FR}{6}\newcommand{\FRA}{A}\newcommand{\FRfig}{6.1}
\begin{document}
\papertitle[25]{Counting independent transversals\\at twice the maximum degree}{Directed by Sinity. Proofs, Lean code, computations and text by AI systems. No human mathematical review.}
{\small
\lead{Abstract.}
Take $n$ rows of $2d$ labels and a graph on the labels in which every label has at most $d$ neighbours. An independent transversal chooses one label from every row with no two chosen labels adjacent. Buys, Kang and Ozeki
conjectured that there are always at least $2d^n$. We prove at least $(d/10)^n$ in general, which for $d\ge197$ is more than the known bound (Section~1), and the sharp bound $2d^n$ for several large classes of graphs: if the conflicts lie in $n$ pieces of $2d$ labels, placed anywhere, each contained in a $d$-regular graph on its labels; if
the strongly linked groups of rows form a forest; if one row is arbitrary and the others form a forest or separate groups of three; if every label has few neighbours in each single row; and for at most seven rows. The general bound and all these cases are verified in Lean. A table in Section~1 gives the status of each theorem. The case $d=2$ is treated in a separate paper.\par}

\stitle{1}{Introduction}

Choose one representative from each of $n$ groups of $2d$ people, where some
pairs refuse to serve together and nobody refuses more than $d$ others. Haxell's theorem \cite{H01} says that a compatible committee always
exists, and $2d$ is the smallest group size that guarantees this. How many
committees are there?

Let $G$ be a graph of maximum degree at most $d$ whose vertex set
is divided into $n$ parts of size $2d$. We call the parts
\emph{rows} and their vertices \emph{labels}. An \emph{independent
transversal} chooses one label in every row with no two chosen labels
adjacent. Edges inside a row never matter, and we discard them. Write $\IT(G)$
for the number of independent transversals. The following was conjectured by Buys, Kang and Ozeki \cite{BKO}; this form is from \cite{CHKW}.

\lead{Conjecture (\cite{CHKW}, Conjecture 4).}
\emph{$\IT(G)\ge 2d^n$.}

\noindent\begin{minipage}[c]{.49\linewidth}\setlength{\parskip}{4pt}
The bound would be sharp. Arrange the rows in a cycle and split each row into
two halves of size $d$, one facing each neighbouring row. Join every pair of
facing halves completely (Figure~1.1). A chosen label ``points'' to the
neighbour its half faces, and two labels pointing at each other conflict, so
all choices point clockwise or all point anticlockwise. That gives exactly
$2d^n$ independent transversals for $n\ge3$.
\end{minipage}\hfill
\begin{minipage}[c]{.46\linewidth}\centering
\begin{tikzpicture}[scale=.80]
\def\R{2.6}
\foreach \i in {0,...,5}{\begin{scope}[rotate={90-60*\i}]
  \fill[jade!25,rounded corners=4pt] (\R-.64,-.84) rectangle (\R+.64,-.04);
  \fill[thinrule!45,rounded corners=4pt] (\R-.64,.04) rectangle (\R+.64,.84);
  \coordinate (r\i a) at (\R+.34,-.46);\coordinate (r\i b) at (\R-.34,-.46);
  \coordinate (r\i c) at (\R+.34,.46);\coordinate (r\i e) at (\R-.34,.46);
\end{scope}}
\foreach \i in {0,...,5}{\pgfmathtruncatemacro{\j}{mod(\i+1,6)}
  \foreach \u in {a,b}{\foreach \v in {c,e}{\draw[muted,line width=.6pt] (r\i\u)--(r\j\v);}}}
\foreach \i in {0,...,5}{
  \foreach \n in {b,c,e}{\draw[ink,fill=white,line width=.8pt] (r\i\n) circle (3.2pt);}
  \fill[clay] (r\i a) circle (4.2pt);}
\draw[-{Stealth[length=6pt]},clay,line width=.9pt] (150:1.3) arc (150:-90:1.3);
\node[font=\sffamily\small,color=muted,align=center] at (0,0) {$n=6$, $d=2$\\[1pt]$2d^n=128$};
\end{tikzpicture}
\end{minipage}\par\vspace{5pt}
\figcaption{1.1}{The ring for $n=6$, $d=2$. Each row is split into a half facing its clockwise neighbour (dark) and a half facing its anticlockwise neighbour (light); facing halves are joined completely. The solid labels form one of the $2d^n$ independent transversals: every choice points clockwise.}

Cames van Batenburg, Haxell, Kang and Wdowinski \cite{CHKW}
gave the ring as an example with equality \cite[Example 17]{CHKW}. They conjectured that it is the only one for $n\ge3$, and proved both conjectures for $n=3$. They also proved the general lower bound
$(2d)^{n(1/2-1/(4d-2))}$. The conjecture is open.

This paper proves a weaker bound for all graphs, and the conjectured bound under conditions on the pattern of conflicts. The conflicts may be confined to pieces of $2d$ labels, each contained in a $d$-regular graph or with one of two other properties (Section~4). The strong links between rows may form a forest (Section~5), also with one arbitrary row added (Section~6). All links may be weak (Section~7). Section~8 treats four special shapes and the removal of rows, and Section~9 at most seven rows.

\subsection*{1.1\quad Results and their status}

Every result in Table~1.1, and also Theorem~E.1, is proved in Lean: the Lean kernel has verified them, with an axiom report (Appendix~D).

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright}p{0.62\linewidth}>{\raggedright}p{0.15\linewidth}>{\raggedright\arraybackslash}p{0.15\linewidth}@{}}
\toprule
\textsf{\textbf{Statement}} & \textsf{\textbf{Where}} & \textsf{\textbf{Status}}\\
\midrule
$\IT(G)\ge2^{n+1}$ for $d=2$ and all $n$; for $n\ge3$ equality only for the ring & paper \cite{SR} & \SL\\
\midrule
$\IT(G)\ge(d/10)^n$ for all graphs, also in every component of the reconfiguration graph & Thms.~3.1, 3.2 & \SL\\
every label lies in at least $(d/14000)^{n-1}$ of them; a version for shorter rows & Thm.~3.3 & \SL\\
\midrule
\multicolumn{3}{@{}l}{\textsf{\textbf{The sharp bound $\IT(G)\ge2d^n$ holds in the following cases, for all $n$}}}\\
the conflicts lie in $n$ pieces of $2d$ labels, each contained in a $d$-regular graph & Thm.~4.1 & \SL\\
the groups of rows joined by dense links form a forest & Thm.~5.1 & \SL\\
all rows but two have $d$ labels with the same neighbours, and no two of these halves are completely joined & Thm.~5.4 & \SL\\
one row is arbitrary, and the others contract to trees and groups of at most three rows & Thm.~6.2 & \SL\\
the same, if rows may also be merged along dense links, under conditions on the link or on the arbitrary row (Table~6.1) & Thm.~6.6 & \SL\\
every label has at most $\delta d$ neighbours in each other row & Thm.~7.1 & \SL\\
the same between groups of at most $k<n$ rows, each with the forest structure of Theorem~5.1; $\delta$ depends on $k$ & Thm.~7.3 & \SL\\
every row has $d$ labels such that these are independent & Thm.~8.1 & \SL\\
in all but seven rows the neighbourhoods are nested within two halves & Thm.~8.4 & \SL\\
neighbours of a label in different rows are adjacent & Thm.~8.5 & \SL\\
every row is linked to at most two others; average degree at most $d$ in each row & Thm.~8.7 & \SL\\
rows can be removed one at a time, each blocked in at most $d$ labels, such that the bound holds for the components of the rest & Thm.~8.8 & \SL\\
\midrule
$\IT(G)\ge2d^n$ for $n=4,5,6,7$; equality only for the ring & Thm.~9.1 & \SL\\
$N_xN_y\ge d^{2n-2}$ for labels in different rows, $n\le4$ & Thm.~6.4 & \SL\\
base $4d/e$, up to a factor close to $1$, if the average degree is at most $d$ in every row and all links are weak; it is best possible & Thm.~7.2 & \SL\\
a label that extends in fewer than $d^{n-1}$ ways & Thm.~10.1 & \SL\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{1.1}{The results. The Lean proofs for $d=2$ and of Theorems~4.1, 6.2, 6.4, 6.6, 8.4 and~9.1 contain numbers or certificates that were found by computer; the kernel of Lean checks them.}

The general bound has the right exponent $n$ with an absolute constant; for rows of $2d$ labels, earlier bounds that hold for all $n$ and $d$ have an exponent of about $n/2$. The bound of \cite[Theorem~3]{CHKW} quoted above is the larger one for $d\le196$, and ours for $d\ge197$, whatever $n$ is. For $d\le10$ ours says no more than Haxell's theorem. For rows of $4d$ labels a bound with exponent $n$ was known (Section~3). If no label has more than $\lambda d$ neighbours in any single row, for a small absolute constant $\lambda>0$, a bound $(c'd)^n$ with an unspecified $c'>0$ follows from known tools: random halving of the rows, the Lov\'asz local lemma and a theorem of Loh and Sudakov \cite[Theorem~1.1]{LS}. Theorem~3.1 needs no such condition, and its constant is explicit. The base $d/10$ is still far from $d$.

\lead{What was known.} Parts of the table are due to others. science-prince proved, in writing, the case of Theorem~5.1 without dense links, most of the case of Theorem~6.2 in which the other rows form a forest, and Theorem~8.7 for maximum degree at most $d$. BeiningWu proved the case of Theorem~8.5 in which every label has neighbours in at most one other row. For $n=4$ and $n=5$ the bound of Theorem~9.1 is due to BeiningWu and the case of equality to science-prince. The example in Theorem~10.1 is due to hjamet. Each section gives the references and compares the results.

The classes overlap. The ring, for example, satisfies the hypotheses of Theorems~4.1, 8.1, 8.5 and~8.7. What seems hardest are graphs with links of middle strength in patterns with many cycles.

\stitle{2}{Setting}

Throughout, $G$ has rows $V_1,\dots,V_n$ of $2d$ labels and maximum degree at
most $d$, with edges inside rows discarded; this only weakens the degree
hypothesis. In Lean the rows are \lean{Fin n} and the labels
\lean{Fin n}${}\times{}$\lean{Fin (2*d)}. The statements in the catalogue's terms use the
definitions \lean{degree} and \lean{transversalCount} copied verbatim from the
Left to Solve formalization \cite{LTS} of the conjecture.

A \emph{state} chooses at most one label in some of the rows. A label is
\emph{free} at a state if it has no chosen neighbour. Writing a free label into
its row replaces the previous choice there. A family of states is
\emph{closed} if it is stable under all such writes. The full independent
transversals reachable from one of them by single writes form a closed family,
as do all partial independent transversals together. The \emph{reconfiguration
graph} has the independent transversals as vertices, joined when they differ in
one row.

\stitle{3}{A uniform count}

\thm{3.1}{Transversals.uniform_count_ten}
Let $n,d\ge1$. Every graph of maximum degree at most $d$ with $n$ rows of $2d$
labels has at least $(d/10)^n$ independent transversals.\upr

\thm{3.2}{Transversals.component_count_ten}
The same lower bound holds for the number of independent transversals in every
component of the reconfiguration graph.\upr

\thm{3.3}{ShortRows.short_rows, through_every_label}
\textup{(a)} Let a graph of maximum degree at most $d\ge1$ have $n\ge1$ rows of $(2-a_i)d$ labels with $a_i\ge0$ and $\varepsilon=2-\sum_ia_i>0$. Then it has at least $\varepsilon\,(d/14000)^n$ independent transversals.\\
\textup{(b)} If every row has $2d$ labels, then every label lies in at least $(d/14000)^{n-1}$ independent transversals.\upr

The proof in Appendix~F gives $3000$ in place of $14000$; Lean has the theorem with $14000$. The factor $\varepsilon$ in (a) has the right order, since one row of $\varepsilon d$ labels without conflicts is allowed. Part~(b) follows from (a) for $n\ge2$: delete the row of the label and its neighbours; then $n-1$ rows are left, with $\varepsilon\ge1$. By Theorem~10.1 one cannot have $d^{n-1}$ in~(b).

That at least one such transversal exists is known. In (a), any $k\ge1$ rows have at least $(2k-2+\varepsilon)d$ labels, so $2k-2$ labels do not have all of them as neighbours, and Haxell's theorem in the form \cite[Theorem~2]{GH} applies. For (b) see \cite[Theorem~5]{CHKW}. We know of no earlier count for (a) or (b), but the method of \cite[Theorem~15]{CHKW} gives one with about half the exponent. Regard the independent transversals as a set $\mathcal T$ of vertices of the Hamming graph with $n$ coordinates and $2d$ values. In (a) at most $nd$ of the $(2n-2+\varepsilon)d$ labels are neighbours of a given transversal, so it has at least $(n-2+\varepsilon)d-n$ neighbours in $\mathcal T$, and Lindsey's inequality \cite[Lemma~16]{CHKW} gives
\[
|\mathcal T|\ \ge\ (2d)^{((n-2+\varepsilon)d-n)/(2d-1)}.
\]
For (b) replace $n$ by $n-1$ and $\varepsilon$ by $1$. For large $n$ and $d$ this is roughly $(2d)^{n/2}$, which is more than $(d/3000)^n$ as long as $d$ is below about $2\cdot3000^2=1.8\cdot10^7$ ($3.9\cdot10^8$ with the constant $14000$). What Theorem~3.3 adds is the full exponent. In the same way Theorem~3.1 improves the bound of \cite{CHKW} only for $d\ge197$.

\lead{Earlier bounds.} For rows of $4d$ labels, Wanless and Wood \cite[Corollary~11]{WW} proved at least $(2d)^n$ independent transversals, and Harris and Srinivasan \cite[Proposition~7.5]{HS} at least $(8d/3)^n$. Tang and Zhao \cite[Section~6]{TZ} asked whether the degree condition in this theorem can be weakened to the one in Haxell's theorem, rows of $2d$ labels; the bound would then be $d^n$. Theorem~3.1 gives this with $d/10$ in place of $d$. The question itself, with $d^n$, is open as far as we know; a positive answer would follow from the conjecture. For a fixed number $n$ of rows and large $d$, Tang and Zhao proved at least $c_nd^n$, with an unspecified $c_n>0$ \cite[Corollary~6.1]{TZ}. For all $n$ and $d$, \cite{CHKW} has the bound with about half the exponent quoted in Section~1.

\lead{The idea of the proof of Theorems 3.1 and 3.2.} The full proof is in Appendix~G. It constructs an independent transversal at random, inside a given component, such that every fixed one is the result only with small probability.

First, random labels are marked, in stages with fewer and fewer marks. An alternating tree argument shows that changes of single rows lead to a transversal in which most labels have a mark from one of the last stages, although few labels have such a mark. A fixed set of labels has such marks only with small probability. This controls the result on a quarter of the rows, and it alone would give a worse constant, a larger number in place of~$10$.

Then the other three quarters of the rows get new labels, one row at a time. A row may take a free label. It may also take a label that is blocked by one or two rows that have been treated already, if these \emph{helper rows} can move out of the way, possibly after another row that has been treated. The weights of these steps are chosen such that few steps lead to any given transversal. The proof does not run this second part as a random process. It counts, for a fixed $X$, the pairs of a set of $r$ rows and a transversal of the component that agrees with $X$ there, and compares $r$ with $r-1$.

The estimates lose a factor that is polynomial in $n$. It disappears when one applies the bound to many disjoint copies of the graph. The proof gives the constant $9.99895$; we do not know what the method can give at best.

\providecommand{\RP}{9}
\parttitle{\RP}{Conflicts inside pieces}

Suppose the $2dn$ labels can be divided into $n$ pieces of $2d$ labels so that two
labels from different rows conflict only if they lie in the same piece. A piece may be spread over
the rows in any way (Figure~\RP.1). If the conflicts inside every piece
can be completed to a $d$-regular graph, then there are at least $2d^n$ independent
transversals, for every $d$ and every $n$.

For example, let the conflict graph be $n$ disjoint copies of $K_{d,d}$. Then the
bound holds however the $2dn$ labels are divided into $n$ rows of $2d$. In the
ring, which attains it, copy $i$ has one side in row $i$ and the other in row $i+1$, cyclically.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\newcommand{\dotsrow}[2]{\foreach \l/\c [count=\i from 0] in {#2}
  \node[circle,draw=white,line width=.6pt,fill=\c,text=white,inner sep=0pt,minimum size=4.6mm,
    font=\sffamily\bfseries\scriptsize] at (.52*\i,#1) {\l};}
\begin{scope}[line width=.6pt]
\foreach \a/\b in {0/0,0/1,1/0,1/2,2/1,2/3,3/2,3/3} \draw[jade] (.52*\a,0)--(.52*\b,-1);
\foreach \a/\b in {4/6,5/7,6/6,7/7} \draw[plum] (.52*\a,-1)--(.52*\b,-2);
\foreach \a/\b in {0/0,1/0,2/1,3/1} \draw[clay] (.52*\a,-2)--(.52*\b,-3);
\foreach \a/\b in {4/2,4/3,5/4,5/5} \draw[ink] (.52*\a,-2)--(.52*\b,-3);
\draw[plum] (.52*6,-2)--(.52*6,-3) (.52*7,-2)--(.52*7,-3);
\end{scope}
\dotsrow{0}{A/jade,A/jade,A/jade,A/jade,B/clay,B/clay,C/ink,C/ink}
\dotsrow{-1}{A/jade,A/jade,A/jade,A/jade,D/plum,D/plum,D/plum,D/plum}
\dotsrow{-2}{B/clay,B/clay,B/clay,B/clay,C/ink,C/ink,D/plum,D/plum}
\dotsrow{-3}{B/clay,B/clay,C/ink,C/ink,C/ink,C/ink,D/plum,D/plum}
\foreach \i in {1,...,4} \node[left,font=\sffamily\footnotesize,text=muted] at (-.4,1-\i) {row \i};
\begin{scope}[xshift=6.6cm]
\foreach \i in {1,...,4} {\draw[thinrule,line width=.5pt] (0,1-\i)--(3.9,1-\i);
  \node[left,font=\sffamily\footnotesize,text=muted] at (-.1,1-\i) {row \i};}
\foreach \x/\a/\b/\c/\l in {.5/0/1/jade/A,2.3/2/3/ink/C,3.2/1/3/plum/D}
  {\draw[\c,line width=1.3pt] (\x,-\a)--(\x,-\b); \fill[\c] (\x,-\a) circle (2.3pt) (\x,-\b) circle (2.3pt);
   \node[right,font=\sffamily\bfseries\scriptsize,text=\c] at (\x+.02,-\a/2-\b/2+.25) {\l};}
\draw[clay,line width=1.3pt] (1.15,-3) to[out=90,in=90,looseness=1.9] (1.75,-3);
\fill[clay] (1.15,-3) circle (2.3pt) (1.75,-3) circle (2.3pt);
\node[font=\sffamily\bfseries\scriptsize,text=clay] at (1.45,-2.32) {B};
\foreach \i/\t in {1/1,2/2,3/1,4/4} \node[right,font=\footnotesize] at (4,1-\i) {$t_{\i}=\t$};
\end{scope}
\end{tikzpicture}
\end{center}
\figcaption{\RP.1}{Left: four rows of $2d=8$ labels and four pieces $A,B,C,D$ of $8$ labels, with some of the
conflicts. Every conflict stays inside one piece. Right: each piece picks two rows, or one row twice, and $t_i$
counts the ends in row $i$. The mean of $t_1t_2t_3t_4$ will be at least $2$.}

\thmbox{THEOREM \RP.1}{Let $n\ge1$, and let $G$ be a graph on $n$ rows of $2d$ labels. Divide the labels into pieces of
exactly $2d$ labels such that adjacent labels of different rows lie in the same piece. Suppose that each piece,
with the edges of $G$ between different rows, satisfies one of the following.\par
(a) It is contained in a $d$-regular graph on the labels of the piece.\par
(b) It has maximum degree at most $d$ and no triangle.\par
(c) It has maximum degree at most $d$ and its labels lie in at most three rows.\par
Then $\IT(G)\ge2d^n$.\leanend{pieces_version, regular_version}}

Different pieces may satisfy different conditions, and edges inside a row play no role. The regular graph
in~(a) may have edges inside rows. The theorem does not say when equality holds; we have not treated that question.
It is a case of the conjecture of Buys, Kang and Ozeki \cite{BKO} that $\IT(G)\ge2d^n$ whenever the maximum
degree is at most $d$ \cite[Conjecture 4]{CHKW}. Lean verifies the theorem and all
lemmas below, Lemma~4.3 as a step in the proof of \lean{count}; the names in brackets belong to the namespace \lean{RegularPieces}. The two of the theorem are restated in \lean{Challenge.lean}.

\subsection*{\RP.1\quad The idea}

Counting transversals directly is hard, because a piece that meets many rows gives conflicts among many
choices. We replace each piece by something much simpler: a random pair of rows.
Let $t_i$ be the number of times row $i$ is picked, so $\sum_it_i=2n$. The pairs can
be chosen such that
\[
\IT(G)\ \ge\ d^n\,\mathbb E\,(t_1t_2\cdots t_n),
\]
and the graph is then no longer needed. It remains to show that the mean is at least $2$, and here is where the $2$ comes from.
In the ring, piece $i$ lies half in row $i$ and half in row $i+1$, and it picks
one of these rows twice. The product is not zero only if all pieces pick their first row or
all pick their second row. This has probability $2\cdot2^{-n}$, and then the product is $2^n$.

In general we bound the mean below by a permanent. The lower bound of Gurvits in terms of the
entries \cite[(2)]{Gu} gives only $1$ here. We stop its proof one row early, and that row contributes the
factor~$2$.

\subsection*{\RP.2\quad A pair of rows from each piece}

We may assume $d\ge1$, since for $d=0$ both sides are $0$. Fix a piece $P$ and let $c_k$ be the number of its labels in row $k$, so $\sum_kc_k=2d$. Call an ordered pair of labels
\emph{free} if they do not conflict; labels of the same row never conflict.

\lem{\RP.2}{table, cut_regular, cut_free}
There are numbers $X_{kl}=X_{lk}\ge0$ with $\sum_lX_{kl}=d\,c_k$ for every row $k$, such that $X_{kl}$
is at most the number of free pairs in $P$ with first label in row $k$ and second in row $l$.\upr

\pf This is a flow problem: row $k$ sends $d\,c_k$, row $l$ receives $d\,c_l$, and the capacity from $k$ to $l$ is the
number of free pairs. Let $S$ and $T$ each consist of all labels of $P$ in some set of rows, and let
$e(S,T)$ be the number of conflicting pairs in $S\times T$. By the theorem on flows and
cuts a solution exists if always
\begin{equation}
d|S|+d|T|\ \le\ 2d^2+|S||T|-e(S,T) .\tag{\RP.1}
\end{equation}
Averaging a solution with its transpose makes it symmetric. We check (\RP.1).

\emph{Case (a).} We count all edges of the regular graph, also those inside rows. This can only make $e(S,T)$ larger and (\RP.1) harder. Write $S'$, $T'$ for the complements of $S,T$ in $P$.
Then $e(S,T)=d|S|-e(S,T')$ and $e(S,T')=d|T'|-e(S',T')\ge d|T'|-|S'||T'|$. With
$|S'|=2d-|S|$ and $|T'|=2d-|T|$ this is (\RP.1).

\emph{Cases (b), (c).} Let $U=S\cup T$, $I=S\cap T$, $u=|U|$ and $i=|I|$. Since
\[
e(S,T)=e(I,U)+e(S\setminus T,\,T\setminus S)\le e(I,U)+|S\setminus T|\,|T\setminus S| ,
\]
(\RP.1) follows if the \emph{missing degrees} $d-\deg_U(x)$, summed over $x\in I$, give at
least $(i-d)(2d-u)$. They are nonnegative, so this is clear if $u=2d$ or $i\le d$.
Otherwise $U\ne P$, and $U$ contains no triangle: in case (c) it lies in at most two rows.

Let $h=2d-u$. Two adjacent labels of $I$ have no common neighbour in $U$, so their degrees add up to at most $u$ and
together they miss at least $h$. Remove such pairs from $I$ until no two of the remaining labels are adjacent. If $m$
pairs were removed, each of the $i-2m$ remaining labels has at most one neighbour in each
pair, because $U$ has no triangle, and at most $u-i$ outside $I$, and so misses at least $s=d-(u-i)-m$. Note that $(i-d)-m=s-h$. Since $2m\le i\le u<2d$, we have $m<d$ and so $i-2m\ge s-h$.
If $s\le h$, the pairs alone miss $mh\ge(i-d)h$. If $s>h$, the total is at least
$mh+(s-h)s\ge mh+(s-h)h=(i-d)h$.\pmark

Now let the piece pick the ordered pair of rows $(k,l)$ with probability $X_{kl}/(2d^2)$.
These probabilities add up to $1$, and each of the two picks is row $k$ with probability $c_k/(2d)$. The pieces pick independently.

\lem{\RP.3}{count, one_piece}
$\IT(G)\ge d^n\,\mathbb E(t_1\cdots t_n)$.\upr

\pf Write $t_i$ as a sum over the pieces and expand the product. We obtain one term for every way $\pi$ to assign a piece to each
row, and since the pieces are independent, the term is a product over the pieces. Consider a piece and the rows assigned to it.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
rows assigned & mean of the product of its counts & times $d$ per row\\
\midrule
none & $1$ & $1$\\
row $i$ & $2c_i/(2d)$ & $c_i$, the labels of the piece in row $i$\\
rows $i\ne k$ & $2X_{ik}/(2d^2)$ & $X_{ik}$, at most the free pairs in rows $i,k$\\
three or more & $0$, as a piece picks at most two rows & $0$\\
\bottomrule
\end{tabular}
\end{center}
So $d^n$ times the term of $\pi$ is at most the number of independent transversals whose label
in row $i$ lies in the piece $\pi(i)$, for every $i$. Each independent transversal belongs to exactly one $\pi$.\pmark

\subsection*{\RP.3\quad From pairs to a permanent}

Let $a_{ij}$ be the number of labels of piece $j$ in row $i$, divided by $2d$. The matrix $(a_{ij})$ is
doubly stochastic. Let $W_j(k,l)$ be the probability that piece $j$ picks $(k,l)$. Then
\begin{equation}
W_j(k,l)=W_j(l,k),\qquad \sum_lW_j(k,l)=a_{kj},\qquad W_j(k,l)\le2a_{kj}a_{lj} ,\tag{\RP.2}
\end{equation}
the last because $X_{kl}\le c_kc_l$. From here on only (\RP.2) is used.

\lem{\RP.4}{pairs}
If $(a_{ij})$ is doubly stochastic and \textup{(\RP.2)} holds, then $\mathbb E(t_1\cdots t_n)\ge2$.\upr

The proof takes the rest of the section. We look for assignments that give each row its own piece, with
an end of that piece in the row. One set of picked pairs can serve several assignments, for example two if the pairs form a cycle. The factors $\sqrt2$ in the next lemma pay for this.

\lem{\RP.5}{assign_le}
Fix the picked pairs, and count the ways to give each row its own piece together with one end of that piece in the
row. Their number is at most $\prod_i\gamma_i$, where $\gamma_i=2$ if some piece has both ends in row $i$, otherwise
$\gamma_i=\sqrt2$ if $t_i\ge2$, and otherwise $\gamma_i=1$.\upr

\pf Induction on the number $n$ of rows, for any $n$ pieces, some of whose ends may lie outside these rows.
Deleting a row and a piece does not increase any $\gamma_k$.
If piece $j$ has both ends in row $i$, it must go to row $i$; there are two ends to choose, and
$\gamma_i=2$. If a row has at most one end, there is at most one choice for it. Otherwise every
row has at least two ends. There are only $2n$ ends, so every row has exactly two, from different pieces, and
we need the bound $(\sqrt2)^n$. Row $i$ has two choices. After choosing piece $j$, delete both. The
row that contains the other end of $j$ now has only one end, so its factor drops to $1$, and by
induction the choice can be completed in at most $(\sqrt2)^{n-2}$ ways. The total is $2(\sqrt2)^{n-2}=(\sqrt2)^n$.\pmark

By this lemma $t_1\cdots t_n$ is at least the sum, over all bijections $f$ from rows to pieces, of
\[
\Bigl(\prod_i\text{number of ends of }f(i)\text{ in row }i\Bigr)\prod_i\frac{t_i}{\gamma_i} .
\]
Take the mean for a fixed $f$. We may assume that all $a_{i\,f(i)}>0$. The piece $f(i)$ has one end in row $i$ and the other in
a row $x_i$. Counting both orders of the pair, the first product turns the probabilities into
$2W_{f(i)}(i,x_i)=2a_{i\,f(i)}\,q_i(x_i)$, where
\[
q_i(l)=\frac{W_{f(i)}(i,l)}{a_{i\,f(i)}}\le2a_{l\,f(i)},\qquad \sum_lq_i(l)=1,\qquad \sum_iq_i(l)\le2 .
\]
So the rows point independently to random rows $x_i$, and no row is hit more than twice on average. If $k$
is the number of \emph{other} rows that point to row $i$, then
\[
\log\frac{t_i}{\gamma_i}=
\begin{cases}
\varphi_0(k)=\log\bigl(1+\tfrac k2\bigr)&\text{if }x_i=i,\\[2pt]
\varphi_1(k)=\log(1+k)-\tfrac12\log2\cdot[k\ge1]&\text{if }x_i\ne i.
\end{cases}
\]
The next subsection bounds the mean of the product of these factors. Let
\[
U(p)=0.3863\,p-0.0794\,p^2 .
\]

\lem{\RP.6}{mapping}
Let $x_1,\dots,x_n$ be independent random rows, $x_i=l$ with probability $q_i(l)$, and let $\sum_iq_i(l)\le2$ for every
$l$. Let $p_i=1-q_i(i)$. Then the mean of $\prod_it_i/\gamma_i$, computed by the formula above, is at least
$\exp\sum_iU(p_i)$.\upr

Here $p_i\ge1-2a_{i\,f(i)}$, and $U$ increases on $[0,1]$. Summing over $f$, we obtain the permanent
\begin{equation}
\mathbb E(t_1\cdots t_n)\ \ge\ \operatorname{per}\bigl(\omega(a_{ij})\bigr),\qquad
\omega(a)=2a\,\exp U\bigl(\max(0,1-2a)\bigr) .\tag{\RP.3}
\end{equation}

\subsection*{\RP.4\quad Rows that point to random rows}

We prove Lemma~\RP.6. By Jensen's inequality the mean of an exponential is at least the exponential of the
mean, but used directly this loses too much. So we first change the probabilities. Give every step
to another row the extra factor $\frac{13}{10}$ and divide by $z_i=1+\frac3{10}p_i$:
\[
q_i'(i)=\frac{1-p_i}{z_i},\qquad q_i'(l)=\frac{13}{10}\cdot\frac{q_i(l)}{z_i}\quad(l\ne i).
\]
Let $F=\prod_it_i/\gamma_i$, as a function of $x_1,\dots,x_n$. The change is compensated by a factor, and then Jensen's inequality is applied to $q'$:
\[
\mathbb E_q\,F=\mathbb E_{q'}\Bigl[F\prod_i\frac{q_i(x_i)}{q_i'(x_i)}\Bigr]\ \ge\ \exp\,\mathbb E_{q'}\Bigl[\log F+\sum_i\log\frac{q_i(x_i)}{q_i'(x_i)}\Bigr].
\]
The last logarithm is $\log z_i$ if $x_i=i$, and $\log z_i-\log\frac{13}{10}$ otherwise. So the exponent is the
sum over the rows of
\begin{equation}
\log z-r\log\tfrac{13}{10}+(1-r)\,\mathbb E\,\varphi_0(K)+r\,\mathbb E\,\varphi_1(K),\qquad
r=\frac{13p}{10z}.\tag{\RP.4}
\end{equation}
We omit the index $i$. Here $r$ is the new probability to leave row $i$, and $K$ is the number of other rows that point to it.
$K$ is a sum of independent indicators and does not depend on $x_i$. Let $v$ be its mean under the old
probabilities and $w$ its mean under the new ones. Then
\begin{equation}
0\le v\le1+p,\qquad v\le w\le\tfrac{13}{10}v,\qquad \sum v=\sum p,\qquad \sum w=\sum r ,\tag{\RP.5}
\end{equation}
the last two because every step that leaves a row arrives at another. So it is enough to show that (\RP.4) is at least
\begin{equation}
U(p)+0.2806\,(w-r)+0.0631\,(v-p) ,\tag{\RP.6}
\end{equation}
since the two correction terms add up to zero over all rows.

\lead{Replacing the random number $K$ by its mean.}
For a polynomial $Q(x)=\sum_mb_mx^m$ let $\underline Q(k)=\sum_mb_m\,k(k-1)\cdots(k-m+1)$.

\lem{\RP.7}{E_fall}
If the sequence $\underline Q(0),\underline Q(1),\dots$ is concave, then $Q$ is concave on $[0,\infty)$ and
$\mathbb E\,\underline Q(K)\ge Q(\mathbb E K)$ for every sum $K$ of independent indicators.\upr

\pf If $N$ has the Poisson distribution with mean $x$, then $\mathbb E\,\underline Q(N)=Q(x)$. The second difference of
$\underline Q$ is $\underline{Q''}$, so $\underline{Q''}\le0$ on the integers and hence $Q''\le0$ on $[0,\infty)$. Now remove the indicators one at a time.
Averaging over an indicator of mean $\rho$ replaces $\underline Q(k)$ by $(1-\rho)\underline Q(k)+\rho\,\underline Q(k+1)$, which belongs to
the polynomial $Q+\rho Q'$, and its sequence is again concave. As $Q$ is concave,
$Q(x+\rho)\le Q(x)+\rho Q'(x)$, and induction finishes the proof.\pmark

We use three polynomials of degree five without constant term.
\begin{center}\small
\begin{tabular}{@{}llrrrrr@{}}
\toprule
& $\underline Q$ is at most & $x$ & $x^2$ & $x^3$ & $x^4$ & $x^5$\\
\midrule
$Q_0$ & $\varphi_0$ & $0.40517$ & $-0.058742$ & $0.0084944$ & $-0.00088814$ & $-0.000013491$\\
$Q_*$ & $\frac5{18}\varphi_0+\frac{13}{18}\varphi_1$ & $0.36263$ & $-0.001699$ & $-0.0120944$ & $0.00307267$ & $-0.000333037$\\
$Q_1$ & $\varphi_1$ & $0.34627$ & $-0.00002$ & $-0.0068626$ & $0.00113484$ & $-0.000087545$\\
\bottomrule
\end{tabular}
\end{center}
The sequences are concave and the bounds hold for $k\le8$. All three sequences decrease from $8$ to $9$, so
by concavity they never rise again, while the logarithms grow.

\lead{One inequality for each row.}
In (\RP.4) the functions $\varphi_0,\varphi_1$ are mixed with weights $1-r$ and $r$. For $r\le\frac{13}{18}$,
that is, for $p\le\frac23$, this is a mixture of the first two functions in the table, and for larger $p$ of the last two. By
Lemma~\RP.7 the expectation in (\RP.4) is at least the same mixture of two of the polynomials at $w$, a concave function of $w$. On the other
side (\RP.6) is linear in $v$ and $w$ and increases with $v$, so we may take $v=\min(w,1+p)$. The points
$(v,w)$ then run along two segments with the corners
\[
(0,0),\qquad (1+p,\,1+p),\qquad \bigl(1+p,\tfrac{13}{10}(1+p)\bigr),
\]
and by concavity it suffices to check the corners. The first corner gives one inequality in $p$, and the other two
give one each for $p\le\frac23$ and for $p\ge\frac23$. Multiply them by $z=1+\frac3{10}p$, which removes the denominator of $r$, and use
\[
\log\tfrac{13}{10}\le0.26237,\qquad \log(1+x)\ge x-\tfrac{x^2}2+\tfrac{x^3}3-\tfrac{x^4}4\quad\text{for }x=\tfrac3{10}p .
\]
Then all five are polynomial inequalities of degree at most $6$ on an interval. Mapped to $[0,1]$, each is a sum of terms
$\beta\,s^j(1-s)^{6-j}$ with rational $\beta\ge0$ \lean{[scalar]}. This proves Lemma~\RP.6. The coefficients
were found with a floating-point linear program; Lean checks them in exact arithmetic.\pmark

\subsection*{\RP.5\quad A permanent bound that spares one row}

\thm{\RP.8}{row_intact}
Let $(p_{ij})$ be a doubly stochastic $n\times n$ matrix and $(w_{ij})$ a nonnegative matrix with $w_{ij}>0$ wherever
$p_{ij}>0$. Then for every row $R$
\[
\operatorname{per}(w)\ \ge\ \prod_{i,j}\Bigl(\frac{w_{ij}}{p_{ij}}\Bigr)^{p_{ij}}\ \prod_{i\ne R}\prod_j(1-p_{ij})^{1-p_{ij}} .
\]
Factors with $p_{ij}=0$ count as $1$, and $0^0=1$.\upr

With the second product over all rows this is an inequality of Gurvits \cite[(2)]{Gu}, which contains Schrijver's
permanent bound \cite{Sch}. Leaving out row $R$ can only enlarge the right side. The proof below
follows the method of Anari and Oveis Gharan \cite[Theorem 4.2]{AO} and stops before the last row.

\lead{The bound is at least $2$.} We apply it to $w_{ij}=\omega(a_{ij})$ and $p_{ij}=a_{ij}$. For $0\le a\le1$,
\begin{equation}
a\bigl(\log2+U(\max(0,1-2a))\bigr)+(1-a)\log(1-a)\ \ge\ 0 .\tag{\RP.7}
\end{equation}
So every row other than $R$ contributes at least $1$. In row $R$ the factor $(1-a)^{1-a}$ is absent, and as
$U\ge0$ on $[0,1]$ the row contributes at least $\prod_j2^{a_{Rj}}=2$. By (\RP.3) this proves Lemma~\RP.4, and with
Lemma~\RP.3 Theorem~\RP.1.

\emph{Proof of (\RP.7)} \lean{[entry_log]}. For $a\ge\frac12$ the left side is $a\log2+(1-a)\log(1-a)$. It is convex, and at $\frac12$ it is $0$ with slope $2\log2-1>0$.
For $0<a\le\frac12$ divide it by $a$. The quotient is
\[
h(a)=\log2-1+U(1-2a)+\sum_{m\ge1}\frac{a^m}{m(m+1)} .
\]
Its second derivative is $-0.6352$ plus an increasing function of $a$, negative at $0$ and positive at $\frac12$. So $h$ is first concave and then convex. The convex part
ends at $h(\frac12)=0$ with slope $2(2\log2-1-0.3863)<0$, so $h\ge0$ there. On the concave part $h$ is at least the smaller of its
two end values, and $h(0)=\log2-1+0.3069>0$.\pmark

There is equality in (\RP.7) at $a=\frac12$, the only positive entry in the ring. The proof shows that $U$ has almost no room: it needs
$U(1)\ge1-\log2=0.30685\ldots$ and $U'(0)\ge2\log2-1=0.386294\ldots$, and has $0.3069$ and $0.3863$.

\lead{Matchings with weights.} For the proof of Theorem~\RP.8 consider a bipartite graph of rows and columns. A matching has the weight
\[
\prod_{\text{edges }ij}w_{ij}\prod_{i\text{ unmatched}}\alpha_i\prod_{j\text{ unmatched}}\beta_j ,
\]
all weights being nonnegative. Let $M(S,T)$ be the total weight of all matchings between the rows $S$ and the columns $T$.

\stmt{LEMMA \RP.9}
For a row $i\in S$ and different columns $j,k\in T$ \lean{[opp, same]}
\begin{align}
M(S-i,T)\,M(S,T-j)&\le M(S,T)\,M(S-i,T-j),\tag{\RP.8}\\
M(S,T)\,M(S,T-j-k)&\le M(S,T-j)\,M(S,T-k).\tag{\RP.9}
\end{align}\upr

\pf Induction on $|S|$; if $S$ is empty, (\RP.9) is an equality. For (\RP.8) expand $M(S,T)$ and
$M(S,T-j)$ along row $i$. The terms with $\alpha_i$ cancel, and the right side minus the left side is
\[
w_{ij}M(S-i,T-j)^2+\sum_{k\ne j}w_{ik}\bigl[M(S-i,T-k)M(S-i,T-j)-M(S-i,T)M(S-i,T-j-k)\bigr],
\]
which is nonnegative by (\RP.9) for $S-i$. For (\RP.9) expand $M(S,T)$ and $M(S,T-k)$ along column $j$. The terms with $\beta_j$ cancel, and what remains is
\[
\sum_{i\in S}w_{ij}\bigl[M(S,T-j)M(S-i,T-j-k)-M(S-i,T-j)M(S,T-j-k)\bigr],
\]
which is nonnegative by (\RP.8) for $S$ and $T-j$, just proved from (\RP.9) for smaller sets.\pmark

These inequalities are not new in substance. For a graph with equal weights they follow from an identity of Heilmann and Lieb \cite{HL}; see \cite[Lemma 2.4]{Go}. In the form with positive weights
the difference of the two products is a sum over the paths between the two deleted vertices, and each term is a square with a sign that depends only
on the parity of the path \cite[Lemma 2.8(c)]{Cs}. In a bipartite graph all these paths have the same parity, so all terms have the same sign.

\lead{Contracting one entry.} Let $K>0$, $0<p<1$, $w>0$, and let $a,b,c,e\ge0$ satisfy $ae\le bc$. Suppose that
\[
K(XY)^p\le c+eX+aY+bXY\qquad\text{for all }X,Y>0 .
\]
Then \lean{[contract]}
\begin{equation}
K\,w^p\,p^p(1-p)^{1-p}\ \le\ c+w\,b .\tag{\RP.10}
\end{equation}
To see this, fix $s=XY$ and choose the best ratio $X/Y$. The middle terms become $2\sqrt{aes}\le2\sqrt{bcs}$, so
$Ks^p\le(\sqrt c+\sqrt{bs})^2$. This forces $b,c>0$. Choosing $\sqrt{bs}=\sqrt c\,p/(1-p)$ gives
\[
K\le\Bigl(\frac c{1-p}\Bigr)^{1-p}\Bigl(\frac bp\Bigr)^p\,\frac1{p^p(1-p)^{1-p}} ,
\]
and the inequality of the weighted means, $\bigl(\frac c{1-p}\bigr)^{1-p}\bigl(\frac{wb}p\bigr)^p\le c+wb$, finishes the proof. For $p=0$, where $w=0$ is also allowed and $w^0=1$, let
$X,Y\to0$. For $p=1$ let $s\to\infty$.

\lead{Proof of Theorem \RP.8.} Give each entry $ij$ two variables $x_{ij},y_{ij}>0$. By the weighted means in every row and every column,
\[
\prod_{i,j}\frac{(x_{ij}y_{ij})^{p_{ij}}}{p_{ij}^{2p_{ij}}}\ \le\ \prod_i\Bigl(\sum_jx_{ij}\Bigr)\prod_j\Bigl(\sum_iy_{ij}\Bigr) .
\]
We read the right side as $M$ for all rows and columns, with no edges and with $\alpha_i=\sum_jx_{ij}$, $\beta_j=\sum_iy_{ij}$. Now contract the entries outside row $R$ one at a time: to contract
$ij$ means to delete $x_{ij}$ and $y_{ij}$ from these sums and to add the edge $ij$ with weight $w_{ij}$. As a function of $X=x_{ij}$ and $Y=y_{ij}$, the right side before this step is $c+eX+aY+bXY$ with
\[
c=M(S,T),\quad e=M(S-i,T),\quad a=M(S,T-j),\quad b=M(S-i,T-j),
\]
where $S,T$ are all rows and columns and the weights are those without $x_{ij},y_{ij}$. After it, the right side is $c+w_{ij}b$.
By (\RP.8) $ae\le bc$, so (\RP.10) applies, and on the left side $(x_{ij}y_{ij})^{p_{ij}}$ is replaced by
$w_{ij}^{p_{ij}}\,p_{ij}^{p_{ij}}(1-p_{ij})^{1-p_{ij}}$.

At the end only row $R$ has variables. Write $x_j,y_j,p_j,w_j$ for its entries, and let $B_j$ be the permanent of $w$ without row
$R$ and column $j$. The other rows must be matched, which leaves one column over, so the right side is $\sum_jx_j\cdot\sum_jy_jB_j$. We have shown
\[
A\prod_j\frac{(x_jy_j)^{p_j}}{p_j^{2p_j}}\le\sum_jx_j\cdot\sum_jy_jB_j,\qquad
A=\prod_{i\ne R}\prod_j\Bigl(\frac{w_{ij}}{p_{ij}}\Bigr)^{p_{ij}}(1-p_{ij})^{1-p_{ij}} .
\]
Put $x_j=p_j$ and $y_j=p_j/B_j$; if $p_j=0$, let $x_j$ and $y_j$ tend to $0$ instead. (If some $B_j=0$, use $B_j+\varepsilon$ and let $\varepsilon\to0$.) The right side is at most $1$, so $A\le\prod_jB_j^{p_j}$. By the weighted
means once more,
\[
\operatorname{per}(w)=\sum_jw_jB_j\ \ge\ \prod_j\Bigl(\frac{w_jB_j}{p_j}\Bigr)^{p_j}\ \ge\ A\prod_j\Bigl(\frac{w_j}{p_j}\Bigr)^{p_j} .\qquad\textcolor{jade}{\blacksquare}
\]

\lead{What was known.} For general graphs of maximum degree $d$ the bound $2d^n$ is a conjecture, proved for $n\le3$ in \cite{CHKW}; for further cases see Section~1. For disjoint copies of $K_{d,d}$, science-prince gave an earlier proof when the graph that records which rows meet which copies has a restricted form
\cite[\lean{incidence-chains}]{SPb}. They also proved the bound for all $n$ when every connected component of the conflict graph has at most $\frac85d$ labels \cite[\lean{component-capacity}]{SPb}. That proof is close to ours: it bounds the capacity of a real stable polynomial and removes one variable per component, a method they credit to Gurvits and Leake. A copy of $K_{d,d}$ has $2d$ labels, which is more than $\frac85d$, so that result does not contain Theorem~\RP.1. We found no earlier version of Theorem~\RP.1.

Theorem~\RP.8 is a small strengthening of a known bound that we did not find stated in the
literature. That one row can be spared is already visible in another bound of Gurvits, which uses only the numbers of nonzero entries: in \cite[(6) and Corollary~1a]{LaS} one factor is $1$, and
for the ring the bound is exactly $2$. But it does not see how small the entries are. Theorem~\RP.8 spares a row in the bound that does.

Lemma~\RP.7 is a special case of a comparison with the Poisson distribution: a convex function of a sum of independent indicators has
at most the mean that it has for a Poisson variable with the same mean \cite[Proposition 12]{CSV}, which extends a theorem of Hoeffding \cite{Ho}.

\stitle{5}{Rows joined by dense links}

A row can be deleted by merging it into another one. Pair the labels $m$ of a
row $M$ with nonadjacent labels $q$ of a row $Q$, and let each pair $(m,q)$ be
one label of a new row that inherits the conflicts of both. If the
pairs have at most $d$ conflicts and the pairing is random enough, the
conjectured bound for the smaller graph implies it for the larger one. Many
conflicts between $M$ and $Q$ help, because they leave few conflicts with other rows.

For two rows $M,Q$ let $\delta_{MQ}$ be the least number of neighbours in $Q$ of a
label of $M$. Call the link between them \emph{dense} if
$\delta_{MQ}+\delta_{QM}\ge d$; for example, if every label of either row has at
least $d/2$ neighbours in the other.

\providecommand{\densefig}{3}
\fig{\densefig}{\begin{tikzpicture}[x=1mm,y=1mm]
\foreach \cx/\cy in {0/0,34/8,68/0} {\fill[sea] (\cx,\cy) circle[radius=10.5];}
\foreach \a/\b/\c/\d in {-5/-3/-4/5,-4/5/5/1,29/4/39/4,39/4/34/13,29/4/34/13,64/-4/72/4}
  {\draw[jade,line width=2pt] (\a,\b)--(\c,\d);}
\foreach \a/\b/\c/\d in {5/1/29/4,-4/5/29/4,5/1/34/13,39/4/64/-4,39/4/72/4,34/13/72/4}
  {\draw[clay,line width=.6pt,densely dashed] (\a,\b)--(\c,\d);}
\foreach \a/\b in {-5/-3,-4/5,5/1,29/4,39/4,34/13,64/-4,72/4} {\fill[ink] (\a,\b) circle[radius=1.5];}
\draw[ink,line width=.8pt,-{Stealth[length=5pt]}] (84,4)--(94,4);
\draw[clay,line width=.6pt,densely dashed] (102,0)--(114,8)--(126,0);
\foreach \a/\b in {102/0,114/8,126/0} {\fill[ink] (\a,\b) circle[radius=1.5];}
\end{tikzpicture}}{The idea of Theorem~5.1. Each point is a row of $2d$ labels, not a single vertex. Thick lines are dense links, dashed lines are
other links. Rows joined by dense links are merged one after another, until each group is a single row. If the groups form a forest, as here, the remaining rows can be merged as well.}

\thm{5.1}{DenseLinks.dense_links}
Let $G$ have maximum degree at most $d$ and $n\ge1$ rows of $2d$ labels. Group the
rows into the components formed by the dense links, and join two components if
$G$ has an edge between them. If the resulting graph is a forest, then
$\IT(G)\ge2d^n$.\upr

In particular, the bound holds if the dense links form at most two components (\lean{dense_links_two_components}).
The rows themselves need not form a forest. Let $2k$ rows come in $k$ pairs, each with a dense link. Then consecutive pairs may be linked in any way the degrees allow, and the four rows of two such pairs may all be linked to each other.

\lead{Rows with masses.}
Merged labels have unequal masses, so we prove more. In a \emph{measured graph} each row
$V_i$ is a finite set with a probability measure $\mu_i$, all masses are positive, edges
join labels of different rows, and the neighbours of each label have total mass at most
$\frac12$. For positive weights $w$ on the labels put
\[
Z(G,w)=\sum_T\prod_{x\in T}\mu(x)w(x),\qquad
g_i(w)=\exp\Bigl(\sum_{x\in V_i}\mu_i(x)\log w(x)\Bigr),
\]
where $T$ runs over the independent transversals. Call $G$ \emph{good} if
$Z(G,w)\ge2^{1-n}\prod_ig_i(w)$ for all $w>0$. If all masses are $1/(2d)$,
then $w=1$ gives $\IT(G)\ge(2d)^n2^{1-n}=2d^n$.

\thm{5.2}{GoodUpTo.of_merge, a variant}
Let $M,Q$ be rows of a measured graph $G$ with $n$ rows, and write $N'(x)$ for the set
of neighbours of $x$ outside $M\cup Q$. Suppose there is a probability law $\tau$ on
$M\times Q$ with marginals $\mu_M,\mu_Q$ such that

(i) if $\tau(m,q)>0$, then $m,q$ are not adjacent and $N'(m)\cup N'(q)$ has mass at most $\frac12$;

(ii) $I(\tau)=\sum\tau(m,q)\log\dfrac{\tau(m,q)}{\mu(m)\mu(q)}\le\log2$.

\noindent Then there is a measured graph $G'$ on the rows other than $M$ such that
$G$ is good if $G'$ is good.\upr

\pf Delete $M$ and replace $Q$ by the pairs $(m,q)$ with $\tau(m,q)>0$, of mass
$\tau(m,q)$ and with neighbourhood $N'(m)\cup N'(q)$. A label $x$ outside
$M\cup Q$ loses its neighbours in $M$ and gains pairs of at most the same total
mass, since the pairs containing $m$ have mass $\mu(m)$. So $G'$ is a measured graph.

Fix $w>0$ on $G$. For $m\in M$ let $y(m)$ be the sum of $\prod_{x\in S}\mu(x)w(x)$ over
the independent transversals $S$ of $G-M$ that contain no neighbour of $m$. Let
$\varepsilon>0$. Give $G'$ the weights $w$ outside $Q$ and
\[
w'(m,q)=\frac{w(q)\,\mu(m)\mu(q)}{\tau(m,q)\,(y(m)+\varepsilon)} .
\]
An independent transversal of $G'$ consists of an independent transversal $S$ of
$G-M$ and a label $m$ without neighbours in $S$. Its weight is
$\frac{\mu(m)}{y(m)+\varepsilon}\prod_{x\in S}\mu(x)w(x)$. Summing over $S$ first,
\[
Z(G',w')\le\sum_m\mu(m)\frac{y(m)}{y(m)+\varepsilon}\le1 .
\]
The geometric mean of $w'$ on the new row is
$g_Q(w)\,e^{-I(\tau)}/g_M(y+\varepsilon)\ge g_Q(w)/(2g_M(y+\varepsilon))$. As $G'$ is good
and has $n-1$ rows,
\[
1\ge2^{2-n}\,\frac{\prod_{i\ne M}g_i(w)}{2\,g_M(y+\varepsilon)},
\qquad\text{so}\qquad g_M(y+\varepsilon)\ge2^{1-n}\prod_{i\ne M}g_i(w).
\]
The right side is positive and does not depend on $\varepsilon$. Letting
$\varepsilon\to0$ gives the same bound for $g_M(y)$. By the inequality of the means,
$Z(G,w)=\sum_m\mu(m)w(m)y(m)\ge g_M(w)g_M(y)\ge2^{1-n}\prod_ig_i(w)$.\pmark

The law $\tau$ comes from a theorem of Cuckler and Kahn. For equal masses the next
statement is the bound in their proof of Theorem~3.1 in \cite{CK}; unequal masses
follow by splitting labels and a limit through rational masses. We give a short direct proof.

\thm{5.3}{DenseLinks.two_rows}
Let $R$ be a relation between two finite sets with probability measures $\mu,\nu$
and positive masses, such that every element is related to mass at least $\frac12$
on the other side. Then some law on $R$ with marginals $\mu,\nu$ has a density $f$ with
respect to $\mu\times\nu$ with $\mathbb E f^2\le2$. In particular its
information $I$ is at most $\log2$.\upr

\pf Write $R_i$ and $R_j$ for the sets related to a row $i$ and to a column $j$, and put
$s_i=\nu(R_i)$, $t_j=\mu(R_j)$; all are at least $\frac12$. From a column $j$ go to each row
$i\notin R_j$ with probability $\mu_i/s_i$. These probabilities add up to at most
$2(1-t_j)\le1$; with the remaining probability choose a row by the law $\mu$. Go from rows to
columns in the same way. The two steps form a Markov chain on the columns. Let $(\nu_jb_j)$ be a
stationary law and $(\mu_ia_i)$ its image on the rows. Then $a,b\ge0$, $\mathbb Ea=\mathbb Eb=1$, and
for some constants $c,e\ge0$
\[
a_i=c+\frac1{s_i}\sum_{j\notin R_i}\nu_jb_j,\qquad
b_j=e+\frac1{t_j}\sum_{i\notin R_j}\mu_ia_i .
\]
As $\sum_j\nu_jb_j=1$, the first equation says $\sum_{j\in R_i}\nu_j(a_i+b_j-c)=1$ for every $i$.
The second says $\sum_{i\in R_j}\mu_i(a_i+b_j-e)=1$ for every $j$. Averaging over $i$ and over $j$ and
comparing gives $c=e$. Put $f(i,j)=a_i+b_j-c$ on $R$ and $f=0$ elsewhere. Then $f\ge0$, because
$a_i\ge c$, and the two equations say that $f$ is the density of a law with marginals $\mu,\nu$.
Finally $\mathbb Ef^2=\mathbb Ef\cdot(a_i+b_j-c)=\mathbb Ea+\mathbb Eb-c=2-c\le2$.

The bound for $I$ follows: $I=\mathbb E(f\log f)\le\log\mathbb Ef^2\le\log2$ by Jensen's inequality.\pmark

\lead{Proof of Theorem 5.1.} Give all labels mass $1/(2d)$. A dense link between $M$ and $Q$
now means: labels of $M$ have neighbours of mass at least $x$ in $Q$, labels of $Q$ have
neighbours of mass at least $y$ in $M$, and $x+y\ge\frac12$. Then $N'(m)$ and $N'(q)$ have
masses at most $\frac12-x$ and $\frac12-y$, together at most $\frac12$. Every label of
$M$ is nonadjacent to mass at least $\frac12$ of $Q$, and conversely. So
Theorem~5.3 gives the law $\tau$ that Theorem~5.2 needs, and $M$ can be merged into $Q$.

Fix a spanning forest of the dense links and merge along its edges one after another.
Its other links stay dense: if $M$ was linked to $R$, each pair
$(m,q)$ keeps the neighbours of $m$ in $R$, and a label of $R$ keeps the mass of its
neighbours, because its neighbours in $M$ return as pairs of the same total mass. The same holds
for links of $Q$. At the end one row is left for each component, with conflicts only
between components joined by an edge of $G$.

Now the rows form a forest. If a row $M$ is linked to exactly one other row $Q$, then $N'(m)$ is
empty for every $m\in M$, and $N'(q)$ has mass at most $\frac12$. Theorem~5.3, applied to
nonadjacency, gives a law $\tau$ as in Theorem~5.2, and $M$ can be merged into $Q$. The other rows linked
to $Q$ stay the same, so the rows still form a forest. Repeat until no links are left. Then $Z(G,w)$ is
the product over the rows of the sums $\sum_x\mu_i(x)w(x)\ge g_i(w)$, so this last graph is good. By
Theorem~5.2, applied backwards along the merges, $G$ is good.\pmark

\lead{A row linked to two others.}
Let $M$ be linked only to $P$ and $Q$, in a graph with $2d$ labels in each row. Write
$a(m)$ for the number of neighbours of $m$ in $P$ and $s(q)$ for the number of neighbours of $q$ in $M$.
Condition (i) of Theorem~5.2 holds for nonadjacent pairs with $a(m)\le s(q)$,
because $q$ has at most $d-s(q)$ neighbours outside $M$. If every label of $M$ and of $Q$ is in
at least $d$ such pairs, then $M$ can be deleted. For instance, this holds if $\max a\le\min s$.

\lead{Rows with a twin half.} A \emph{twin half} of a row is a set of $d$ of its labels that all have the same neighbours in the other rows. The other $d$ labels of the row are arbitrary.

\thm{5.4}{TwinHalves.twin_halves}
Let $G$ have maximum degree at most $d$ and $n\ge1$ rows of $2d$ labels, and let $J$ be a set of rows with a twin half each. Suppose that no two of these twin halves are completely joined to each other, and that the dense links between the rows outside $J$ form at most two components. Then $\IT(G)\ge2d^n$.\upr

In particular, the bound holds if at most two rows lie outside $J$ (\lean{twin_halves_all_but_two}). The proof deletes the rows of $J$ one after another by the next lemma. In a measured graph a twin half is a set of mass $\frac12$ in a row whose labels have the same neighbours in the other rows.

\stmt{LEMMA 5.5}
Let a row $r$ of a measured graph $G$ with $n\ge2$ rows have a twin half $A$. Then there is a measured graph $G'$ on the other rows such that $G$ is good if $G'$ is good.\upr

\pf Let $B$ be the other half of $r$, and let $T$ be the set of neighbours of $A$. It has mass at most $\frac12$. A label of $T$ is adjacent to all of $A$, which has mass $\frac12$, so it has no other neighbours.

\emph{The graph $G'$.} Delete $r$. Split every $x\in T$ into labels $(x,m)$ with $m\in B$, of mass $2\mu(x)\mu(m)$, and join $(x,m)$ to the neighbours of $m$ in the rows other than $r$ and the row of $x$. These neighbours are not in $T$, so split labels are not adjacent to each other. A label $y\notin T$ loses its neighbours $m\in B$ and gains for each of them labels of total mass at most $2\mu(m)\mu(T)\le\mu(m)$. So $G'$ is a measured graph.

\emph{The weights.} Fix $w>0$ on $G$ and $\varepsilon>0$. For an independent transversal $S$ of $G-r$ let $W(S)=\prod_{x\in S}\mu(x)w(x)$. For $m\in r$ let $y(m)$ be the sum of $W(S)$ over all $S$ without a neighbour of $m$, and put $l_m=-\log(y(m)+\varepsilon)$. On $A$ this has a constant value $a$. Write $\mathbb E$ for the mean over $B$, that is $\mathbb Eh=2\sum_{m\in B}\mu(m)h_m$, and for $m\in B$ put
\begin{gather*}
u_m=(l_m-a)^+,\qquad c_m=\mu(m)u_m,\qquad C=\sum_{m\in B}c_m,\\
c=\tfrac12\,\mathbb E(a-l)^+,\qquad x_m=e^{\min(l_m,a)},\qquad \beta_m=x_me^{2c-a}.
\end{gather*}
Then $\mathbb E\log\beta=0$, and with $L=\mathbb El$ we have $2C-2c=L-a$. Give $(x,m)$ the weight $w(x)\beta_me^{-2c}$ and $y\notin T$ the weight $w(y)\exp(-2\sum c_m)$, summed over the neighbours $m\in B$ of $y$. Multiply the weights in one of the rows by $e^{c+C}$. This defines $w'$. The product of the geometric means does not decrease, since the sum of their logarithms changes by
\[
c\,\bigl(1-2\mu(T)\bigr)+\sum_{m\in B}c_m\bigl(1-2\mu(N(m))\bigr)\ \ge\ 0 .
\]

\emph{One transversal.} Fix $S$. Let $k$ be the number of its labels in $T$, let $F$ be the set of $m\in B$ without neighbours in $S$, and let $s_m$ be the number of neighbours of $m$ in $S$. The independent transversals of $G'$ that give $S$ when we forget the splitting have together the weight $g(S)W(S)$ in $Z(G',w')$. For each of the $k$ labels $x$ they choose some $m\in B$ without neighbours among the other labels of $S$. As $x\in T$ is not a neighbour of $m$ either, this means $m\in F$. The choices are independent, so
\[
g(S)=\bigl(\mathbb E[\beta\mathbf 1_F]\,e^{-2c}\bigr)^k\exp\Bigl(c+C-2\sum_{m\in B}c_ms_m\Bigr).
\]
We claim that, with $[k=0]$ equal to $1$ or $0$,
\begin{equation}\tag{5.1}
g(S)\ \le\ e^{-(a+L)/2}\bigl([k=0]\,e^a+\mathbb E[e^l\mathbf 1_F]\bigr).
\end{equation}
We have $(a+L)/2=a+C-c$, and $2\sum c_m(1-s_m)\le2\sum_{m\in F}c_m=\mathbb E[u\mathbf 1_F]$. So
\[
g(S)\,e^{(a+L)/2}\ \le\ \bigl(\mathbb E[\beta\mathbf 1_F]\,e^{-2c}\bigr)^k\,e^{a+\mathbb E[u\mathbf 1_F]} .
\]
Let $k=0$. By Jensen's inequality $e^{\mathbb E[u\mathbf 1_F]}\le\mathbb E\,e^{u\mathbf 1_F}\le1+\mathbb E[e^u\mathbf 1_{F,\,u>0}]$, and $e^{a+u}=e^l$ where $u>0$. This gives (5.1).
Let $k\ge1$. We have $\mathbb E[\beta\mathbf 1_F]e^{-2c}=e^{-a}\,\mathbb E[x\mathbf 1_F]\le1$, so we may replace $k$ by $1$, and it remains to show
$\mathbb E[x\mathbf 1_F]\,e^{\mathbb E[u\mathbf 1_F]}\le\mathbb E[e^l\mathbf 1_F]$. Here $e^l=xe^u$. If $\mathbb E[x\mathbf 1_F]=0$, both sides are $0$. Otherwise Jensen's inequality with the weights $x\mathbf 1_F$ gives
\[
\mathbb E[xe^u\mathbf 1_F]\ \ge\ \mathbb E[x\mathbf 1_F]\,\exp\frac{\mathbb E[xu\mathbf 1_F]}{\mathbb E[x\mathbf 1_F]} .
\]
As $xu=e^au$ and $\mathbb E[x\mathbf 1_F]\le e^a$, the exponent is at least $\mathbb E[u\mathbf 1_F]$.

\emph{End of the proof.} Multiply (5.1) by $W(S)$ and sum over $S$. The transversals with $k=0$ are those without a neighbour of $A$, and $e^{a}$ times their total weight is at most $1$. Also $\sum_SW(S)\,\mathbb E[e^l\mathbf 1_F]=\mathbb E[e^{l_m}y(m)]\le1$. Hence $Z(G',w')\le2e^{-(a+L)/2}=2g_r(y+\varepsilon)$. If $G'$ is good, then $2^{2-n}\prod_{i\ne r}g_i(w)\le2g_r(y+\varepsilon)$. Now let $\varepsilon\to0$ and finish as in the proof of Theorem~5.2.\pmark

\lead{Proof of Theorem 5.4.} Give all labels mass $1/(2d)$ and delete the rows of $J$ by Lemma~5.5, but keep one row if $J$ contains all rows. Let $A_i$ be the twin half of the row that is deleted, $T_i$ its neighbours, and $A_j$ the twin half of another row in $J$. If a label of $A_j$ were in $T_i$, its neighbours would be exactly the labels of $A_i$; the same would hold for all labels of $A_j$, and the two halves would be completely joined. So the labels of $A_j$ are not split. They keep the same old neighbours, and they get the same new ones, because they had the same neighbours in $r$. So $A_j$ stays a twin half. Labels of two remaining twin halves are adjacent after the step only if they were before, so no two halves become completely joined. The mass of the neighbours that a label has in another remaining row does not decrease. So dense links stay dense, in the sense of the proof of Theorem~5.1. At the end there are at most two components, and that proof shows that the graph is good.\pmark

If two twin halves are completely joined, one can first contract this link (Lemma~6.1); the two rows then become one row without a designated half. Lean has the count of Theorem~5.4, and Lemma~5.5 in a variant of the same kind as for Theorem~5.2 (Appendix~D).

\lead{Earlier work.}
We found no earlier version of Theorems~5.1 and~5.2 in a limited search. Three results are close to them. We also know of no earlier version of Theorem~5.4 (search of 23~December 2026); the nearest is described last.

\emph{Few rows.} For at most seven rows Theorem~5.1 gives no new bound: see \cite{CHKW} for $n\le3$, BeiningWu \cite{BW} for $n=4$ and $n=5$, and Theorem~9.1 for $n=6$ and $n=7$.

\emph{Forests of rows.} When no link is dense, Theorem~5.1 is the case of a forest of rows. It is contained in science-prince's theorem on cactus graphs (\cite{SPa}, written proof). When no link is dense and the rows do not form a forest, Theorem~5.1 says nothing.

\emph{Groups of rows.} science-prince also grouped rows along dense links before us (\cite{SPa}, written proof). Suppose that the rows are divided into $k$ groups, that each group $I$ alone has at least $2d^{|I|}$ independent choices, and that for each group the probabilities of a conflict with the other groups, for random independent choices, add up to at most $\frac14$. Then $\IT(G)\ge(k+1)d^n$. In particular, this holds if the rows are covered by $k$ pairs with at least $\frac{28}{15}d^2$ edges in each pair, whatever the links between the pairs. Theorem~5.1 needs far fewer edges inside the groups but a forest between them, so neither result contains the other.

\emph{Labels with the same neighbours.} science-prince used such labels for this conjecture before us (\cite[\lean{twin-blowdown}]{SPe}, written proof with a computer enumeration). There six rows are divided into two groups of three with conflicts only between the groups, $d$ is even, and each class of labels of one group with the same neighbours has a size divisible by $d/2$. The count is then at least $2d^6$, and at least $3d^6$ unless the graph consists of six disjoint copies of $K_{d,d}$. Neither this result nor Theorem~5.4 contains the other. Deleting rows and moving their conflicts to the remaining rows, as in Lemma~5.5, also occurs there, for one row or two adjacent rows whose other conflicts are with only two rows, and without such classes (\cite[\lean{single-ear-masked}, \lean{two-part-separator}]{SPe}).

\providecommand{\FR}{10}\providecommand{\FRA}{A}\providecommand{\FRfig}{\FR.1}
\parttitle{\FR}{One arbitrary row}

Suppose that one row may conflict with all other rows in any way, while the other rows are linked in a
simple pattern. Then the conjectured bound holds. The pattern may be a forest, or it may
consist of any number of separate groups of three rows, and many more patterns reduce to these by contraction.
Theorem~6.2 is verified in Lean, by the proof printed here and in Appendix~\FRA. For groups of three rows it uses an exact computation, which the kernel of Lean repeats.

\lead{Units.} Give every label the mass $1/d$. Then a row has mass $2$, and the neighbours of a label have mass at most $1$.
We also allow labels of other positive masses, as long as these two conditions hold. For a set $D$ of labels let $|D|$ be its mass. Let $Z(G)$ be the sum,
over the independent transversals, of the products of the masses of their labels. For equal masses $\IT(G)=d^nZ(G)$, so the
conjecture says $Z(G)\ge2$. Let $n(G)$ be the number of rows and $e(G)$ the mass of the conflicts, that is, the sum of
$\mu(x)\mu(y)$ over the conflicting pairs in different rows. Conflicts inside a row are ignored.

\subsection*{\FR.1\quad Contracting a complete link}

A \emph{complete link} consists of sets $L$, $L'$ of mass $1$ in two different rows such that every label of $L$ conflicts with
every label of $L'$. By the degree bound the labels of $L$ and $L'$ have no other conflicts. Let $P$ and $Q$ be the other halves
of the two rows, $P$ in the row of $L$. To \emph{contract} the link means to replace the two rows by the single row $P\cup Q$ (Figure~\FRfig).
Conflicts between $P$ and $Q$ now lie inside a row and are ignored. This step is known (Section~\FR.5). The ring with $n$ rows becomes the ring with $n-1$ rows.

\fig{\FRfig}{\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{half/.style={minimum width=17mm,minimum height=7mm,inner sep=0pt,font=\small}}
\node[half,fill=sea] (P) at (0,0) {$P$};\node[half,fill=jade,text=white] (L) at (1.7,0) {$L$};
\node[half,fill=jade,text=white] (M) at (4.3,0) {$L'$};\node[half,fill=sea] (Q) at (6,0) {$Q$};
\foreach \a in {-.2,0,.2}{\foreach \b in {-.2,0,.2}{\draw[jade,line width=.5pt] ([yshift=\a cm]L.east)--([yshift=\b cm]M.west);}}
\draw[clay,densely dashed,line width=.7pt] (P.south)--++(-.3,-.6) (P.south)--++(.3,-.6) (Q.south)--++(-.3,-.6) (Q.south)--++(.3,-.6);
\draw[ink,line width=.8pt,-{Stealth[length=5pt]}] (7.4,0)--(8.3,0);
\node[half,fill=sea] (P2) at (9.7,0) {$P$};\node[half,fill=sea] (Q2) at (11.4,0) {$Q$};
\draw[clay,densely dashed,line width=.7pt] (P2.south)--++(-.3,-.6) (P2.south)--++(.3,-.6) (Q2.south)--++(-.3,-.6) (Q2.south)--++(.3,-.6);
\end{tikzpicture}}{Contracting a complete link. A transversal of the smaller graph that uses a label of $P$ can be completed by any label
of $L'$, and one that uses a label of $Q$ by any label of $L$. The dashed conflicts with other rows stay.}

\stmt{LEMMA \FR.1}Let $G'$ arise from $G$ by contracting the complete link $L$, $L'$. Then $G'$ has one row less, its rows have mass $2$, the neighbours of a label have mass at most $1$, and
$Z(G)\ge Z(G')$.\upr

\pf Only the last claim needs a proof. The labels of $L$ and $L'$ have no conflicts outside the link. So a transversal of $G'$ that uses a label of $P$ can be completed by every label of $L'$, and one that uses a label of $Q$ by every label of $L$.
Both sets have mass $1$, and different choices give different transversals of $G$.\pmark

\subsection*{\FR.2\quad The theorem}

Join two rows of $G$ if there is a conflict between them. When we speak of components or trees of rows, we mean this graph on the rows.

\thm{\FR.2}{OneFreeRow.one_free_row}
Suppose some row of $G$ can be removed such that the remaining graph, after contracting complete links any number of times, falls into components each of which
has at most three rows or is a tree of rows. Then $\IT(G)\ge2d^n$.\upr

The removed row may conflict with all others. The number of components and the size of the trees are not limited. For example, the other rows may form any number of separate triangles, or any forest. For $n\le4$ the hypothesis always holds, so the theorem contains the conjecture for at most four rows.

We need lower bounds for the components after the neighbours of a label of the removed row have been deleted.

\stmt{LEMMA \FR.3}Let $D$ be a set of labels of $G$ with $|D|\le1$.\\
\textup{(a)} If $G$ has at most three rows, then $Z(G-D)\ge2^{\,n(G)-e(G)-|D|}$.\\
\textup{(b)} If $G$ is one row, or a tree of at least three rows, then $Z(G-D)\ge2-|D|\ge2^{1-|D|}$.\upr

The proof is in Appendix~\FRA. Part (b) and the case of at most two rows in (a) are proved by hand. \textbf{For three rows the proof of (a) ends with one polynomial identity that a computer found.} The kernel of Lean checks it, and so do two separate programs in exact fractions (Appendix~C). For a tree of two rows the first inequality in (b) can fail, but (a) applies.

\lead{Proof of Theorem \FR.2.} Let $R$ be the removed row. By Lemma~\FR.1 we may contract first. So let every component of $G-R$ have at most three rows or be a tree of rows. Let $e_R\le2$ be the mass of the conflicts of $R$, and let $c$ run through the components, with $n_c$ rows and conflict mass $e_c$.
For a label $x$ of $R$ let $t_c(x)$ be the mass of its neighbours in $c$, so $\sum_ct_c(x)\le1$. Put $m_c=\sum_{x\in R}\mu(x)t_c(x)$, so $\sum_cm_c=e_R$.

If $x$ is chosen, its neighbours are deleted, and by Lemma~\FR.3 the component $c$ still has transversals of mass at least $2^{g_c-t_c(x)}$. Here
$g_c=n_c-e_c$ in case (a) and $g_c=1$ in case (b). In both cases
\[
g_c\ \ge\ \tfrac12m_c .
\]
In case (a) the sum of the degrees over the rows of $c$ is $2e_c+m_c\le2n_c$, and in case (b) $m_c\le e_R\le2$. Once $x$ is chosen, the components are independent.
The function $2^{-t}$ is convex and $R$ has mass $2$, so
\[
Z(G)\ \ge\ \sum_{x\in R}\mu(x)\,2^{\sum_c(g_c-t_c(x))}\ \ge\ 2\cdot2^{\sum_c(g_c-m_c/2)}\ \ge\ 2.\qquad\textcolor{jade}{\blacksquare}
\]

The proof works for every class of components for which $Z(G-D)$ satisfies the bound in (a), or $Z(G-D)\ge2^{1-|D|}$. No computer is needed if no component contracts to a triangle of rows, because a
connected graph of three rows without a triangle is a tree.

\subsection*{\FR.3\quad Two labels in different rows}

By Theorem~10.1 a label $x$ may lie in fewer than $d^{n-1}$ independent transversals. Write $N_x$ for their number. For up to four rows, two such labels can never lie in different rows.

\thm{\FR.4}{OneFreeRow.two_labels}
Let $n\le4$, and let $x$, $y$ be labels in different rows, adjacent or not. Then $N_xN_y\ge d^{2n-2}$, and so $N_x+N_y\ge2d^{n-1}$.\upr

\pf Let $x$ lie in row $i$ and $y$ in row $j$, and let $e_k$ be the mass of the conflicts of row $k$. Remove row $i$ and the neighbours of $x$, of mass at most $1$. The other rows have
conflict mass $e-e_i$, where $e=e(G)$, so Lemma~\FR.3(a) for $n-1\le3$ rows gives $N_x\ge d^{n-1}2^{(n-1)-(e-e_i)-1}$. The same holds for $y$. The two exponents add up to
$2(n-2)-2e+e_i+e_j$. This is at least $0$, because $2e=\sum_ke_k\le e_i+e_j+2(n-2)$.\pmark

The Lean proof takes the same steps.

If the inequality $N_x+N_y\ge2d^{n-1}$ holds for some $n$, then so does the conjecture: match the labels of two rows one to one and add the $2d$ inequalities, which gives $2\IT(G)\ge4d^n$. For $n\le4$ this
is a new proof of a known case (\cite{CHKW} for $n\le3$, BeiningWu \cite{BW} for $n=4$). We do not know whether Theorem~\FR.4 holds for more rows. Heuristic searches with exact counts, in several families of graphs with small $d$ and up to nine rows, found no exception. For two labels of the same row it is false.

\subsection*{\FR.4\quad Merging along dense links}

Complete links are not the only ones that can be removed in this way. We use the units and the notation of this section. For two rows $M,Q$ let $N'(v)$ be the set of neighbours of $v$ outside $M\cup Q$. A pair $(m,q)\in M\times Q$ is \emph{admissible} if $m$ and $q$ are not in conflict and $N'(m)\cup N'(q)$ has mass at most~$1$.

\stmt{LEMMA \FR.5}Let $\tau\ge0$ be a function on the admissible pairs with
\[
\sum_q\tau(m,q)=\mu(m),\qquad\sum_m\tau(m,q)=\mu(q),\qquad \tau(m,q)\le\mu(m)\mu(q) .
\]
Replace $M$ and $Q$ by one row, whose labels are the pairs $(m,q)$ with $\tau(m,q)>0$, with mass $\tau(m,q)$ and neighbours $N'(m)\cup N'(q)$. The new graph $G'$ has one row less, its rows have mass $2$, the neighbours of a label have mass at most $1$, and $Z(G)\ge Z(G')$.\upr

\pf The new row has mass $\sum_m\mu(m)=2$. A label outside $M\cup Q$ loses its neighbours in $M$ and $Q$, and gains pairs of at most the same total mass, since the pairs that contain $m$ have mass $\mu(m)$, and those that contain $q$ have mass~$\mu(q)$. Now fix an independent choice of labels in the other rows. In $G$ it can be completed by every pair $(m,q)$ without conflict such that $m$ and $q$ have no neighbour among the chosen labels. The mass of these pairs is the sum of $\mu(m)\mu(q)$. In $G'$ it is the sum of $\tau(m,q)\le\mu(m)\mu(q)$ over the admissible ones among them.\pmark

For a complete link between $L$ and $L'$ the function $\tau=\mu\times\mu$ on $P\times L'$ and on $L\times Q$ gives Lemma~\FR.1. In Theorem~5.2 the law $\tau$ may have a larger density, as long as its information is at most $\log2$. But there one needs the bound for $G'$ with all weights $w$, and we do not know this bound for graphs with an arbitrary row. Here $w=1$ is enough.

By the theorem of maximal flow and minimal cut, $\tau$ exists if and only if for all $S\subseteq M$ and $T\subseteq Q$ of masses $s$ and~$t$ the admissible pairs in $S\times T$ have mass at least $s+t-2$. In the units of this section a link is dense if the labels of $M$ have neighbours of mass at least $x$ in $Q$, those of $Q$ have neighbours of mass at least $y$ in~$M$, and $x+y\ge1$. Then $N'(m)$ and $N'(q)$ have masses at most $1-x$ and $1-y$. So all pairs without conflict are admissible.

For a dense link between $M$ and $Q$ let $E$ be the mass of its conflicts, and for $S\subseteq M$, $T\subseteq Q$ of masses $s,t$ let $f(S,T)$ be the mass of the pairs in $S\times T$ without conflict. Put
\[
\varphi=\max_{S,T}\bigl(s+t-2-f(S,T)\bigr),\qquad \gamma=\max\Bigl(1,\ \max_{s+t>2}\frac{s+t-2}{f(S,T)}\Bigr).
\]
For $S=M$ and $T=\emptyset$ the first bracket is $0$, so $\varphi\ge0$. We call $\varphi$ the \emph{loss} of the link. If $\varphi=0$, then $\tau$ exists. Otherwise we can delete labels of mass $\varphi$, or let $\tau$ have density up to~$\gamma$.

\stmt{THEOREM \FR.6}Suppose some row $R$ of $G$ can be removed such that the remaining graph, after merging pairs of rows any number of times, each time along a link that is dense or complete at that moment, falls into components each of which has at most three rows or is a tree of rows. Give each merge a cost by Table~6.1, and let $\Phi_c$ be the sum of the costs in the component~$c$. If after the merges every label of $R$ has neighbours of mass at most $1-\Phi_c$ in~$c$, for every~$c$, then $\IT(G)\ge2d^n$.\leanend{MergeDense.bound_of_merges, merge_of_...}

It is enough that the condition on $R$ holds before the merges: as in Lemma~\FR.5, a merge does not increase the mass of the neighbours of a label in another row.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright}p{0.58\linewidth}>{\raggedright}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.14\linewidth}@{}}
\toprule
\textsf{\textbf{Link at the moment of the merge}} & \textsf{\textbf{Component ends as}} & \textsf{\textbf{Cost}}\\
\midrule
complete & any & $0$\\
regular: all degrees are equal, and at least $\frac12$ & any & $0$\\
dense, and all degrees are at most $\kappa=2\sqrt2-2=0.828\ldots$ & any & $0$\\
dense with $\gamma\le2^{E-1}$; for $d\le3$ every dense link between two rows of $G$ & at most three rows & $0$\\
any other dense link & any & $\varphi\le\frac14$\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{6.1}{The cost of a merge. Degrees are masses of neighbours in the other row of the link.}

If all costs are $0$, there is no condition on~$R$. For rows of $2d$ labels it is also enough that each component needs at most $k\le3$ merges of positive cost and that no label of $R$ has more than $(1-\frac k4)d$ neighbours in it. A merge changes the other links of $M$ and~$Q$. A dense link stays dense, as in the proof of Theorem~5.1, but its largest degree can grow, a regular link can lose its regularity, and the labels of the new row have other masses. So the cost is to be found again before each merge. If the merged pairs are disjoint, the links of $G$ decide.

For $d\le2$ the conjecture is known for all graphs. So in the second half of the fourth line only $d=3$ is new, and there the third line already covers the dense links in which no label has three neighbours in the other row.

\stmt{LEMMA \FR.7}For every dense link the following holds.\\
\textup{(a)} $f(S,T)\ge s+t-2$ if $s\le1$ or $t\le1$.\\
\textup{(b)} $\varphi\le\frac14$ and $\varphi\le E-1$, and $\gamma$ is finite.\\
\textup{(c)} If the link is regular, or all its degrees are at most~$\kappa$, then $\varphi=0$ and $\gamma=1$.\\
\textup{(d)} If all labels have mass $\frac1d$ with $d\le3$, then $\gamma\le2^{E-1}$.\upr

\pf Every degree in the link is at most~$1$.

(a) We have $f\ge s(t-1)$, and $s(t-1)-(s+t-2)=(1-s)(2-t)\ge0$ for $s\le1$. The case $t\le1$ is the same.

From now on let $s=1+a$ and $t=1+b$ with $0<a\le b\le1$, by (a) and by symmetry. Let $C$ be the mass of the conflicts in $S\times T$, so $f=(1+a)(1+b)-C$, with $C\le s$ and $C\le E$.

(b) From $C\le s$ we get $f\ge(1+a)b>0$, so $\gamma$ is finite, and $s+t-2-f\le a+b-(1+a)b=a(1-b)\le a(1-a)\le\frac14$. From $C\le E$ we get $s+t-2-f\le a+b-(1+a)(1+b)+E\le E-1$. If $x$ and $y$ are the least degrees in $M$ and~$Q$, then $E\ge2\max(x,y)\ge1$, so both bounds hold for $\varphi=0$ too.

(c) Let all degrees be at most~$\kappa$. Then $f\ge s(t-\kappa)$. The difference $s(t-\kappa)-(s+t-2)$ does not decrease in $t$, and for $t=s$ it is $s^2-(2+\kappa)s+2\ge0$, because $(2+\kappa)^2=8$.
Now let all degrees be equal to $x\ge\frac12$. The link has conflicts of mass $2x$. Those that meet $M\setminus S$ or $Q\setminus T$ have mass at least $x(1-a)+x(1-b)-(1-a)(1-b)$. So $C\le x(a+b)+(1-a)(1-b)$, and
\[
f\ \ge\ (1+a)(1+b)-(1-a)(1-b)-x(a+b)=(2-x)(a+b)\ \ge\ a+b=s+t-2 .
\]

(d) Let $\gamma>1$, and let $S,T$ attain it. With $x$, $y$ as in (b), $x+y\ge1$, and the conflicts outside $S\times T$ have mass at least
\[
\max\bigl(x(1-a),\,y(1-b)\bigr)\ \ge\ O:=\frac{(1-a)(1-b)}{2-a-b}\qquad(O=0\text{ for }a=b=1).
\]
So $E\ge C+O$, and it is enough that $\log_2\frac{a+b}{(1+a)(1+b)-C}\le C-1+O$. The left side minus the right side is convex in~$C$. We have $1+ab<C\le1+a$, because $\gamma>1$. For $C=1+ab$ the left side is $0$ and the inequality holds. So it is enough to have it for $C=1+a$:
\begin{equation}\tag{\FR.1}
\frac{a+b}{(1+a)\,b}\ \le\ 2^{\,a+O}.
\end{equation}
The numbers $a,b$ are multiples of $\frac1d$. For $b=1$ the left side is~$1$. For $d\le3$ the other cases are $a=b=\frac12$, with $\frac43\le2^{3/4}$; $a=b=\frac13$, with $\frac32\le2^{2/3}$; $a=\frac13$, $b=\frac23$, with $\frac98\le2^{5/9}$; and $a=b=\frac23$, with $\frac65\le2^{5/6}$.\pmark

\lead{Proof of Theorem \FR.6.} \emph{One merge.} Let $M$ and $Q$ be merged, and let $D$ be any set of labels. Here $G$ may be the graph after earlier merges, or only its component that contains $M$ and~$Q$: leaving out the other rows only removes conflicts, so the same $\tau$ can be used. We find a graph $G'$ with one row less, in which the rows have mass $2$ and the neighbours of a label mass at most~$1$, and a set $D'$ of its labels such that
\begin{equation}\tag{\FR.2}
\begin{aligned}
Z(G-D)&\ \ge\ Z(G'-D'),&|D'|&\le|D|+\varphi&&\text{for a merge of cost }\varphi\ge0,\\
Z(G-D)&\ \ge\ 2^{1-E}Z(G'-D'),&|D'|&\le|D|&&\text{for the fourth line of the table}.
\end{aligned}
\end{equation}
Let first the cost be~$0$. In the first three lines, and in the last line if $\varphi=0$, there is a function $\tau$ as in Lemma~\FR.5, for a complete link the one given after that lemma. In the fourth line, by maximal flow and minimal cut, there is a function $\tau$ on the pairs without conflict with the same sums and with $\tau(m,q)\le\gamma\,\mu(m)\mu(q)$. Merge $M$ and $Q$ with~$\tau$. Let $D'$ consist of the labels of $D$ in other rows and of the pairs that contain a label of~$D$. By the sums of $\tau$, $|D'|\le|D|$. The argument for Lemma~\FR.5, applied to choices in the other rows that avoid $D$, gives (\FR.2), with the factor $\frac1\gamma\ge2^{1-E}$ in the fourth line.

Now let the cost be $\varphi>0$. There is a function $\tau_0$ on the pairs without conflict with $\tau_0(m,q)\le\mu(m)\mu(q)$, with sums at most $\mu(m)$ and $\mu(q)$, and of total mass $2-\varphi$. In both rows a mass $\varphi$ is left over. Pair these two parts in any way, also in pairs with a conflict; this gives a function $\tau_1$ of mass~$\varphi$. The labels of the new row are the pairs with their masses under $\tau_0$ and, separately, under~$\tau_1$, all with the neighbours $N'(m)\cup N'(q)$. The link is dense, so these have mass at most~$1$ for every pair. The sums of $\tau_0+\tau_1$ are $\mu(m)$ and $\mu(q)$. Take $D'$ as before, and add to it all labels from~$\tau_1$. The argument for Lemma~\FR.5, applied to $\tau_0$, gives (\FR.2).

In all cases the mass of the conflicts falls by at least~$E$: those between $M$ and $Q$ disappear, and those with other rows do not grow, by the sums. Here $E\ge1$, also for a complete link. The neighbours of a label in the merged rows do not gain mass. Every label of $M$ and $Q$ occurs in a pair, so linked rows stay linked, and a component stays one component.

\emph{All merges.} The merges do not involve $R$ and are chosen before a label of~$R$. Let $c$ be a component of $G-R$ with $n_c$ rows and conflicts of mass $e_c$ before the merges. For a label $x$ of $R$ let $t_c(x)$ be the mass of its neighbours in $c$ after the merges, and $m_c=\sum_x\mu(x)t_c(x)$. This is at most the same sum before the merges. Let a label $x$ of $R$ be chosen. We apply (\FR.2) to all merges in~$c$, beginning with the set $D$ of the neighbours of $x$ in~$c$. At the end the deleted labels are the neighbours of $x$ and labels of mass at most $\Phi_c$, together at most $t_c(x)+\Phi_c\le1$, and Lemma~\FR.3 applies. We show that $c$ still has transversals of mass at least $2^{g_c-t_c(x)}$ with $g_c\ge\frac12m_c$. The rest is the proof of Theorem~\FR.2.

If $c$ ends with at most three rows, we use Lemma~\FR.3(a). In each merge the number of rows minus the mass of the conflicts grows by at least $E-1$. This pays for the factor $2^{1-E}$ in the fourth line, and for the loss in the last line, because $\varphi\le E-1$. So we may take $g_c=n_c-e_c$, and $2e_c+m_c\le2n_c$, because this holds before the merges.

If $c$ ends as a tree with more rows, no factor occurs, and Lemma~\FR.3(b) gives $g_c=1-\Phi_c$. By the condition on~$R$, $m_c\le2(1-\Phi_c)$.\pmark

One can also first merge pairs of rows by Lemma~\FR.5, along any links that have a function $\tau$, and then apply the theorem to the graph~$G'$: we have $Z(G)\ge Z(G')$, and the proof holds for all positive masses. Only the statement for $d\le3$ in Table~6.1 needs labels of equal mass.

\lead{An example.} Let $d=4$. We take a row $R$ and four copies of a component with the seven rows $A_1,A_2,A_3,B_1,B_2,C_1,C_2$. All rows have the labels $0,\dots,7$, taken mod~$8$. In each copy the label $i$ is in conflict with $i$ and $i+1$ in the links $A_1A_2$, $A_2A_3$, $B_1B_2$, $C_1C_2$, and with $i+k$ in the link number $k$ of the list
\[
A_1B_1,\ B_1C_1,\ C_1A_3,\ A_3B_2,\ B_2C_2,\ C_2A_1\qquad(k=0,\dots,5),
\]
where for $A_1B_1$ only $i=4,\dots,7$ are used. In each copy the label $x\le3$ of $R$ is in conflict with the label $x$ of $A_1$, and the label $4+x$ of $R$ with the label $x$ of~$B_1$. So every label has exactly four conflicts. The links of the first kind are regular of degree $\frac d2$. The rows $A_1$ and $A_3$ are not linked. So after $A_1$ and $A_2$ are merged, a new label $(m,q)$ has the neighbours of $q$ in $A_3$, and every label of $A_3$ keeps neighbours of mass $\frac12$ in the new row. The link is still regular, and the second line of the table applies again. Without $R$, each copy is merged in this way to three rows $A,B,C$, which are linked in a triangle, and Theorem~\FR.6 applies.

Theorem~5.1 does not apply, because the groups of dense links do not form a forest. Theorem~\FR.2 does not apply either: there is no complete link, and whichever row is removed, a component with a cycle and more than three rows remains. After the merges there are still $13$ rows, so Theorem~9.1 does not help. The number of independent transversals is $8\cdot276608^4$, about $81\,000$ times the bound $2\cdot4^{29}$. So the example shows which graphs the theorem reaches, not a case in which the bound is nearly sharp.

\lead{Dense links of positive cost.} Let $0<a\le\frac12$. Let $S$ and $T$ have mass $1+a$, with a regular link of degree $1$ between them, and let the other labels, of mass $1-a\ge\frac12$ in each row, have neighbours of mass $\frac12$ among themselves. This link is dense. The pairs without conflict in $S\times T$ have mass $(1+a)a$, and $s+t-2=2a$. So $\varphi\ge a(1-a)$, and for $a=\frac12$ the bound $\frac14$ is attained. For $d=4$ and $a=\frac14$ we have $\gamma\ge\frac85$ and $E=1+a+\frac12(1-a)=\frac{13}8$, but $2^{5/8}<1.55$. So the fourth line does not cover all dense links for $d=4$. For larger trees its proof does not work, because the bound in Lemma~\FR.3(b) does not contain~$e$.

\subsection*{\FR.5\quad Earlier work}

The case in which the other rows form a forest was also treated by science-prince \cite{SPc}. They prove it when the forest has at least two components or a row with at least three neighbours in the forest. Their argument counts leaves and is shorter than ours. What remains is mainly one row together with a single path. The same note contains the case of a graph of rows with one cycle. For patterns without
an arbitrary row, science-prince's theorem on cactus graphs \cite{SPa} contains all forests.

In the companion paper \cite[Theorem~A.1]{CR} one row is arbitrary and the others may form cycles of any length, but every label in them has neighbours in at most one other row.

Theorem~\FR.2 and Theorem~5.1 on dense links do not contain each other: here links must be complete to be contracted, and there no row is arbitrary. Theorem~\FR.6 contains Theorem~\FR.2, and allows all dense links of Theorem~5.1, but some of them only with a condition on the removed row.
We found no earlier version of Theorem~\FR.2 for components with a triangle, or of Theorem~\FR.4. Contracting a complete link is known. Buys, Kang and Ozeki \cite[Section~2.1]{BKO} use a more general step for reconfiguration, with the same way to complete a transversal, and Haxell and Wdowinski \cite[proof of Theorem~19]{HWc} use it for existence. In a search on 23~December 2026 we found no earlier step that merges two rows along a link that is not complete and keeps a lower bound for the number of transversals. Before, on 22~December, we searched the web and the public notes of science-prince, and read the statement of the
counting results in \cite{CHKW}. We claim no priority beyond that search.

\stitle{7}{Weak links}

In this section a label may have neighbours in many rows, but only few in each single row. Then the choices in different rows are nearly independent, and the count is much larger than $2d^n$.

\subsection*{7.1\quad Every link is weak}

\thm{7.1}{Transversals.sparse_count}
There is an absolute constant $\delta>0$ such that for all $n,d\ge1$: if $G$
has maximum degree at most $d$ and every label has at most $\delta d$ neighbours
in each row other than its own, then $\IT(G)\ge2d^n$.\upr

\pfs The proof samples. Choose $m$ \emph{slots} per row and fill each slot
independently with a uniform label of its row, repetitions allowed; slots
conflict when their labels do. Call a partial sample \emph{good} if every slot
has at most $m\deg(v)/r+\eta m$ sampled neighbours in total and at most
$m\ell/r+\eta m$ in any one row, where $r=2d$, $\ell$ is the local degree and
$\eta=m^{-1/4}$. An induction over the slots shows that inserting one slot
loses at most a factor $e^{-1/m^2}$ of the probability of being good. The key
point is to charge each failure to an actual sampled edge, which removes any
dependence on $n$ and $r$ [\lean{SampleControl}, \lean{SampleAlarm},
\lean{SampleMass}]. A good sample is a graph with small relative local degree, for
which a batch argument with a conditional moment bound in the style of the
local lemma counts its independent transversals [\lean{Condition},
\lean{LoadMoment}, \lean{BatchCount}]; transversals of slots transfer exactly
to the original count [\lean{SampleCount}]. The formal proof uses deliberately
conservative parameters ($m=2D$ with $D=10^{64}$), giving a cutoff
$\delta=1/(2\cdot10^{32})$.\pmark

\subsection*{7.2\quad Average degrees}

If the local degrees are $o(d)$, the exact base of the count is known, and the maximum degree can be replaced by the average degree in each row.

\thm{7.2}{AverageDegree.average_degree_count, average_degree_sharp}
Let $c>1$ and $\varepsilon>0$, and put $I(c)=c\log c-(c-1)\log(c-1)-1$. There is $\delta>0$ such that the following holds for all $n$, $r$ and all real $d>0$ with $r\ge(c-\delta)d$. Let $G$ have $n$ rows of $r$ labels. Suppose that in every row the average degree is at most $d$, and that no label has more than $\delta d$ neighbours in any one other row. Then
\[
\IT(G)\ \ge\ \bigl(d\,e^{I(c)-\varepsilon}\bigr)^n .
\]
The base is best possible: for all large integers $d$ and all $k$ there is a graph with $n=k(d+1)$ rows of $\lceil cd\rceil$ labels, all degrees equal to $d$ and at most one neighbour of a label in each row, that has at most $(d\,e^{I(c)+\varepsilon})^n$ independent transversals.\upr

For rows of $2d$ labels the base is $4d/e$, up to a factor close to $1$. The maximum degree is not bounded in the hypothesis. Where the number comes from: $I(c)=\int_0^1\log(c-x)\,dx$. Choose the labels row by row. When a fraction $x$ of the rows has been treated, a typical label has lost a fraction $x$ of its neighbours, and another row still has about $(c-x)d$ labels without a chosen neighbour.

\pfs The proof makes this precise with batches of rows. The Lean modules are named in brackets.

\emph{Bounded rows.} First remove from every row the labels of largest degree, a small fraction of the row, so that all degrees are at most $Md$ for a constant $M$ [\lean{Main}]. Then replace every row by $m2^j\ge r$ random labels of the row, drawn independently and with repetition. In the same way halve the number of labels $j$ times, until the rows have a fixed size $m$. On average the count changes by the exact factor. By the local lemma, enough of the samples keep the degrees, the degrees into single rows and the average degrees of the rows in proportion, up to errors that add up like a geometric series [\lean{Sampling}, \lean{Halving}].

\emph{One batch.} Suppose $k$ batches remain. Colour the remaining rows with $k$ colours such that every label has almost the same number of neighbours in each colour [\lean{Colouring}], and treat the colour with the most rows. Choose labels in these rows independently and uniformly. Two things can go wrong: two chosen labels are adjacent, or in another row too many labels of degree less than $h$ get a chosen neighbour, for some number~$h$. A local lemma that combines both kinds of events, the second kind through exponential moments, shows that a fraction of at least $e^{-\eta}$ per row of all choices avoids them all, with a small $\eta$ [\lean{Condition}, \lean{Selection}]. The losses are therefore in proportion at every threshold $h$ at once. So if in each other row we keep the survivors of least degree, in the number that we can guarantee, their average degree is, up to a small error, no larger than that of the full row [\lean{Rows}]. Their degrees into the remaining rows are smaller by the factor $1-\frac1k$, up to a small error, since the neighbours in the treated colour no longer count [\lean{Batch}].

\emph{The sum.} With $K$ batches in total, and measured in the original scale, the rows have about $(c-\frac jK)d$ labels before batch $j+1$, and each row treated then contributes a factor of about this size. The logarithms add up to a Riemann sum for $I(c)$ [\lean{Induction}, \lean{Main}].

\emph{The example.} Take $k$ groups of $d+1$ rows with the same $r=\lceil cd\rceil$ labels, and join equal labels of different rows in a group. An independent transversal chooses different labels in each group, so there are $\bigl(r(r-1)\cdots(r-d)\bigr)^k$ of them [\lean{Cliques}].\pmark

\lead{Earlier work.} Under conditions on average and local degrees, Glock and Sudakov \cite{GS} and Kang and Kelly \cite{KK} proved that independent transversals exist. Repeated halving appears in Loh and Sudakov \cite{LS}. For rows of $r$ labels, maximum degree at most $(1-\varepsilon)r$ and local degrees at most $\gamma r$, with a small $\gamma>0$ and large $r$, Tang and Zhao \cite[Theorem~1.3]{TZb} construct a random partition of the graph into $r$ numbered independent transversals, such that any $t$ labels lie in $t$ prescribed ones with probability at most $(A/r)^t$. This implies that there are at least $(r/A)^n$ independent transversals. The constant $A$ depends on $\varepsilon$ and is not specified. Theorem~7.2 gives the exact base, but it says nothing about partitions.

\subsection*{7.3\quad Small groups of rows with weak links between them}

Suppose the rows fall into small groups. Inside a group the links may be as strong as the
degree bound allows, provided they have the forest structure of Theorem~5.1. Between groups all links are weak: a label has only
a small fraction of $d$ neighbours in any one row of another group. Then the conjectured bound
$2d^n$ holds. Every row may have weak links to any number of other rows, in any pattern.

This is new only for large $d$. How weak the links must be depends on the group size $k$ through a constant
$\delta_k$, which comes from a limit argument and has no explicit value. If $d<1/\delta_k$, then
``at most $\delta_kd$ neighbours'' means none, the groups do not interact, and Theorem~5.1
already gives the bound. In particular the theorem does not settle $d=3$. Theorems~7.3 to~7.5 are verified in Lean (Appendix~D).

\thm{7.3}{WeakLinks.small_groups}
For every $k\ge1$ there is $\delta_k>0$ such that the following holds for all $d\ge1$ and all $n>k$. Let $G$ have maximum
degree at most $d$ and $n$ rows of $2d$ labels. Call a link \emph{heavy} if some label has more than
$\delta_kd$ neighbours across it. Suppose that every component of the graph of heavy links has at most $k$ rows, and that in each
component the groups formed by the dense links are joined by the other heavy links as a forest.
Then $\IT(G)\ge2d^n$.\upr

For example, the heavy links may form any forest of rows whose components have at most $k$ rows.
For $k=1$ there are no heavy links, and the theorem is Theorem~7.1, which has a Lean proof with an explicit constant. A
single component without weak links is Theorem~5.1.

\lead{The idea.}
Choose the transversal in many small batches of groups. In each group we do not choose the rows independently, but by a
law that avoids all conflicts inside the group and still gives every label the same probability. Weak
links make the losses in the other groups predictable, by the law of large numbers. If a label has $\theta d$ neighbours outside its
group, it survives until a uniformly random time $u\in[0,1]$ with probability about $(1-\frac u2)^\theta$. On average this costs
\[
-\theta\int_0^1\log\bigl(1-\tfrac u2\bigr)\,du=\kappa\theta,\qquad \kappa=1-\log2=0.3068\ldots
\]
So a conflict inside a group makes the law of the group less random, but it also saves outside conflicts. In the
forest structure of Theorem~5.1 the saving wins: the count gains a factor $4/e$ for each
group, on top of one factor $d$ for each row. Two groups gain $16/e^2>2$.

All logarithms are natural and $\operatorname H$ is entropy. A \emph{block} is a set of rows. For a law $\nu$ on the
choices of one label from each row of a block $B$, its density $f$ is taken with respect to the uniform law on these choices.

\thm{7.4}{WeakLinks.blocks_with_weak_links}
For all $k$, $F$ and $\varepsilon>0$ there is $\delta>0$ such that the following holds for all $d,n\ge1$. Let $G$ have maximum degree at most $d$
and $n$ rows of $2d$ labels, divided into blocks of at most $k$ rows. Call a link \emph{light} if every label of either row has at most
$\delta d$ neighbours in the other. Let all links between different blocks be light. For each block $B$ let $\nu_B$ be a law on the
choices of one label from each row of $B$, with density at most $F$, under which every label has probability exactly $1/(2d)$. Suppose that a
choice of positive probability contains conflicts only on light links. Let $\theta(v)d$ be the number of neighbours of $v$ outside its block. Then
\[
\log\IT(G)\ \ge\ \sum_B\operatorname H(\nu_B)-\kappa\sum_i\frac1{2d}\sum_{v\in V_i}\theta(v)-\varepsilon n .
\]
\upr

The constant $\kappa$ is best possible already for $k=1$: if the rows are joined in disjoint copies of $K_{d+1}$, the count has base
$4d/e+o(d)$ (Section~7.2).

\lead{Laws inside a component.}
We need Theorem~5.3 in a form that notices when few pairs are forbidden.

\thm{7.5}{WeakLinks.bounded_density}
In Theorem~5.3 let $\alpha$ be the mass of the pairs outside $R$. The law constructed there has density at most $4$, and
\[
I\ \le\ (2\log2-1)+4\kappa\alpha .
\]
\upr

\pf The density is $f=a_i+b_j-c$ on $R$ with $a_i,b_j\ge c\ge0$ and $\mathbb Ea=\mathbb Eb=1$. On the pairs of $R$ in row $i$ we have $f\ge a_i$. They have mass
$s_i\ge\frac12$, and $f$ integrates to $1$ over them, so $a_i\le1/s_i\le2$. Likewise $b_j\le2$, and so $a_i+b_j-c\le4$ on all pairs. In
particular $f\le4$, and
\[
1=\mathbb Ef\ \ge\ \mathbb E(a+b-c)-4\alpha=2-c-4\alpha .
\]
So $\mathbb Ef^2=2-c$ is at most $1+4\alpha$, and it is at most $2$. We know that $I\le\log\mathbb Ef^2$. If $\alpha\ge\frac14$, then
$I\le\log2=(2\log2-1)+\kappa$ suffices. If $\alpha<\frac14$, then $\log y\le y-1$ and $\kappa<\frac12$ give
\[
I\ \le\ \log2+\log\tfrac{1+4\alpha}2\ \le\ \log2-\tfrac12(1-4\alpha)\ \le\ \log2-\kappa(1-4\alpha)=(2\log2-1)+4\kappa\alpha .
\]\pmark

\lead{Theorem 7.4 implies Theorem 7.3.}
Take $\delta_k<\frac12$, so that dense links are heavy, and let the blocks be the components of the heavy links. Consider a component with $k'$ rows.
Delete its light links and merge its rows as in the proof of Theorem~5.1, first along dense links and then along the forest. Each merge uses a law from
Theorem~5.3. Rows without a link between them are chosen independently. Together this gives a law $\nu$ on the choices of one label from each row.
It has uniform marginals and avoids all conflicts on heavy links. Its density is the product of the densities of the merges, so it is at most
$4^{k-1}$, and $\operatorname H(\nu)=k'\log(2d)-\sum I$, summed over the merges.

There are at most $k'-1$ merges, and for each of them we use Theorem~7.5, where $R$ consists of the pairs that are not in conflict. Let $E$ be the number of edges inside the component divided by $4d^2$.
\emph{The masses $\alpha$ of the merges add up to at most $E$.} To see this, consider the total mass of conflicting pairs of labels, summed over all pairs of
rows. At the start it is at most $E$. Merging $M$ into $Q$ removes the pairs between $M$ and $Q$, of mass $\alpha$ for this merge. The rest does not grow: if
$(m,q)$ is in conflict with $x$, then $m$ or $q$ is, and the pairs containing $m$ have together the mass of $m$, and the same holds for $q$.

An edge inside the component is not available outside: the averages of $\theta$ over the $k'$ rows add up to at most $k'-4E$. So the edges inside cancel,
and as $\log2-\kappa=2\log2-1$,
\[
\begin{aligned}
\operatorname H(\nu)-\kappa(k'-4E)&\ge k'\log(2d)-(k'-1)(2\log2-1)-4\kappa E-\kappa(k'-4E)\\
&=k'\log d+(2\log2-1).
\end{aligned}
\]

Let $m$ be the number of components. As $n>k$, we have $m\ge2$ and $m\ge n/k$. Theorem~7.4 with $F=4^{k-1}$ and $\varepsilon=1/(100k)$ gives
$\delta_k$ with
\[
\log\IT(G)-n\log d\ \ge\ m(2\log2-1)-\varepsilon n\ \ge\ m\bigl(2\log2-1-\tfrac1{100}\bigr)\ >\ 2\cdot0.37\ >\ \log2.
\]\pmark

With a single component the gain $2\log2-1$ is less than $\log2$. This is why we assume $n>k$; without weak links
Theorem~5.1 covers that case.

The proof of Theorem~7.4 is in Appendix~B.

\lead{Why the forest condition.}
Theorem~7.4 holds for blocks of any shape, but it needs a law $\nu_B$ with large entropy. We know such laws only for the shapes in Theorem~7.3. For arbitrary
blocks this is as hard as a weak form of the conjecture itself. Suppose that $\IT(G)\ge((1-o(1))d)^n$ as $d\to\infty$, uniformly in $n$, whenever $G$ is a disjoint union of blocks of $k$ rows. Take any graph $H$ of maximum degree at most $d_0$ with $k$ rows of $2d_0$ labels. Replace its labels
by $b$ twins and take $m$ disjoint copies. This gives $(b^k\IT(H))^m\ge((1-o(1))bd_0)^{km}$, and $b\to\infty$ gives $\IT(H)\ge d_0^k$.

\lead{Earlier work.}
The bound $2d^n$ is a case of the conjecture stated in \cite[Conjecture 4]{CHKW}.

\emph{The method.} Glock and Sudakov \cite{GS} and Kang and Kelly \cite{KK} proved that independent transversals exist under average degree conditions when all local degrees are small. Theorems~7.1 and~7.2 are our counting versions, and Appendix~B treats blocks of rows in batches as Section~7.2 treats single rows. It takes one sample of constant size from the law of every block, as the proof of Theorem~7.1 does for single rows. The repeated halving of Section~7.2 appears in Loh and Sudakov \cite{LS}. The laws inside the blocks come from the theorem of Cuckler and Kahn \cite{CK} and from Theorem~5.1.

\emph{Strong and weak links together.} science-prince has three earlier counts that allow both, all with written proofs: the criterion for groups of rows described with Theorem~5.1 \cite{SPa}, a similar one with bounds on the probabilities of single labels \cite[\lean{cluster-conditioning}]{SPb}, and one in which the heavy links form a matching \cite[\lean{typed-cavity-bounds}]{SPb}. They need small total conflict between the groups, or numerical conditions on the links. Theorem~7.3 asks instead for small local degrees and a forest. We see no containment in either direction.

\stitle{8}{Independent halves, coins, and cliques}

\subsection*{8.1\quad Independent halves}

\thm{8.1}{Transversals.independent_half_count}
Suppose every row $V_i$ contains a set $A_i$ of $d$ labels and no two labels in
different sets $A_i,A_j$ are adjacent. Then $\IT(G)\ge2d^n$. More precisely
\textup{(\lean{Transversals.Half.with_correction})},
$\IT(G)\ge2d^n+e\,d^{n-2}$, where $e$ is the number of edges between labels
outside $\bigcup A_i$ in different rows.\upr

\pf Let $B_i=V_i\setminus A_i$. Choosing entirely in the $A_i$ gives $d^n$
transversals. Choosing exactly one label in some $B_i$ and the rest in the $A_j$
gives $nd^n$ candidates, and choosing entirely in the $B_i$ gives $d^n$
candidates. A candidate of the second kind fails only through an edge from its
$B$-label to some $A_j$; a candidate of the third kind fails only through an
edge inside $\bigcup B_i$. Summing degrees over the labels of $\bigcup B_i$
shows that $2e+w\le nd^2$, where $w$ counts edges between $\bigcup A_i$ and
$\bigcup B_i$, and each such edge kills at most $d^{n-2}$ candidates. The union
bound gives $\IT(G)\ge d^n+(nd^n-wd^{n-2})+(d^n-e\,d^{n-2})\ge2d^n+e\,d^{n-2}$
for $n\ge2$; $n=1$ is immediate.\pmark

\subsection*{8.2\quad Rows with two choices}

The next inequality drives a reduction that removes rows with two choices. Give
every label a mass, so that each row has mass two, and replace edges by
conflict probabilities $t_{uv}\in[0,1]$ with $\sum_v m_vt_{uv}\le1$ at every
$u$. The weighted count $Z$ sums, over transversals, the product of the masses
and of the factors $1-t_{uv}$; for a graph with masses $1/d$ the sharp target is
$Z\ge2$.

\thm{8.2}{Transversals.coins}
If $a_i,b_i\ge0$ and $a_i+b_i\le1$ for $i\in s$, then
\[
\prod_{\{i,j\}\subseteq s}\bigl(1-a_ib_j-b_ia_j\bigr)\le\prod_{i\in s}(1-a_i)+\prod_{i\in s}(1-b_i).
\]\upr

In probabilistic terms: toss independent coins that show heads with
probability $a_i$, tails with probability $b_i$ and otherwise abstain. Call a
pair \emph{in conflict} if one coin shows heads and the other tails. The left
side is the product over pairs of the nonconflict probabilities; the right side
is $\Pr(\text{no heads})+\Pr(\text{no tails})$. These two events overlap when
every coin abstains, so the right side counts that outcome twice; it is not the
probability of a single event. The written proof reduces to
$a_i+b_i=1$ by convexity and contracts pairs of coins; the Lean proof is an
algebraic contraction argument.

\lem{8.3}{Transversals.Elimination.eliminate}
Let one row have two choices $p,q$ of mass one. Remove it and replace every
remaining pair $x,y$ in distinct rows by $1-t'_{xy}=(1-t_{xy})(1-a_xb_y-b_xa_y)$,
where $a_x=t_{xp}$ and $b_x=t_{xq}$. The new instance is valid, its degrees
stay at most one, and its weighted count does not exceed the original one.\upr

Theorem~8.2 gives the count, and $\sum_ym_y(a_xb_y+b_xa_y)\le a_x+b_x$ is exactly
the degree released at $x$.

\thm{8.4}{NestedHalves.nested_halves}
If all but at most seven rows can be split into two halves of size $d$ such
that within each half the neighbourhoods are nested by inclusion, then $\IT(G)\ge2d^n$.\upr

\pf Every label has mass $1/d$, so both halves of a row have mass one. As in Section~8.2 we allow conflicts $t_{uv}\in[0,1]$. We call a half \emph{nested} if its labels can be ordered so that $t_{av}$ does not increase along the order, for every label $v$ of another row at the same time.

\emph{Removing a row.} Let $A$ and $B$ be the nested halves of a row. For a label $x$ of another row let $a_x$ and $b_x$ be the means of $t_{px}$ over $p\in A$ and over $p\in B$. Then $a_x+b_x\le1$. Fix labels $x_j$ in the other rows. The functions $p\mapsto1-t_{px_j}$ on $A$ are all monotone in the same direction. So by Chebyshev's sum inequality the mean of their product over $A$ is at least the product of their means, $\prod_j(1-a_{x_j})$. The same holds for $B$, and with Theorem~8.2 the row contributes at least
\[
\prod_j(1-a_{x_j})+\prod_j(1-b_{x_j})\ \ge\ \prod_{i<j}\bigl(1-a_{x_i}b_{x_j}-b_{x_i}a_{x_j}\bigr).
\]
So we may delete the row and replace $t$ by $t'$ with $1-t'_{xy}=(1-t_{xy})(1-a_xb_y-b_xa_y)$, as in Lemma~8.3: the weighted count $Z$ does not increase, and the degrees stay at most one, because $\sum_ym_yb_y$, summed over the labels $y$ of all other rows, is the mean over $p\in B$ of the total degrees of $p$, so at most $1$, and so is $\sum_ym_ya_y$.

\emph{The other rows stay nested.} Let $x,x'$ be labels of one half with $t_{xy}\ge t_{x'y}$ for all $y$. Then $a_x\ge a_{x'}$ and $b_x\ge b_{x'}$, and hence $t'_{xy}\ge t'_{x'y}$ for all $y$.

\emph{At most seven rows.} We remove nested rows until $m\le7$ rows are left, with $m\ge1$, all exceptional rows among them. All conflicts are rational; let $N$ be a common denominator. Replace every label $x$ by copies $(x,i)$ with $i\in\mathbb Z/N$. For every pair of rows choose a random shift $\sigma\in\mathbb Z/N$, uniformly and independently, and for labels $x,y$ of these rows join $(x,i)$ to $(y,j)$ if $j-i-\sigma$ is one of the residues $0,1,\dots,Nt_{xy}-1$. For every choice of the shifts this is a graph with rows of $2dN$ labels and maximum degree at most $dN$, so it has at least $2(dN)^m$ independent transversals, by Theorem~9.1 for $m\ge4$ and by \cite{CHKW} for $m\le3$. The mean of their number is $(dN)^mZ$, since every pair of labels $x,y$ is without conflict with probability $1-t_{xy}$, independently for different pairs of rows. Hence $Z\ge2$.\pmark

The Lean proof takes these steps, with Theorem~8.7 in place of \cite{CHKW}.

\subsection*{8.3\quad Neighbours in different rows are adjacent}

\thm{8.5}{NoOverlap.no_overlap}
Suppose that any two neighbours of a label that lie in different rows are adjacent. Then $\IT(G)\ge2d^n$.\upr

For example, the graph may be a disjoint union of complete multipartite graphs and of arbitrary bipartite graphs between two rows. In terms of list colouring, the theorem covers lists in which the vertices with a common colour induce disjoint cliques.

We use the units of Section~6: a label has mass $1/d$, a row has mass $2$, the neighbours of a label have mass at most $1$, and $Z=\IT(G)/d^n$. We show $Z\ge2$.

\lead{Plan.} The hypothesis leaves only two kinds of components: complete multipartite graphs, and graphs between two rows. We replace each of them by a few weighted choices and keep a lower bound for the count (Steps~1 and~2). What remains is a count for a simple system of weights, Lemma~8.6.

\notebox{sea}{\textbf{Lean.} The formal proof has the same steps, with three simplifications. All conflicts between two rows that involve no label with neighbours in a third row are treated as one resource, without a division into components. A heavy pair (Step~2) is a resource with two slots of mass $\sqrt m$ each, whose product is again the conflict mass. And (8.1) is derived from the inequality for weighted matchings behind Theorem~4.8 instead of stable polynomials. In (8.2) Lean has $0.28$ in place of $0.29$.}

\lead{Step 1: components in at least three rows.} Consider a component of $G$ that meets at least three rows. It contains a path with three labels in three rows, hence a triangle. Let $K$ be a largest complete multipartite subgraph that contains this triangle, its parts being its sets of labels in the different rows. Let $z$ be a label outside
$K$ that is adjacent to some $x$ in $K$. Then $z$ is adjacent to all labels of $K$ in rows other than those of $x$ and $z$. Using one of them in place of $x$, we see that $z$ is adjacent to all labels of $K$ outside its own row. So $K$ was not largest. Hence every component that meets three rows is complete multipartite.

We describe such a component by a \emph{resource}: it has one slot in each of its rows, whose mass is the mass of the component in that row, and at most one of its slots may be chosen. For each slot, the other slots of the same resource have mass at most $1$ together. A label without conflicts is \emph{private}, and so is a slot whose resource has no other slot left.

\lead{Step 2: components in two rows.} Let the component have masses $u$, $v$ in its two rows and conflict mass $m$. Then $m\le\min(u,v,uv)$. If $m\le1$, there are $x\le\min(1,u)$ and $y\le\min(1,v)$ with $xy=m$. We replace the component by a resource with slots $x,y$ and private masses $u-x$, $v-y$. This does not change $Z$.

If $m>1$, we give each row a special slot of mass $m$ and allow the two special slots together with total mass $m^2-m$; the rest is private. Again $Z$ does not change. Such \emph{heavy} pairs are disjoint, since a row has mass $2$. Put $\delta=m-1$ and keep only choices with at least one special slot. Then the two rows can be merged into one: keep all other slots with their masses, add a private
mass $\delta$, and multiply the count by $m$. Indeed, a slot that is not special allows the whole mass $m$ on the other side, and the two special slots together contribute $m\delta$. If a resource now has two slots in the merged row, add their masses. The merged row has mass $2-\delta$ and private mass at least $\delta$.

\lead{Step 3: what remains.} After all these steps the count is at least $\prod(1+\delta)\ge1+D$ times the count of the reduced system, where $D=\sum\delta$. So the theorem follows from the next lemma, since $(1+D)(2-D)\ge2$ for $0\le D\le1$, and $1+D\ge2$ for $D\ge1$.

\stmt{LEMMA 8.6}Let $n$ rows have masses $2-a_i$ with $a_i\ge0$ and private masses $r_i\ge a_i$, and let the other slots belong to resources such that for each slot the other slots of its resource have mass at most $1$. Let $D=\sum a_i$. Then the count satisfies $Z\ge1$, and $Z\ge2-D$ if $D\le1$.\upr

\pf The proof has three parts. Part~1 bounds $Z$ from below by a sum over the resources, which gives $Z\ge1$. Part~2 shows that in a smallest counterexample to $Z\ge2-D$ every row has at most one slot in a resource with two slots. Then the bound of Part~1 is enough, except for a few systems with at most four rows. Part~3 counts these directly.

\emph{Part 1: a lower bound for $\log Z$.} For a resource with slot masses $x_e$ put $p_e=x_e/2$ and $s=\sum p_e\le1$. Let $g(u)=-(1-u)\log(1-u)$ with $g(1)=0$, and
\[
S=s\log2-\sum_eg(p_e)+g(s),\qquad P=\sum_i\tfrac12(r_i+a_i).
\]
We claim
\begin{equation}
\log Z\ \ge\ \sum_{\text{resources}}S+(P-D)\log2 .\tag{8.1}
\end{equation}
Give each slot the probability $p_e$ and the private choice in row $i$ the probability $\frac12(r_i+a_i)$; in each row they add up to $1$. The \emph{capacity} of a polynomial with nonnegative coefficients at exponents $q_e$ is the infimum of its quotient by $\prod z_e^{q_e}$ over positive variables. The product of the row sums
$\sum_ex_ez_e$ has capacity at least $\prod(x_e/p_e)^{p_e}$ at the exponents $p_e$, by the weighted inequality of the means. For a resource with slots $J$ take
\[
Q_J(y)=\prod_{e\in J}y_e+\sum_{e\in J}\prod_{f\in J\setminus e}y_f ,
\]
which at the exponents $1-p_e$ has capacity at least $\exp\bigl(g(s)-\sum_{e\in J}p_e\log p_e\bigr)$, by the same inequality.

The product of all these polynomials is real stable. Now contract the slots one at a time: put $z_e=y_e=z$ and take the coefficient of $z$. This keeps stability. As a function of $z_e$ and $y_e$ the polynomial is
$A+Bz_e+Cy_e+Ez_ey_e$, and stability gives $AE\le BC$. By (4.10) with $X=z_e$ and $Y=1/y_e$, the contraction therefore keeps at least the factor $p_e^{p_e}(1-p_e)^{1-p_e}$ of the capacity. At the end we obtain $Z$, because exactly the chosen slot is missing in the factor of its resource. Multiplying the bounds gives $S$ for each resource.

A private choice enters its row sum as the constant $r_i$, without a variable. It contributes
$q\log(r_i/q)$ with $q=\frac12(r_i+a_i)$, and this is at least $(q-a_i)\log2$, as $\log(2-t)\ge(1-t)\log2$ for $t=a_i/q\in[0,1]$. This proves (8.1).

\emph{The size of $S$.} A resource with $k\ge2$ slots has $s\le\frac k{2(k-1)}$, by adding the conditions on its slots. By concavity of $g$,
\[
\frac{\sum_eg(p_e)-g(s)}s\ \le\ \frac{kg(s/k)-g(s)}s=\sum_{j\ge1}\frac{(1-k^{-j})s^j}{j(j+1)} ,
\]
which increases in $s$. At the largest $s$ each term decreases in $k$. For $k=2$ the maximum is $\log2$, and for $k=3$ it is $3\log\frac43-\frac23\log2$. So
\begin{equation}
S\ge0\text{ always},\qquad S\ge0.29\,s\text{ for }k\ge3,\qquad S\ge\tfrac12(1-s)\text{ for }k=2,\ s\ge\tfrac12 .\tag{8.2}
\end{equation}
The last bound holds because $s\log2-2g(s/2)+g(s)$ is concave, is $0$ at $s=1$ and more than $\frac14$ at $s=\frac12$. Since $P\ge D$, (8.1) and (8.2) give $Z\ge1$.

\emph{Part 2: at most one slot per row in resources with two slots.} Now let $D\le1$ and suppose $Z<2-D$ in an example with as few rows, and then as few slots in resources with two slots, as possible. One row is no counterexample. Suppose a resource with two slots has mass $1$ in row $i$ and $b\le1$ in row $j$. Delete row $i$ and replace the slot in row $j$ by $b$ times the other slots of row $i$, including the private mass. Every choice in the new system
lifts: if row $j$ uses a new slot, take the corresponding slot of row $i$ and the slot of mass $b$ in row $j$; otherwise take the slot of mass $1$ in row $i$. So the count does not increase. The new row has deficit $a_j+ba_i$ and private mass at least $r_j+br_i$, and $D$ does not increase. This contradicts the minimality.

If a row has two slots in resources with two slots, change their masses with a fixed sum. The count is affine in this change, so it does not increase in one of the two directions, and we can go on until one slot has mass $0$ or $1$. Both are excluded: in the first case there are fewer slots, and the second case was just treated. Hence each row has at most one such slot.

\emph{Part 3: the remaining systems.} For $n=2$ there is at most one resource, and $Z\ge(2-a_1)(2-a_2)-1\ge2-D$. Let $n\ge3$. Let $x_i$ be the mass of the slot of row $i$ in a resource with two slots, or $0$, and $E=\sum(1-x_i)$. The slots of all other resources have mass $n+E-2P$ together. So (8.1) and (8.2) give
\begin{equation}
\log Z\ \ge\ 0.145\,(n+E-2D)+\sum_{k=2}S .\tag{8.3}
\end{equation}
As $\log(2-D)\le\log2-\frac D2$, this suffices for $n+E\ge5$. Otherwise $n=3$ with one resource with two slots, or $n=4$ with two of them. Let $E_0$ be the sum of $1-x_i$ over the rows in these pairs, so $n+E=4+E_0$. If (8.3) is not sufficient, then
\[
0.145\,E_0+0.21\,D+\sum_{k=2}S<\log2-0.58<0.114 .
\]
So $E_0<1$, the pairs have $s\ge\frac12$, (8.2) gives $\sum S\ge\frac14E_0$, and therefore $E_0<0.30$ and $D<0.55$.

Keep only the choices that use exactly one of the two slots in each pair. Merge each pair into one row of the remaining choices, each multiplied by the mass of the paired slot at the other end. For a pair $i,j$ this row has mass
\[
x_i(2-a_j-x_j)+x_j(2-a_i-x_i)\ \ge\ 2-a_i-a_j-2(1-x_i)(1-x_j).
\]
There are now two rows, of masses $C_1,C_2\le2$, and $e_1+e_2\le D+\frac12E_0^2$ for $e_i=2-C_i$. A resource that meets both had at least three slots, so two of them came from the same row of the new system. Let $u$ be its mass in that row and $v$ its mass in the other. Before the multiplication the smaller of the two slots saw at least $v+\frac u2$, so $v+\frac u2\le1$, and the multipliers only decrease $u$ and $v$.
Hence $uv\le\frac38(u+v)$: for $u>\frac38$ insert $v=1-\frac u2$ and use $8u^2-13u+6\ge0$. The conflict mass between the two rows is at most $\frac38(C_1+C_2)$, and
\[
Z\ \ge\ C_1C_2-\tfrac38(C_1+C_2)\ \ge\ \tfrac52-\tfrac{13}8\bigl(D+\tfrac12E_0^2\bigr)\ \ge\ 2-D ,
\]
since $\frac58\cdot0.55+\frac{13}{16}\cdot0.09<\frac12$.\pmark

The proof does not treat the case of equality.

\lead{Earlier work.} BeiningWu \cite[note 2903175]{BW} proved the bound when every label has neighbours in at most one other row, a case in which our hypothesis holds trivially. The same note extends the bound to some graphs in which labels have neighbours in several rows, under a condition on probabilities that we have not compared with ours. science-prince \cite[\lean{saturated-rainbow-path-free}]{SPc} has the same structure lemma for labels with exactly $d$ neighbours. There the lemma serves to compare the numbers of independent choices from five and from six of seven rows. We found no earlier version of Theorem~8.5.

\subsection*{8.4\quad Rows linked to at most two others}

Suppose that every row has conflicts with at most two other rows, so that the linked rows form paths and cycles, as in the ring. Then it is enough to bound the average degree in each row.

\thm{8.7}{RingLinks.average_version}
Let $G$ have $n\ge1$ rows $V_1,\dots,V_n$ with $|V_i|\ge2d$. Suppose that every row has conflicts with at most two other rows, and that at most $d\,|V_i|$ edges join $V_i$ to other rows. Then $\IT(G)\ge2d^n$.\upr

More generally, keep the assumption that every row has conflicts with at most two other rows, but let the rows have any sizes. Choose the labels of the rows independently, with any probabilities. If for each row the probabilities of a conflict with the other rows add up to at most $\frac12$, then there is no conflict with probability at least $2/2^n$ (\lean{weighted_version}).

\pfs Consider rows $1,2,\dots$ along a path, let $p_k$ be the probability of a conflict between rows $k$ and $k+1$, and let $Q_k$ be the probability that rows $1,\dots,k$ have no conflict. Since the labels of rows $k$ and $k+1$ are independent of the rows before row $k$, for $k\ge1$
\[
Q_{k+1}\ \ge\ Q_k-p_k\,Q_{k-1},\qquad Q_0=Q_1=1 .
\]
Put $t_k=1-4p_k$, so that $t_{k-1}+t_k\ge0$ by assumption. Comparing with the case of equality, one bounds $2^nQ_n$ from below by the sum of the entries of a product of the matrices $\bigl(\begin{smallmatrix}1&t_k\\1&1\end{smallmatrix}\bigr)$. For a cycle the comparison uses paths from both ends and gives the trace of such a product. Both numbers are at least $2$:
a negative $t_k$ is followed by some $t_{k+1}\ge-t_k$, and the two matrices are treated together. If the last $t_k$ of a path is negative, $t_k\ge-1$ is enough; on a cycle one first rotates the product so that it does not end with a negative $t_k$, which leaves the trace unchanged. Finally the probabilities of the paths and cycles are multiplied.\pmark

\lead{Earlier work.} If every label has at most $d$ neighbours, the bound is due to science-prince, with the case of equality \cite[Section 5]{SPa}. The question when conflict probabilities on a cycle leave a choice without conflict was treated by He et al.\ \cite{He}. Csikv\'ari and Nagy \cite[Theorem 4.4]{CN} give a condition for general graphs of rows, by a comparison with a matching polynomial of the graph of rows. The comparison above is of the same kind.
We found no earlier version of the average form for $n\ge4$.

\subsection*{8.5\quad Removing rows one at a time}

Some rows can be left out of the graph, and then the conjecture need only be proved for what remains.

\thm{8.8}{CoreRows.bound_of_core, blocked_le}
Let $G$ have $n$ rows of at least $2d$ labels. Remove rows one at a time. A row may be removed if every choice of one label from each remaining row blocks at most $d$ of its labels. Suppose that at least one row is left over, and that $\IT(C)\ge2d^{|C|}$ for every component $C$ of the graph on the rows left over, where two rows are joined if there is a conflict between them. Then $\IT(G)\ge2d^n$.

A choice blocks at most $d$ labels of a row if the numbers $D_j$ add up to at most $d$, where $D_j$ is the largest number of neighbours that a label of the remaining row $j$ has in this row.\upr

No bound on the degrees is assumed.

\pf Different components have no conflicts, so their numbers multiply, and the rows left over have at least $\prod_C2d^{|C|}\ge2d^m$ independent transversals, where $m\ge1$ is their number. Put the other rows back in the reverse order. Each time, every independent transversal of the rows present blocks at most $d$ labels of the new row, so it extends in at least $2d-d=d$ ways. The last claim is clear.\pmark

Let now all rows have $2d$ labels and all degrees be at most $d$. Then a row may be removed if it is linked to at most one remaining row. Remove such rows as long as there are any, but keep the last row of each component. By Theorems~6.2 and~9.1 the conjecture holds for $G$ if every component that is left has at most seven rows or contains a row whose removal leaves a forest of rows, as in a cycle of rows. This is \lean{OneLinkRowsCheck.bound_of_one_link}. Rows with several links can be removed too, if the numbers $D_j$ are small enough.

\lead{Earlier work.} The step for a row with one link is due to science-prince, and so is the bound if every component of the graph of rows has at most one cycle, with the cases of equality (\cite{SPa}, \lean{PROGRESS.md}, written proof). Their theorem on cactus graphs contains this case.

\stitle{9}{At most seven rows}

For at most five rows the conjecture was known: \cite{CHKW} for $n\le3$ and BeiningWu \cite{BW} for $n=4$ and $n=5$. science-prince \cite{SPb} gave another proof for $n=4$, with a Lean proof of the count, and showed for $n=4$ and $n=5$ that only the ring attains the bound. The cases $n=6$ and $n=7$ are ours; we know of no earlier proof (search of 23~December 2026). Their proof is in the companion paper \cite{SR}, which also prints BeiningWu's proofs for $n=4$ and $n=5$; the first needs no computer. We state the result here and describe the method, which treats $n=4,5,6,7$ alike and does not use the earlier proofs.

\stmt{THEOREM 9.1}
Let $n\in\{4,5,6,7\}$ and $d\ge1$. A graph of maximum degree at most $d$ with $n$ rows of $2d$ labels has at least $2d^n$ independent transversals, and up to relabelling only the ring attains this.

More generally, give the labels positive weights with sum $1$ in every row, such that the neighbours of every label have total weight at most~$\frac12$. Choose one label from every row, independently and with these probabilities. Then with probability at least $2/2^n$ no two chosen labels are adjacent. Equality holds only for the ring with weights, in which each half of a row has weight $\frac12$.\upr

\lead{Status.} The theorem is verified in Lean, in both forms and with the case of equality; Appendix~D has the names. Independently of Lean, two separate programs check the certificates (Appendix~C).

Let $p$ be this probability, write $m(A)$ for the weight of a set $A$ of labels, and let $s(x)=\frac12-m(N(x))$. With all weights equal to $1/(2d)$ we have $p=\IT(G)/(2d)^n$, so the second part contains the first. For two rows the bound is one line: if $x$ is a random label of the first row, then $p-\frac12=\mathbf E\,s(x)$. For $n=4,\dots,7$ we also write $p-2/2^n$ as a sum of terms that are clearly not negative. There are many terms, and a computer found them.

\lead{The terms.} A \emph{pattern} consists of some labels, each assigned to one of the $n$ rows, and a set of adjacencies between labels of different rows. Take a random order of the rows and independent random labels from the rows that the pattern prescribes. The pattern \emph{occurs} if these labels have exactly the prescribed adjacencies. The same label may be drawn twice. For every graph with weights, whatever its degrees,
\begin{equation}\tag{9.1}
p-\frac2{2^n}=\sum_ja_j\,\mathbf P(H_j)+\sum_jb_j\,\mathbf E\bigl[\mathbf 1_{H'_j}\,s(x_j)\bigr]+\sum_jc_j\,\mathbf E\bigl[\mathbf 1_{H''_j}\,s(y_j)\,s(z_j)\bigr].
\end{equation}
Here $H_j$, $H'_j$ and $H''_j$ are patterns of $n$, $n-1$ and $n-2$ labels; $x_j$ is a label of $H'_j$; $y_j$ and $z_j$ are labels of $H''_j$, possibly the same one; and all coefficients $a_j,b_j,c_j$ are positive rational numbers.

By hypothesis $s(x)\ge0$ for every label $x$. So every term is at least~$0$, and $p\ge2/2^n$. After multiplying out, both sides of (9.1) are combinations of densities of finitely many small graphs, so the identity is a finite comparison of fractions. Identities of this kind are the method of Razborov's flag algebras \cite{Ra}. For $n\le6$ the kernel of Lean makes this comparison itself, with certificates that have fewer terms. For seven rows it checks a shorter certificate, with $652$ terms and $6{,}978$ linear equations between the densities.

If $p=2/2^n$, then all terms of (9.1) vanish. Among them are enough patterns to force every row into two halves, each completely joined to a half of another row, and then the graph is a ring.

The paper \cite{SR} has the details: the size of the identities, the two ways to check them, the Lean proof, and the case of equality (Sections~7 to~9 there).\pmark

Version~3 of this paper proved the case $n=6$ with inequalities between counts of small subgraphs and a much longer computation. With semidefinite programming and other terms the method also gives bounds for four and five rows in which the hypothesis on single labels is replaced by one on the union of the neighbourhoods of two adjacent labels \cite{UC}.

\subsection*{One label in every row}
\providecommand{\hand}{\flushend{\footnotesize\color{muted}[\textcolor{clay}{\sffamily written proof, not formalized}]}}

A single label can lie in fewer than $d^{n-1}$ independent transversals (Theorem~10.1). Now take one label in \emph{every} row and add up. \emph{This part has written proofs. Only identity \textup{(9.4)} and the case $\chi\ge0$ of Lemma~\textup{9.3} are in Lean} (\cite[Section~6.1]{SR}, folder \lean{lean-four-rows}). Units are those of Section~6. Let $\ell(x)\le1$ be the mass of the neighbours of~$x$, and $\nu(x)=N_x/d^{n-1}$, where $N_x$ is the number of independent transversals through $x$ (for other masses, the sum of the products of the masses of the other labels). Let $c_i\ge0$ be the integral of $1-\ell$ over row $i$, so $\sum_ic_i=2(n-e)$, where $e$ is the mass of the conflicts.

\stmt[clay]{THEOREM 9.2} \emph{Let the labels have any masses, as in Section~6, and let $x_i$ be a label of row $i$ for $i=1,\dots,n$. If $n=3$ or $n=4$, or if $n\ge3$ and $d=1$, then}
\begin{equation}\tag{9.2}
\sum_{i=1}^n\nu(x_i)\ \ge\ n+(n-2)(n-e).
\end{equation}
\hand

If each $x_i$ is chosen at random in its row, the mean of $\nu(x_i)$ is $\frac12Z(G)$. So (9.2) for some $n$ and all choices of labels implies $Z(G)\ge2+\frac{2(n-2)}n(n-e)\ge2$, the conjecture for these~$n$. For four rows this is a short proof by hand of a known case (BeiningWu \cite{BW}); there \cite[(6.1$'$)]{SR} has the stronger bound $Z(G)\ge2+2(4-e)$. We do not know whether (9.2) holds for $n\ge5$ and $d\ge2$. Heuristic searches with exact counts, up to nine rows, found no exception; for $n=5$, (9.2) would follow from (9.3) for four rows.

\lead{One label.} Fix $x$ in row $i$. Remove row $i$ and the neighbours of $x$, and let $\mu_x\ge0$ be the mass of the conflicts between neighbours of $x$ and rows other than~$i$. The $n-1$ other rows have lost the mass $\ell(x)$ and keep conflicts of mass $e'=e-(2-c_i)-\mu_x$. For $k$ rows of masses $2-a_i$ with $A=\sum a_i$ and conflicts of mass $e'$ put $\chi=k-A-e'$. Here $k=n-1$, $A=\ell(x)$ and $\chi=(n-e)-c_i+(1-\ell(x))+\mu_x$. Suppose that for $k=n-1$ rows
\begin{equation}\tag{9.3}
A\le1\quad\text{implies}\quad Z\ge1+\chi .
\end{equation}
Then $\nu(x)\ge1+(n-e)-c_i+(1-\ell(x))+\mu_x$. The sum over the $x_i$ gives (9.2), because $\sum_i(n-e-c_i)=(n-2)(n-e)$. For two rows (9.3) holds, as $Z=(2-a_1)(2-a_2)-e'=2-A+\chi+a_1a_2\ge1+\chi$. This proves (9.2) for $n=3$. For $n=4$ we need (9.3) for three rows. The next lemma contains it, since $2-A\ge1$, and since (9.3) is trivial for $\chi\le-1$.

\stmt[clay]{LEMMA 9.3} \emph{Take three rows of masses $2-a_i$, $a_i\ge0$, with loads at most~$1$. If $A\le1$, or if $A\le2$ and $\chi\ge0$, then $Z\ge(2-A)(1+\chi)$.}\hand

\pf Let $c_i$ be the integral of $1-\ell$ over row $i$ and $C=\sum c_i$. As $2e'=6-A-C$, we have $\chi=\frac12(C-A)$. Let $V$ be the sum over all labels of the mass times the product of the loads from the two other rows, and $\Delta$ the mass of the triples of labels that are pairwise in conflict. Each triple occurs three times in~$V$, so $V-\Delta\ge\frac23V$. Inclusion and exclusion, with $2e_{ij}=(2-a_i-c_i)+(2-a_j-c_j)-(2-a_k-c_k)$ for the conflicts between rows $i$ and~$j$, gives
\begin{equation}\tag{9.4}
Z=(2-A)(1+\chi)+\sum_ia_ic_i-a_1a_2a_3+V-\Delta .
\end{equation}
So we have to show $\sum a_ic_i+V-\Delta\ge a_1a_2a_3$. Let $a_1\ge a_2\ge a_3=:\alpha$. We may assume $\alpha>0$.

\emph{Case $\chi\ge0$, $A\le2$.} Then $C\ge A$, and $\sum a_ic_i\ge\alpha C\ge\alpha A\ge\alpha\frac{A^2}4\ge\alpha a_1a_2$.

\emph{Case $A\le1$.} We first show for a link of mass $m$ between two rows, with loads $p$ and $q$ of the labels of its two sides from the other side,
\begin{equation}\tag{9.5}
\int p(1-p)+\int q(1-q)\ \ge\ m(1-m).
\end{equation}
Since $\int p=\int q=m$, the difference of the two sides is $\int p(1-p)+\int_yq_y(m-q_y)$. Let $u_{xy}\in\{0,1\}$ say whether $x\sim y$. Then $m-q_y=\int_x(p_x-u_{xy})\ge-\int_xu_{xy}(1-p_x)$, and as $q_y\le1$ and $\int_yq_yu_{xy}\le p_x$, the second integral is at least $-\int_x(1-p_x)p_x$.

Put $c=c_1+c_2$, $c_3=\varrho a_1a_2$ and $c^*=(1-\varrho)a_1\alpha$. If $\varrho\ge1$ or $c\ge c^*$, then $\sum a_ic_i\ge a_2c+\alpha c_3\ge a_1a_2\alpha$, and we are done. Otherwise the link between rows $1$ and $2$ has mass $1-\vartheta$ with $\vartheta=\frac12(a_1+a_2-\alpha+c-c_3)$, and $0\le\vartheta\le\frac12$, because $c_3\le a_1a_2\le a_1$, $c\le a_1\alpha\le\alpha$ and $a_1+a_2\le1-\alpha$. If a label of row~$1$ has load $p$ from row~$2$, its load from row $3$ is $\ell-p$, and $\int p(\ell-p)\ge\int p(1-p)-c_1$. The same holds for row~$2$. So by (9.5) $V\ge\vartheta(1-\vartheta)-c$. Let $\vartheta_0=\frac12(a_1+a_2-\alpha-c_3)$; then $0\le\vartheta_0\le\vartheta$. With $K=\vartheta_0(1-\vartheta_0)$ it is enough that
\[
a_2c+\tfrac23(K-c)\ \ge\ (1-\varrho)a_1a_2\alpha=a_2c^*\qquad\text{for }0\le c\le c^* .
\]
As $a_2\le\frac12$, the left side decreases in $c$, and at $c=c^*$ the inequality says $K\ge c^*$. In $\varrho\in[0,1]$, $K$ is concave and $c^*$ is linear. For $\varrho=1$, $c^*=0\le K$. For $\varrho=0$ we have $\vartheta_0=\frac12(a_1+a_2-\alpha)\ge\frac12a_1$ and $1-\vartheta_0\ge\frac12+\alpha$. So $K\ge\frac12a_1(\frac12+\alpha)\ge a_1\alpha$, because $\alpha\le\frac12$.\pmark

Lemma~9.3 does not replace Lemma~6.3(a) for three rows: for $A=1$ and $\chi<0$ the bound $1+\chi$ is smaller than $2^{\chi}$. For four rows it gives $N_x+N_y\ge2d^3$ for labels in different rows by hand, but not the product in Theorem~6.4.

\lead{The case $d=1$.} The rows with their conflicts form rings (a full pair counts as a ring of two rows) and paths. In a path of $n$ rows the transversals are $A\cdots AB\cdots B$ in a suitable notation, so a label of row $i$ lies in at least $\min(i,n+1-i)$ of them, and $\sum\nu(x_i)\ge\lfloor\frac14(n+1)^2\rfloor\ge2n-2$ for $n\ge3$. This is (9.2), as $n-e=1$. In a ring $\nu=1$ for all labels. The rest is the next statement.

\stmt[clay]{PROPOSITION 9.4} \emph{If the graph is the union of two systems without conflicts between them, with $n_1,n_2\ge1$ rows, and (9.2) holds for each of them that has at least three rows, then it holds for the union, with strict inequality if $n_1+n_2\ge3$.}\hand

\pf Let $S_i$ be the sums, $Z_i$ the counts and $g_i=n_i-e_i\in[0,n_i]$. The sum for the union is $S=S_1Z_2+S_2Z_1$. For $n_i\ge3$ we have $S_i\ge n_i+(n_i-2)g_i$ and, by averaging, $Z_i\ge\frac2{n_i}(n_i+(n_i-2)g_i)$. For $n_i=2$ we have $Z_i=2+g_i$ and $S_i\ge2$; for $n_i=1$ we have $Z_i=2$, $S_i=1$, $g_i=1$. Put $n=n_1+n_2$; the claim is $S\ge n+(n-2)(g_1+g_2)$.

\emph{Both $n_i\ge3$.} Dropping the product of the two terms with $g_i$, $S\ge2n\bigl(1+\sum_i\frac{n_i-2}{n_i}g_i\bigr)$. So the claim follows from $n>\sum_ik_ig_i$ with $k_i=(n-2)-2n\frac{n_i-2}{n_i}=\frac{4n}{n_i}-n-2$. This is negative for $n_i\ge4$, and for $n_i=3$ it is $\frac n3-2$, so $k_ig_i\le n-6$. If $n_1=n_2=3$, both $k_i$ are~$0$.

\emph{$n_1=2$, $n_2\ge3$.} $S\ge2\cdot\frac2{n_2}(n_2+(n_2-2)g_2)+(n_2+(n_2-2)g_2)(2+g_1)$, and $n=n_2+2$. The constant terms differ by $n_2+2$, the coefficients of $g_1$ are both $n_2$, and that of $g_2$ is $(n_2-2)(2+\frac4{n_2})\ge n_2$ for $n_2\ge3$. \emph{$n_1=n_2=2$.} $S\ge2(2+g_2)+2(2+g_1)=8+2(g_1+g_2)$, and $n+(n-2)(g_1+g_2)=4+2(g_1+g_2)$.

\emph{$n_1=1$.} $S=Z_2+2S_2$ and $n=n_2+1$, $g_1=1$. For $n_2\ge3$, $S\ge(2+\frac2{n_2})(n_2+(n_2-2)g_2)$, while the claim needs $2n_2+(n_2-1)g_2$. The constant terms differ by $2$, and $(n_2-2)(2+\frac2{n_2})\ge n_2-1$. For $n_2=2$, $S\ge6+g_2$ and the claim needs $4+g_2$. For $n_2=1$, $S=4$ and $n=2$.\pmark

\stmt[clay]{THEOREM 9.5} \emph{Let $n=3$ or $n=4$, and let $\sum_i\nu(x_i)=n$ in Theorem~\textup{9.2}.}
\begin{itemize}\setlength{\itemsep}{1pt}
\item \emph{If $n=4$, the system is the ring.}
\item \emph{If $n=3$, either the system is the ring, or all loads are $1$ and, after renumbering, rows $1$ and $3$ have halves $U_1,U_3$ of mass $1$ that are completely in conflict, the other halves $O_1,O_3$ have conflicts only with row~$2$, and $x_1\in U_1$, $x_3\in U_3$, and the neighbours of $x_2$ are exactly $O_1$ or exactly~$O_3$.}
\end{itemize}
\emph{Conversely, in these cases the sum is $n$.}\hand

The second case for $n=3$ contains systems with $Z(G)>2$. For example, let $d=2$. Of the four labels of row~$2$ let one be in conflict with both labels of $O_1$, one with both of $O_3$, and each of the other two with one label of $O_1$ and one of $O_3$, not the same ones. Then $\IT(G)=4+4+5+5=18$ instead of $16$. If $e<n$, then the sum is larger than $n$ by (9.2); (9.2) itself is an equality also for some systems with $e<n$, for example for the ring without one conflict, with suitable labels.

\pf By (9.2) $e=n$, so all $c_i=0$ and all loads are~$1$. Write $D_i$ for the set of the neighbours of~$x_i$; it has mass~$1$.

\emph{Three rows.} If $x_i$ has loads $p_i,q_i$ from the other rows, then $\nu(x_i)=1+p_iq_i+\mu_{x_i}$ exactly, by the formula for two rows. So $p_iq_i=\mu_{x_i}=0$: the set $D_i$ lies in one row $f(i)$, and its labels have neighbours only in row~$i$. As the row sums are $2$, the three links have mass~$1$. So $D_i$ takes all conflicts between $i$ and $f(i)$, and the rest of row $f(i)$ has neighbours only in the third row. If $f$ is a cyclic permutation, every row consists of two halves, one for each other row, and the links are complete: the ring. Otherwise $f$ exchanges two rows, say $1$ and~$3$, and $f(2)$ is one of them. Then $U_3=D_1$ and $U_1=D_3$ are completely in conflict, $x_1\in U_1$, $x_3\in U_3$, and $D_2$ is $O_1$ or~$O_3$. The converse follows from the same formula, and for the ring from $\nu=1$ for all labels.

\emph{Four rows.} Each $\nu(x_i)\ge1+\mu_{x_i}$, so $\nu(x_i)=1$ and $\mu_{x_i}=0$. Remove row $i$ and $D_i$. For the three other rows we have equality in Lemma~9.3 with $A=1$ and $\chi=0$. Their unused loads $c'_j$ have the sum $A+2\chi=1$, and $\sum a_jc'_j+V-\Delta=a_1a_2a_3$. With $\alpha=\min a_j$ the left side is at least $\alpha$, and the right side at most $\frac\alpha4$. So $\alpha=0$, all $a_jc'_j=0$, and $V=0$. This means:
\begin{itemize}\setlength{\itemsep}{1pt}
\item[(i)] the labels of $D_i$ have neighbours only in row $i$, and $D_i$ misses one of the other rows;
\item[(ii)] a label outside row $i$ and $D_i$ has neighbours in at most one row besides~$i$;
\item[(iii)] if $D_i$ meets row $j$, then the part of $D_i$ in row $j$ consists of all labels of row $j$ with neighbours in row~$i$, and its mass is~$e_{ij}$.
\end{itemize}
The row sums are $2$, so $e_{12}=e_{34}$, $e_{13}=e_{24}$ and $e_{14}=e_{23}$.

\emph{Each $D_i$ lies in one row.} Suppose that $D_i$ meets rows $j$ and $k$ with masses $a$ and $1-a$, $0<a<1$, and let $l$ be the fourth row. Then $e_{ij}=e_{kl}=a$, $e_{ik}=e_{jl}=1-a$ and $e_{il}=e_{jk}=1$. The set $D_j$ does not meet row~$i$: by (i) and (iii) its labels there would have load $1$ from the labels of row $j$ with neighbours in row $i$, which have mass only~$a$. By (iii) its mass in row $l$ is $0$ or $1-a$, and in row $k$ it is $0$ or $1$. So $D_j$ lies in row~$k$. In the same way $D_k$ lies in row~$j$. By (iii) $D_l$ is either contained in row~$i$, or meets $j$ and~$k$.

If $D_l$ is in row $i$, no label of row $l$ is in $D_i$, $D_j$ or~$D_k$. By (ii) for $i,j,k$ each label of row $l$ has neighbours in only one row. As $e_{jl}>0$, some of them have load $1$ from row~$j$. But row $j$ contains the disjoint sets $D_k$, of mass $1$ and with neighbours only in row $k$, and $D_i\cap\text{row }j$, of mass $a$ and with neighbours only in row~$i$. Only the mass $1-a<1$ is left, a contradiction. If $D_l$ meets $j$ and $k$, no label of row $i$ is in $D_j$, $D_k$ or~$D_l$. So by (ii) each label of row $i$ has neighbours in one row only, and some have load $1$ from row~$j$. By (iii) only the mass $a<1$ of row $j$ has neighbours in row~$i$, again a contradiction.

\emph{The end.} So $D_i$ lies in one row $f(i)$, and $e_{i\,f(i)}=1$. The six links form three classes of two opposite links, and the masses of the classes add up to~$2$. If $f$ uses links of two classes, the third class is empty, and the graph of the rows is a $4$-cycle. Let $r$ be a row and $o$ the opposite one. Then $D_o$ does not meet~$r$, and by (ii) for $o$ each label of row $r$ has neighbours in one row only. All links have mass $1$, so they are complete between halves: the ring. If $f$ uses only one class, let $f$ exchange $1$ and $2$, and $3$ and~$4$. By (iii) $D_2$ is the set of the labels of row $1$ with neighbours in row $2$. By (ii) for row $2$ the other half of row $1$ consists of labels with neighbours in one row only, row $3$ or row~$4$; and similarly for the other rows. The labels of row $1$ with neighbours in row $3$ have mass $e_{13}$, and so have those of row $3$ with neighbours in row~$1$. As the loads are $1$, $e_{13}$ is $0$ or at least~$1$. So it is $0$ or $1$, and we have again a ring. The converse is clear.\pmark

\stitle{10}{A prescribed label need not extend}

In the ring every label lies in exactly $d^{n-1}$ of the $2d^n$ independent
transversals. One might hope that in every instance every label extends to at
least $d^{n-1}$ independent transversals, which would give the conjecture by
summing over a row. This fails already for $d=2$, $n=3$.

\thm{10.1}{PinExample.counterexample}
In the graph of Figure~10.1 (three rows of four labels, maximum degree two, no
edges inside rows) the label $u$ lies in only $3<2^{3-1}$ independent
transversals. The other labels of its row lie in $10$ each, so the total is
$33\ge2\cdot2^3$.\upr

This example is not new: hjamet described it before us, with the count $3<4$ \cite{Hj}. We add the Lean proof.

\begin{center}
\begin{tikzpicture}[x=1cm,y=0.8cm]
  \foreach \c in {0,1,2} {
    \fill[paper,draw=thinrule,rounded corners=4pt] (3.2*\c-0.42,-0.5) rectangle (3.2*\c+0.42,3.5);
    \node[font=\sffamily\small,color=muted] at (3.2*\c,-0.95) {row \c};
    \coordinate (v\c3) at (3.2*\c,3);
    \foreach \l in {0,1,2} { \coordinate (v\c\l) at (3.2*\c,2-\l); }
  }
  \draw[clay,densely dashed,line width=1pt] (v00) -- (v13);
  \draw[clay,densely dashed,line width=1pt] (v00) .. controls (1.2,4.5) and (5.2,4.5) .. (v23);
  \foreach \b in {0,1,2} { \foreach \cc in {0,1,2} {
    \ifnum\b=\cc\else \draw[jade,line width=0.75pt] (v1\b) -- (v2\cc); \fi
  }}
  \foreach \c/\l in {0/3,0/1,0/2,1/3,1/0,1/1,1/2,2/3,2/0,2/1,2/2} {
    \node[circle,draw=ink,fill=white,line width=.8pt,inner sep=0pt,minimum size=11pt,font=\scriptsize\sffamily,text=ink] at (v\c\l) {\l}; }
  \node[circle,fill=clay,inner sep=0pt,minimum size=12pt,font=\scriptsize\sffamily\bfseries,text=white] at (v00) {0};
  \node[font=\small,color=clay,anchor=east] at (-0.5,2) {$u$};
\end{tikzpicture}
\end{center}
\figcaption{10.1}{Label $u=(0,0)$ is adjacent to label $3$ of rows $1$ and $2$. Labels $0,1,2$ of row $1$ are adjacent to the two labels among $0,1,2$ of row $2$ that differ from them. Choosing $u$ forces labels among $0,1,2$ in rows $1$ and $2$; they must be equal, which leaves $3$ choices.}

The Lean proof is a kernel evaluation over the twelve labels. The example
suggests that any proof of the conjecture must use more than the extension
counts of single labels.

\stitle{11}{Open questions}

\lead{Middle links.} The conjecture holds if all links are weak (Theorem~7.1) or if the strong links are dense and form a forest (Theorem~5.1). What about links in which a label has, say, $d/10$ neighbours in each of ten other rows, in a pattern with many cycles?

\lead{Two labels.} Is $N_x+N_y\ge2d^{n-1}$ for any two labels in different rows? This would prove the conjecture. It holds for $n\le4$ (Theorem~6.4).

\lead{Components.} The ring has two reconfiguration components, all choices clockwise and all anticlockwise, with exactly $d^n$ members each. Does every
component have at least $d^n$ members? This would improve Theorem~3.2 to the best possible value.

\lead{Deleting a row.} Can the conjecture be proved by induction on the rows? For positive weights $w$ on the labels let $Z(G,w)$ be the sum over the independent transversals of the products of their weights, and let $C(G)$ be the infimum of $Z(G,w)$ divided by the product of the geometric means of $w$ in the rows. Then $\IT(G)\ge C(G)$, and $C(G)=2d$ for one row. Delete a row and add conflicts between the other rows, such that no label gains more conflicts than it lost, and call the new graph $G'$. Suppose that in every graph with $n\ge2$ rows \emph{some} row can be deleted in this way with $C(G)\ge d\,C(G')$. Then the conjecture follows. We do not know whether this is true.

It is false for an arbitrary row. Let $d=3$, let row $i\in\mathbb Z/6$ consist of sets $X_i,Y_i,Y_i'$ of $3,2,1$ labels, and let a seventh row have the labels $r_0,\dots,r_5$. Join $X_i$ completely to $r_i$ and to $Y_{i+1}$. If the seventh row is deleted, then $C(G)<d\,C(G')$ for every choice of the new conflicts; each of the other six rows can be deleted. This was found and proved by computer, with exact certificates for all $392$ cases (Appendix~C). It is no counterexample to the conjecture, since $\IT(G)=33{,}696$ and $2d^n=4374$. If one only asks that all degrees in $G'$ are at most $d$, then the seventh row can be deleted too.

\lead{Lifts.} A \emph{$2$-lift} of $G$ has two copies of every label, and for every edge $uv$ it has two edges, which join the copies of $u$ to those of $v$ straight or crossed. The two copies of a row form two rows. So the lift has $2n$ rows of $2d$ labels and the same maximum degree. For matchings in bipartite graphs, Csikv\'ari \cite[Lemma~4.2]{CsL} showed that a $2$-lift has at most as many matchings of each size as two disjoint copies of the graph. By repeated lifts he passes to graphs of large girth, and so he proves sharp lower bounds; Lelarge \cite{Le} extends this method. It fails here, because $\IT$ of a $2$-lift can be larger than $\IT(G)^2$. For example, let $d=2$, let three rows consist of the same four colours, and let equal colours be in conflict. Then $\IT(G)=4\cdot3\cdot2=24$ is the number of proper colourings of a triangle with four colours. Cross exactly the edges between the first two rows. This $2$-lift gives a hexagon in place of the triangle, with $3^6+3=732>24^2$ colourings.

\lead{Weighted switches.} Cameron-Lyons \cite{CL} reduced the full conjecture, in Lean, to an inequality between weighted counts of switches; science-prince \cite{SPd} calls it H2. It is a polynomial inequality in a variable $t\in(0,1)$. It is false in general, and so is the weaker inequality through which the reduction uses it. Both statements are proved in Lean (\lean{NotH2.not_H2}, \lean{NotH2.not_secondCondition}, in the repository \href{https://github.com/Sinity/weighted-switches}{weighted-switches}). The conjecture itself is not affected.

For small $t$ only the coefficients of $t^2$ matter. Let $N_0$ and $N_1$ be the numbers of choices with no conflict and with exactly one. The weaker inequality then requires
\begin{equation}\tag{11.1}
2N_1\le n(n-1)N_0 .
\end{equation}
H2 requires $2dN_1\le(n-1)S$, where $S$ counts the triples of an independent transversal, a row, and a label of that row with exactly one neighbour in the transversal. Since $S\le nd\,N_0$, this implies (11.1).

\emph{A graph that violates (11.1).} Let $d=16$. Take a chain of $2001$ rows, each split into a front half and a back half of $16$ labels, and join the back half of every row completely to the front half of the next. The front half of the first row and the back half of the last row are still free. At each of these two halves hang $16$ further rows, the \emph{hubs}. One label of a hub, its \emph{root}, is joined to the whole free half. The other $15$ labels of its front half are joined to the front half of the first row of a side chain of $30$ rows, and its back half in the same way to a second side chain (Figure~11.1). All degrees are at most~$16$, and $n=2001+2\cdot16\cdot61=3953$.

\fig{11.1}{\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\sffamily\footnotesize}]
\newcommand{\rowbox}[2]{\fill[jade!35] (#1,#2) rectangle ++(4.4,5);\fill[clay!35] (#1+4.6,#2) rectangle ++(4.4,5);}
\newcommand{\sidechain}[3]{\foreach \k in {0,1,2} {\fill[jade!35] (#1+#3*6.4*\k-1.9,#2) rectangle ++(1.8,2.6);\fill[clay!35] (#1+#3*6.4*\k+.1,#2) rectangle ++(1.8,2.6);}
  \foreach \k in {0,1} \draw[ink,line width=.6pt] (#1+#3*6.4*\k+#3*1.9,#2+1.3)--++(#3*2.6,0);
  \node[text=muted] at (#1+#3*17.3,#2+1.2) {$\cdots$};}
\foreach \x in {50,63,85,98} {\rowbox{\x}{0}}
\draw[ink,line width=.9pt] (59,2.5)--(63,2.5) (72,2.5)--(75,2.5) (82,2.5)--(85,2.5) (94,2.5)--(98,2.5);
\node[text=muted] at (78.5,2.4) {$\cdots$};
\node[text=muted] at (78.5,-4) {main chain, $2001$ rows};
\foreach \y in {14,-14} {
  \draw[ink,line width=.9pt] (50,2.5)--(41,\y+2.5) (107,2.5)--(116,\y+2.5);
  \fill[ink] (39,\y+1.6) rectangle ++(2,1.8) (116,\y+1.6) rectangle ++(2,1.8);
  \fill[jade!35] (34.4,\y+2.6) rectangle ++(4.4,2.4) (118.2,\y+2.6) rectangle ++(4.4,2.4);
  \fill[clay!35] (34.4,\y) rectangle ++(4.4,2.4) (118.2,\y) rectangle ++(4.4,2.4);
  \draw[ink,line width=.6pt] (34.4,\y+3.8)--(30.3,\y+5.7) (34.4,\y+1.2)--(30.3,\y-.7) (122.6,\y+3.8)--(126.7,\y+5.7) (122.6,\y+1.2)--(126.7,\y-.7);
  \sidechain{28.4}{\y+4.4}{-1}\sidechain{28.4}{\y-2}{-1}\sidechain{128.6}{\y+4.4}{1}\sidechain{128.6}{\y-2}{1}}
\node at (36.5,2.9) {$\vdots$}; \node at (120.5,2.9) {$\vdots$};
\node[text=muted] at (22,2.4) {$16$ hubs}; \node[text=muted] at (135,2.4) {$16$ hubs};
\begin{scope}[yshift=-33mm]
\foreach \k in {0,...,7} {\rowbox{42+11.2*\k}{0}\rowbox{42+11.2*\k}{-11}}
\foreach \k in {0,...,6} {\draw[ink,line width=.6pt] (42+11.2*\k+9,2.5)--++(2.2,0) (42+11.2*\k+9,-8.5)--++(2.2,0);}
\foreach \k in {0,1,2} {\fill[ink] (42+11.2*\k+2.2,2.5) circle(.9) (42+11.2*\k+6.8,-8.5) circle(.9);}
\foreach \k in {3,...,7} {\fill[ink] (42+11.2*\k+6.8,2.5) circle(.9) (42+11.2*\k+2.2,-8.5) circle(.9);}
\draw[lacquer,line width=1.2pt] (42+22.4+6.8,-8.5)--(42+33.6+2.2,-8.5);
\draw[lacquer,line width=.9pt] (44.2,2.5) circle(1.7) (42+78.4+6.8,2.5) circle(1.7);
\node[anchor=east] at (39,2.5) {no conflict};\node[anchor=east] at (39,-8.5) {one conflict};
\end{scope}
\end{tikzpicture}}{Top: the graph. Every row is split into a front half (green) and a back half (brown); a line joins two sets completely. The black label of a hub is its root. Two of the $16$ hubs at each end are drawn. Below: choices in the main chain, shortened to eight rows. A dot marks the half that contains the chosen label. Without a conflict there is a chosen label in a free half (circled), here at both ends. With one conflict both free halves can be avoided.}

\emph{Why hubs matter.} Let $C$ be the number of choices without conflict in a side chain, and $D$ the number of those that avoid the front half of its first row. Without conflict, a back half is never followed by a front half. So such a choice takes front halves up to some row and back halves after it. There are $31$ places for the change, and $D$ belongs to one of them, so $C=31D$.
If the root of a hub is chosen, both side chains are free; if one of the $31$ other labels is chosen, one of them must avoid its first front half. So a hub with its side chains has $h=C^2+31\,CD=2C^2$ choices without conflict. If a chosen label in the main chain blocks the root, only half of them, $C^2$, are left. The $16$ hubs at one end together cost a factor~$2^{16}$.

\emph{Counting.} Write $X=h^{16}$. In the main chain, too, a choice without conflict takes front halves up to some row and back halves after it. If all are front halves, the hubs at one end are blocked, and likewise if all are back halves. In the $2000$ other cases the hubs at both ends are blocked. With one conflict in the main chain it can be the other way round, back halves first and then front halves, in $2000$ ways, and then no hub is blocked. So
\[
N_0=16^{2001}X^2\Bigl(\frac2{2^{16}}+\frac{2000}{2^{32}}\Bigr),\qquad N_1\ge16^{2001}X^2\cdot2000 .
\]
Hence $N_1/N_0>6\cdot10^7$, but $\frac12n(n-1)<8\cdot10^6$. This contradicts (11.1).

\emph{Smaller examples.} We found them by computation, with graphs of the same shape (\lean{computations/weighted-switches}). A tree of $n=975$ rows with $d=5$ violates H2: the left side of $2dN_1\le(n-1)S$ is $1.0023$ times the right side. It satisfies (11.1). A similar tree with $n=991$ and $d=5$ violates (11.1) too, by a factor $1.0118$. In all three graphs $N_0$ is at least $2d^n$, and some labels have fewer than $d$ neighbours. Whether H2 holds when every label has exactly $d$ neighbours is open.

Cameron-Lyons also observed that it cannot be proved one power of $t$ at a time: it fails so for two disjoint rings with three rows each and $d=1$. For every $d\ge1$ the difference of the two sides is there $72d^7(t^2-t^4)$. Version~3 of this paper
reported that H2 held separately for every power in tests on random graphs with $d\ge2$. Those tests missed these examples.

\stitle{12}{Earlier work}

The conjecture is the counting form of Conjecture~3.1 of Buys, Kang and
Ozeki \cite{BKO} and is stated as Conjecture~4 in \cite{CHKW}, where it is proved for $n\le3$. The cases $n=4$ and $n=5$ are due to BeiningWu \cite{BW}; Section~9 names the later work of science-prince on them. Tang and Zhao \cite{TZ} prove supersaturation
for a fixed number of rows and large degree. Section~3 describes the bound of Wanless and Wood \cite{WW} for longer rows, and the question of Tang and Zhao about it. Buys, Kang and Ozeki also proved that the reconfiguration graph for rows of size $2d$ is connected unless some $k$ rows induce $k$ disjoint copies of $K_{d,d}$, and Wdowinski \cite{W} characterizes how the rows meet these copies in the exceptional cases. The cycle-plus-triangles theorem
of Fleischner and Stiebitz \cite{FS} and the Alon--Tarsi method \cite{AT} give
existence results for related structures but no exponential counts.

BeiningWu \cite{BW} proved the conjectured bound for all $n$ if every label has neighbours in at most one other row. science-prince \cite{SPa,SPb,SPc} proved it for several patterns, among them cactus graphs of rows, one row together with most forests, pairs of rows with many conflicts, and small conflict components. Sections~4 to~8 compare these results with ours.

A companion paper \cite{CR} chooses the labels at random and counts the rows whose label has no chosen neighbour. We conjecture there that the expected number of sets of $m$ such rows is at least $\binom nm/2^m$ for $1\le m\le n-1$. For $m=n-1$ this is the conjecture here, for labels with weights. The paper proves it for $n\ge3000m$, for $m\le4$, and in several other cases, among them graphs close to the ring.

The random marks of Appendices~F and~G are related to the selector argument
of \cite{OAI}. Each section names further sources. Our searches were limited, and we claim no priority beyond them.

\subsection*{Changes in version 13}

New is the last part of Section~9, on one label in every row (Theorems~9.2 and~9.5), with written proofs. The remark after Theorem~8.8 is now in Lean. The other theorems have not changed.

\providecommand{\FR}{10}\providecommand{\FRA}{A}
\parttitle{\FRA}{Trees and three rows after deletions}

This appendix proves Lemma~\FR.3. We delete $D$ first. So the rows now have masses $m_i=2-a_i$ with $a_i\ge0$ and $\sum_ia_i=|D|\le1$, and every
label still has neighbours of mass at most $1$. We call $a_i$ the \emph{deficit} of row $i$. Sums over labels with their masses are written as integrals.
\subsection*{\FRA.1\quad Trees}

Let $T=|D|$ be the sum of the deficits. We show $Z\ge2-T$ for one row and for a tree of at least three rows. The idea is to remove one leaf of the tree at a time and to
record its contribution as a weight on the labels of the neighbouring row.

\lead{Loads.} Let a row $W$ have mass $2-b$, and let $g\ge0$ be a weight on its labels. We call $W$ \emph{plain} if $g=1$. We call it \emph{loaded} with $a\ge0$ if there is a function $\rho\ge0$ on $W$ with
\begin{equation}
g\ \ge\ 2-a-\rho,\qquad \int_W\rho\ \le\ 2-a .\tag{\FRA.1}
\end{equation}
For example, let $W$ have a neighbouring row $V$ of mass $2-a$ that is a leaf. Let $\rho(w)$ be the mass of the neighbours of $w$ in $V$. Then $w$ can be completed in $V$ by mass exactly $2-a-\rho(w)$, and
$\int_W\rho\le2-a$ because every label of $V$ has neighbours of mass at most $1$. So a plain leaf of deficit $a$ can be replaced by a load $a$ on its neighbour.

In general $\rho(w)$ is at most the mass of the neighbours of $w$ in rows that have been removed. So $\rho(w)$ and the mass of the neighbours of $w$ in the remaining rows add up to at most $1$, and we always require this. The \emph{total deficit} of a row
is $a+b$. For a plain row we put $a=0$ and $\rho=0$ in this rule and in the total deficit; this is only a convention, since (\FRA.1) does not hold for $g=1$, $a=0$, $\rho=0$. A \emph{part} of a row arises by lowering the masses of its labels; $|W'|$ is the mass of a part $W'$. Labels of mass $0$ are allowed, and the tree stays as it was at the start, even if conflicts disappear.

\lead{(a) Two loads combine.} Let $W$ have weights $g_1$, $g_2$ with loads $a_1$, $a_2$ and functions $\rho_1$, $\rho_2$, where $\rho_1+\rho_2\le1$ and $s:=a_1+a_2\le1$. (Below, the two loads come from different removed rows, so the first condition holds.) \emph{Then $g_1g_2$ is a load $s$ with a function $\rho\le\rho_1+\rho_2$. Moreover}
\begin{equation}
\int_{W'}g_1g_2\ \ge\ |W'|-s\qquad\text{\emph{for every part $W'$ of $W$ with $|W'|\ge1$}}.\tag{\FRA.2}
\end{equation}

\pf Let $a_2\le a_1$. Since $2-a_2-\rho_2\ge1-a_2+\rho_1$,
\begin{equation}
g_1g_2\ \ge\ (2-a_1-\rho_1)(1-a_2+\rho_1)\ =\ (2-a_1)(1-a_2)-(a_1-a_2)\rho_1+\rho_1(1-\rho_1).\tag{\FRA.3}
\end{equation}
We drop the last term and integrate over a part $W'$ of mass $c\in[1,2]$. As $\int\rho_1\le2-a_1$,
\[
\int_{W'}g_1g_2\ \ge\ (2-a_1)\bigl(c(1-a_2)-(a_1-a_2)\bigr).
\]
The right side is linear in $c$. It is $(2-a_1)(1-a_1)\ge1-s$ for $c=1$, and $(2-a_1)(2-s)\ge2-s$ for $c=2$. So it is at least $c-s$, which is (\FRA.2), and also at least $(c-1)(2-s)$.

Now put $\rho=\max(0,\,2-s-g_1g_2)$. With $x_i=a_i+\rho_i$ we have $x_1+x_2\le1+s\le2$, hence
\[
2-s-g_1g_2\ \le\ 2-s-(2-x_1)(2-x_2)\ \le\ 2(x_1+x_2)-2-s\ \le\ x_1+x_2-s\ =\ \rho_1+\rho_2 .
\]
Let $W'$ be the set of labels with $\rho>0$, and $c$ its mass. Then $\int\rho=c(2-s)-\int_{W'}g_1g_2$. This is at most $2-s$: for $c\le1$ clearly, and for $c\ge1$ by the bound $(c-1)(2-s)$.\pmark

\lead{(b) A loaded leaf can be deleted.} Let the leaf $W$ of mass $2-b$ be loaded with $a$, let $a+b\le1$, and let $Y$ be its neighbour. For a label $y$ of $Y$ let $h(y)$ be the integral of $g$ over the labels of $W$ that do not conflict with $y$. \emph{Then}
\begin{equation}
\int_{Y'}h\ \ge\ |Y'|-(a+b)\qquad\text{\emph{for every part $Y'$ of $Y$}}.\tag{\FRA.4}
\end{equation}
We apply this to $Y'=\{h<1\}$. Remove $W$, and multiply the mass of every label $y$ by $\min(1,h(y))$. This does not increase $Z$ or any degree, and $Y$ loses mass at most $a+b$. So the sum of the total deficits does not increase. Lowering masses does not affect (\FRA.1), so a load of $Y$ stays a load.

\pf Put $c=|Y'|$. As $\rho\le1$, we have $g\ge1-a$, and every $y$ allows mass at least $1-b$ in $W$. So $h\ge(1-a)(1-b)\ge1-(a+b)$, which proves (\FRA.4) for $c\le1$. Let $c\ge1$, and let $r(w)$ be the mass of the neighbours of $w$ in $Y'$. Then $\rho+r\le1$, $\int_Wr\le c$, and
$\int_{Y'}h=\int_Wg\,(c-r)$. Let $u\le v$ be the numbers $2-a$ and $c$ in increasing order, and let $q=\rho$ if $u=2-a$, and $q=r$ otherwise. Then $\int_Wq\le u$. The other one of the functions $\rho$, $r$ is at most $1-q$, so
\[
g\,(c-r)\ \ge\ (u-q)(v-1+q)\ \ge\ u(v-1)-(v-u)q .
\]
Integration over $W$ gives, with $u+v=2-a+c$,
\[
\int_{Y'}h\ \ge\ (2-b)u(v-1)-(v-u)u\ =\ u\bigl[c-(a+b)+b(2-v)\bigr]\ \ge\ c-(a+b),
\]
because $1\le u\le v\le2$.\pmark

\lead{(c) Two loaded rows.} Suppose only two rows remain, both loaded. Let their total deficits be $C\le S$ with $C+S\le1$. \emph{Then $Z\ge2-C-S$.}

\pf Let the row with total deficit $C=a+b$ have load $a$ and deficit $b$, and let the other row $V$ have load $a'$, deficit $b'$ and function $\rho'$. Let $x(y)$ be the mass of the neighbours of $y\in V$ in the first row. The first row contributes for $y$ at least
\[
(1-a)(2-b-x)\ =\ (1-C)(2-x)+b(1+a-x)\ \ge\ (1-C)(2-x).
\]
On $V$ we have $x+\rho'\le1$. So (\FRA.3), with $a'$, $\rho'$ for $a_1$, $\rho_1$ and $0$, $x$ for $a_2$, $\rho_2$, gives
\[
\int_V(2-a'-\rho')(2-x)\ \ge\ (2-a')\bigl(2-b'-a'\bigr)\ \ge\ (2-S)^2 .
\]
So $Z\ge(1-C)(2-S)^2$. Write $z=2-C-S\ge1$, so that $2-S=z+C$. The quotient $(1-C)(z+C)^2/z$ increases in $z\ge1$, and its value at $z=1$ is $(1-C)(1+C)^2=1+C(1-C-C^2)\ge1$, as $C\le\frac12$.\pmark

\lead{The induction.} We claim that $Z\ge2-T$ holds whenever the remaining rows, plain or loaded, form a tree and their total deficits have the sum $T\le1$, with two conditions:
\begin{itemize}
\item if one row remains, it is plain or its weight satisfies (\FRA.2);
\item if two rows remain, they are not both plain.
\end{itemize}
At the start all rows are plain and there is one row, or there are at least three. So the claim contains Lemma~\FR.3(b).

For one row, $Z$ is the integral of its weight, and its mass is at least $1$. So $Z\ge2-T$ holds by (\FRA.2), and trivially if the row is plain. Now let at least two rows remain. The tree has two leaves.
The assumptions $s\le1$ in (a) and $a+b\le1$ in (b) hold, because both numbers are at most $T\le1$.

\emph{One of these leaves is plain.} Turn it into a load on its neighbour $Y$, as in the example above, and if $Y$ is loaded already, combine the two loads by (a). Neither $Z$ nor $T$ changes, and $Y$ is loaded now. If only $Y$ remains, then $Y$ was loaded before by the second condition, so its weight satisfies (\FRA.2) by (a).

\emph{Both leaves are loaded.} If they are the only rows, use (c). Otherwise delete one of them by (b). This does not increase $Z$ or $T$. The other leaf remains and is still loaded, so the two conditions hold.

In both cases one row fewer remains, and the claim follows by induction. Finally $2-T\ge2^{1-T}$ on $[0,1]$, since the right side is convex and both sides agree at $T=0$ and $T=1$.\pmark

The proof uses only that a leaf has no conflicts with the remaining rows other than its neighbour. So rows without conflicts between them may be joined in the tree, and the bound $Z\ge2-T$ also holds for every forest with at least three rows, connected or not. For two plain rows it can
fail, and there we use Lemma~\FR.3(a), which is proved by hand for two rows.

\subsection*{\FRA.2\quad At most three rows}

Let $A=\sum_ia_i\le1$, and let $e$ be the conflict mass after the deletion, which is at most the one before. We show
\begin{equation}
Z\ \ge\ 2^{\,n-e-A}\qquad\text{for }n\le3 .\tag{\FRA.5}
\end{equation}
An additional row of mass $2$ without conflicts doubles both sides, so let $n=3$. (For $n\le2$ the added row has $c_i=2$ below, so $u\le-\frac12$, and the computer step is not needed.) Let $c_i$ be the integral of $1-\text{degree}$ over row $i$, and $C=\sum_ic_i$. Then $2e=6-A-C$.

\lead{We may assume $A=1$.} If some $c_i\le1$, multiply all masses in row $i$ by $1-t$ with $t=(1-A)/m_i$. Then $A$ becomes $1$, the exponent decreases by $tc_i$, and $Z$ is multiplied by $1-t\le2^{-tc_i}$. So the bound for the new masses implies the old one.
If all $c_i>1$, add the rows one at a time. For a set $J$ of rows and a further row $i$ let $u$ be $m_i$ minus the conflict mass between row $i$ and~$J$. Then adding row $i$ multiplies the count by at least~$u$. We show this by induction on~$|J|$. The union bound subtracts, for each label $x$ in~$J$, the mass of its neighbours in row $i$ times the count for $J$ without the row of~$x$. That count is at most the one for~$J$, by the statement for $|J|-1$, whose factor is at least some $c_k>1$. As $c_i>1$,
we have $1\le u\le2$ and so $u\ge2^{u-1}$, and $u-1$ is the increase of the exponent.

\lead{Notation.} Let $A=1$ and $u=e-2=\frac12(1-C)$. The conflict mass between the two rows other than $i$ is $p_i=u+a_i+c_i$. Let $w_i$ be the integral over row $i$ of the product of the two degrees into the other rows, let $\Delta$ be the mass of the triples in which all three pairs conflict, and
$K=w_1+w_2+w_3-\Delta$. As $\Delta\le w_i$ for each $i$, we have $K\ge w_j+w_k\ge0$ for $j\ne k$. Inclusion and exclusion gives
\begin{equation}
Z=1-u-a_1a_2a_3+\sum_ia_ic_i+K .\tag{\FRA.6}
\end{equation}
If $-1\le u\le0$, then $C\ge1$ and $\sum a_ic_i\ge C\min a_i\ge a_1a_2a_3$, so $Z\ge1-u\ge2^{-u}$. If $-2\le u\le-1$, the product of the masses is at least $4$, so $Z\ge4-2e=-2u\ge2^{-u}$. Now let $0\le u\le\frac12$.

\lead{Three estimates.} Put $h_i=c_i-\frac12c_i^2$ and $b_i=a_i+c_i$. Then for $\{i,j,k\}=\{1,2,3\}$
\begin{gather}
Z\ \ge\ L_i:=p_i\bigl[(2-a_i)(1-u)-(1-a_i)c_i\bigr],\tag{\FRA.7}\\
w_j+w_k\ \ge\ p_i(1-p_i)-h_j-h_k,\tag{\FRA.8}\\
\textstyle\sum_i(1+b_i)w_i+\sum_{i<j}w_iw_j-\tfrac32\Delta\ \ge\ \sum_ip_i(1-p_i)-\sum_ih_i.\tag{\FRA.9}
\end{gather}

\emph{Proof of (\FRA.7).} Choose a label of row $i$, with degrees $r$ and $t$ into the rows $j$ and $k$. There remain masses $m_j-r$ and $m_k-t$, and between them conflicts of mass at most $\min(m_j-r,m_k-t,p_i)$. With $\alpha=m_j-p_i\ge0$ and $\beta=m_k-p_i\ge0$ the compatible mass is
at least
\[
(m_j-r)(m_k-t)-p_i+\max(0,\,r-\alpha,\,t-\beta) .
\]
If $\alpha,\beta\in[0,1]$, then $rt+\max(0,r-\alpha,t-\beta)\ge\beta r+\alpha t-\alpha\beta$, because $(r-\alpha)(t-\beta)$ is negative only if exactly one factor is, and that factor is at least $-1$. If $\alpha$ or $\beta$ is larger than $1$, replace it by $1$; this does not change the maximum.
After integration the right side becomes $\beta p_k+\alpha p_j-m_i\alpha\beta$. Using the original $\alpha,\beta$ here can only make it smaller. To see this put $b=1-\alpha=u-a_k+c_i$ and $b'=1-\beta=u-a_j+c_i$. The expression is
\[
-c_i+b(p_k+c_i)+b'(p_j+c_i)-m_ibb' ,
\]
and raising a negative $b$ to $0$ increases it: its derivative in $b$ is clearly nonnegative for $b'\le0$, and for $b'>0$ it equals $a_k+c_k+m_ia_j-(1-a_i)(u+c_i)\ge(1-a_i)(1-u-c_i)\ge0$, as $c_i\le C=1-2u$. The same holds for $b'$. Inserting $\int r=p_k$ and $\int t=p_j$ gives (\FRA.7).

\emph{Proof of (\FRA.8) and (\FRA.9).} Consider the link of mass $p$ between two rows. For a pair of labels from these rows let $r,v$ be their degrees into this link and $t,z$ their degrees into the third row. With
$B=\int(1-r)(1-v)$ over the conflicting pairs and $E=\int rv$ over the other pairs one finds
\[
p(1-p)=\int r(1-r)+\int v(1-v)-B-E .
\]
Here $\int r(1-r)=\int rt+\int r(1-r-t)$. In each row $i$ the two terms of the form $\int r(1-r-t)$ add up to $\int\text{degree}\cdot(1-\text{degree})\le h_i$, by the Cauchy--Schwarz inequality and $m_i\le2$. Since $B,E\ge0$, this proves (\FRA.8).

At each row the two terms $B$ of its links add up to at least $\Delta$: use $1-v\ge z$ in one and the same estimate in the other. So $\sum B\ge\frac32\Delta$. For the other pairs $1\ge t+z-tz$ gives
\[
E\ \ge\ \int rt(p-r)+\int vz(p-v)-\int rt\int vz .
\]
Sum over the three links and use $r+t\le1$: $\sum E\ge\sum_i(1-b_i)w_i-\sum_{i<j}w_iw_j$. The integrals $\int rt$ and $\int vz$ add up to $2\sum_iw_i$ over the three links. Together this is (\FRA.9).

\lead{The last step.} We show $Z\ge J(u):=1-\frac23u+\frac16u^2$, which is at least $2^{-u}$ on $[0,\frac12]$, because the difference is concave there and nonnegative at both ends.

\emph{Let $u\le\frac1{100}$.} By (\FRA.6) we have to show $K\ge\rho:=\frac13u+\frac16u^2+a_1a_2a_3-\sum_ia_ic_i$. By symmetry let $a_1\ge a_2\ge a_3$. Put $z=a_3$, $s=a_2+a_3$ and $v=c_1+c_2$. The bound $L_i$ increases with $c_i$: it is concave in $c_i$, and at the largest value $c_i=1-2u$ its derivative is $(a_i-u)^2+u-u^2\ge0$. If $s^2\le0.6u$, then $L_1\ge(1+u-s)(1+s)(1-u)\ge1-u^2-s^2\ge J(u)$.
Otherwise let $\rho>0$. Since $C\ge0.98$ and $a_1a_2\le\frac14$, we get $\rho\le0.335u-0.73z-(a_2-z)v$. So $z\le\frac12u$ and $a_2-z=s-2z\ge0.674\sqrt u$, which gives $v\le\frac12\sqrt u$. Now $p_3=1-u+z-v$, and (\FRA.8) yields
$K\ge w_1+w_2\ge u-z-(u-z+v)^2\ge0.64u-z\ge\rho$.

\emph{Let $\frac1{100}\le u\le\frac12$.} \textbf{This is the computer step.} Put $\gamma=Z-J(u)$, with $Z$ from (\FRA.6), and
\[
\begin{gathered}
\gamma_1=Z-L_1,\qquad \gamma_2=w_2+w_3+h_2+h_3-p_1(1-p_1),\\
\gamma_3=\textstyle\sum_i(1+b_i)w_i+\sum_{i<j}w_iw_j-\frac32\Delta+\sum_ih_i-\sum_ip_i(1-p_i).
\end{gathered}
\]
By the three estimates $\gamma_1,\gamma_2,\gamma_3\ge0$, also after a permutation of the rows. We use the variables
\[
a_1,a_2,a_3,\qquad g_i=\tfrac{50}{49}c_i\ (i=1,2,3),\quad g_4=\tfrac1{49}(100u-1),\qquad t_i=w_i-\Delta\ (i=1,2,3),\quad \Delta .
\]
All of them are nonnegative, $a_1+a_2+a_3=1$ and $g_1+g_2+g_3+g_4=1$. For a polynomial $f$ let $\overline f$ be its mean over the six permutations of the rows. The file \lean{certificate.json} contains polynomials $m_0,m_1,m_2,m_3$ with positive integer coefficients, with $27$, $8$, $4$ and $10$ terms, such that
\begin{equation}
(8+\overline{m_0})\,\gamma\ =\ \overline{m_1\gamma_1}+\overline{m_2\gamma_2}+\overline{m_3\gamma_3}+R,\tag{\FRA.10}
\end{equation}
where $R$ has only nonnegative coefficients. To see this, multiply every term by powers of $a_1+a_2+a_3$ and of $g_1+g_2+g_3+g_4$, until it has degree $5$ in the $a_i$ and degree $4$ in the $g_i$; then $R$ has $10{,}524$ coefficients. The right side is nonnegative and $8+\overline{m_0}>0$, so $\gamma\ge0$.

The kernel of Lean checks (\FRA.10) in integers. The programs \lean{check.py} and \lean{second_check.py}, written separately, check it in exact fractions within seconds.\pmark

\parttitle{B}{Weak links between groups: proof of Theorem 7.4}

We follow the proof of Theorem~7.1: take a sample of constant size from the law of every block, and choose the transversal inside the sample in small batches. The first part is a lemma on avoiding bad events, by the method of that proof. The second treats samples without short cycles, and the third shows that such a sample exists. Here $C$ and $c>0$ denote constants that may change from line to line. In the part on clean instances they depend only on $k$ and $U$, in the last part also on $F$ and $\varepsilon$; other dependences are stated.

\stmt{LEMMA B.1}
Let $(x_c)_{c\in I}$ be independent, $I$ finite. For $S\subseteq I$ let $\mathcal G(S)$ be an event that depends only on the $x_c$ with $c\in S$, such that $\mathcal G(\emptyset)$ is certain and $\mathcal G(S)\subseteq\mathcal G(S')$ for $S'\subseteq S$. Let $\tau\ge0$. Suppose that for all $S$ and
$i\in S$ there are sets $J$ with $i\in J\subseteq S$ and functions $g_J\ge0$ of the $x_c$ with $c\in J$ (several may have the same $J$), such that $\sum_Jg_J\ge1$ whenever $\mathcal G(S\setminus i)$ holds and $\mathcal G(S)$ fails, and
\begin{equation}
\sum_Je^{\tau|J|}\,\mathbb E\,g_J\ \le\ 1-e^{-\tau}.\tag{B.1}
\end{equation}
Then $\Pr(\mathcal G(S))\ge e^{-\tau}\Pr(\mathcal G(S\setminus i))$ for all $i\in S$. Hence $\Pr(\mathcal G(I))\ge e^{-\tau|I|}$, and $\mathbb E[g\mid\mathcal G(I)]\le e^{\tau|J|}\,\mathbb E\,g$ for every $g\ge0$ that depends only on the $x_c$ with $c\in J$.\upr

\pf Induction on $|S|$. As $\mathcal G(S\setminus i)\subseteq\mathcal G(S\setminus J)$, and $\mathcal G(S\setminus J)$ is independent of $g_J$,
\[
\begin{aligned}
\Pr(\mathcal G(S\setminus i))-\Pr(\mathcal G(S))&\le\sum_J\mathbb E\bigl[g_J\mathbf 1_{\mathcal G(S\setminus J)}\bigr]=\sum_J\mathbb E\,g_J\,\Pr(\mathcal G(S\setminus J))\\
&\le\sum_J\mathbb E\,g_J\,e^{\tau(|J|-1)}\,\Pr(\mathcal G(S\setminus i))\le(1-e^{-\tau})\Pr(\mathcal G(S\setminus i)).
\end{aligned}
\]
The third step removes the other $|J|-1$ elements of $J$ from $S\setminus i$ one after another. The last claims follow in the same way.\pmark

\emph{Simple case.} There are bad events $A$, each depending on the $x_c$ with $c$ in a set $U_A\ne\emptyset$, and $\mathcal G(S)$ says that no event with $U_A\subseteq S$ occurs. Then (B.1) reads $\sum_{A:\,i\in U_A}e^{\tau|U_A|}\Pr(A)\le1-e^{-\tau}$ for every $i$. For clean instances we need only this case.

\subsection*{Clean instances}

\lead{Setting.} There are $W$ blocks. A block $B$ is a list of $m$ \emph{choices}, and a choice $\sigma$ is a set of at most $k$ \emph{points}. All points are
different objects; the choices of a block are disjoint. A graph joins points of different blocks. Write $N(p)$ for the neighbours of $p$, $B(p)$ for
its block and $\sigma(p)$ for its choice. Every choice has a weight $e^{u(\sigma)}$ with $|u|\le U$, every point a number $\vartheta(p)\in[0,1]$, and
$\vartheta(\sigma)=\sum_{p\in\sigma}\vartheta(p)$. A bar denotes the average over the $m$ choices of a block. Two blocks are \emph{joined at} $p\in B$ if $p$ has a neighbour
in the other block. Let $Z$ be the sum of $\prod_Be^{u(\sigma_B)}$ over all selections of one choice from each block without adjacent points.

The instance is \emph{clean} for $\eta$ if

(D) $|N(p)|\le(\vartheta(p)+\eta)\,m/2$ for every point $p$;

(T1) between two blocks there is at most one edge;

(T2) if $z\ne z'$ are neighbours of a point $v$ (by (T1) in different blocks $B_1,B_2$), then no block is joined both to $B_1$ at a point other than $z$ and
to $B_2$ at a point other than $z'$; and $B_1,B_2$ are not joined to each other at a point of $B_1$ other than $z$ or at a point of $B_2$ other than $z'$.

\stmt{THEOREM B.2}
For all $k$, $U$ and $\varepsilon>0$ there are $\eta>0$ and $m_0$ such that every clean instance with $m\ge m_0$ satisfies
$\ \log Z\ge\sum_B\bigl(\log m+\bar u_B-\kappa\,\bar\vartheta_B-\varepsilon\bigr)$.\upr

\lead{Constants and colours.} Choose $\eta\le\frac1{18}$, then the number $K$ of batches, then $m_0$. Colour the blocks with $0,\dots,K-1$ such that
every point $p$ has at most $(\vartheta(p)+2\eta)\,m/(2K)$ neighbours in blocks of colour $l$, for every $l$; call their set $N_l(p)$. For random colours these numbers are sums of
independent indicators, as the neighbours lie in different blocks. One requirement fails with probability $e^{-c(\eta,K)m}$ and shares colours with at most a power of $m$ others, so Lemma~B.1
applies. The $K$ cyclic shifts of the colouring are as good. Put
\[
S_j=1-(1+6\eta)\frac j{2K},\qquad\text{so } \tfrac13\le S_j\le1 .
\]

\lead{The state.} Before batch $j$ some blocks are \emph{kept}, with their final choice; the others are \emph{open}. Every point $p$ of an open block is alive or dead, and has a number $s_j(p)\in[S_j,1]$, with
$s_0=1$. Put $M_j(p)=\mathbf 1[p\text{ alive}]/s_j(p)$, and $M_j(\tau)=\prod_{p\in\tau}M_j(p)$ for a set $\tau$; for subsets of choices it is at most $3^k$. We maintain:

(a) for every open block and $\varphi\in\{1,u,\vartheta\}$, the average of $M_j\varphi$ over its choices differs from $\bar\varphi$ by at most $\eta j/K$;

(b) for every point $v$ of an open block and every colour $l\ge j$,\quad $\sum_{z\in N_l(v)}M_j(\sigma(z)\setminus z)\le|N_l(v)|+\frac jK\cdot\frac{\eta m}K$;

(c) for every point $v$ of an open block and every colour $l<j$, at most $(2k+2)m/K^2$ points of $N_l(v)$ lie in open blocks.

\noindent At $j=0$ all this is trivial. The open blocks of a colour $l<j$ are those that were dropped in batch $l$.

\lead{Batch $j$.} Every block $B$ of colour $j$ independently picks a choice with probability $p(\sigma)=M_j(\sigma)/(mY_B)$, where $Y_B\in[1-\eta,1+\eta]$ is the average of $M_j$. A point $v$ of an open
block is \emph{hit} if a neighbour of $v$ is in the pick of another block; hit points die. A block of colour $j$ is \emph{dropped} if its pick is adjacent to the pick of another block. The other
blocks of colour $j$ are kept. Dropped blocks stay open, and their picks also count as hits.

\emph{Probability of a hit.} For $z\in N_j(v)$ we have $p(\sigma(z))\le M_j(\sigma(z)\setminus z)/(S_jm(1-\eta))$. By (b) and the colouring
\begin{equation}
\sum_{z\in N_j(v)}p(\sigma(z))\ \le\ \frac{(\vartheta(v)+2\eta)/2+\eta}{KS_j(1-\eta)}\ \le\ H_j(v):=\frac{\vartheta(v)+6\eta}{2KS_j}\ \le\ \frac2K .\tag{B.2}
\end{equation}
Let $h_j(v)\le H_j(v)$ be the exact probability that $v$ is hit, and put $s_{j+1}(v)=s_j(v)(1-h_j(v))$. Then $s_{j+1}(v)\ge S_j(1-\frac{1+6\eta}{2KS_j})=S_{j+1}$.

\emph{Averages.} The expectation of $M_{j+1}(p)$ is exactly $M_j(p)$. Whether $p$ is hit depends only on the picks of the blocks joined to $B(p)$ at $p$. By (T1) these are
different blocks for different points of the same block, so these hits are independent, and $\mathbb E M_{j+1}(\tau)=M_j(\tau)$ for every $\tau\subseteq\sigma$.
In (a) the terms for different $\sigma$ are independent. In (b) the terms for different $z$ are independent by (T2). By Hoeffding's inequality (a) and (b) fail for $j+1$ with probability at most $e^{-c'm}$ for each requirement,
where $c'>0$ depends on $k,U,\eta,K$.

\emph{Dropped blocks.} Let $z\in N_j(v)$ and suppose that $B(z)$ is dropped. Either $B(z)$ picked $\sigma(z)$. These events are independent for different $z$, and by (B.2) their expected number is at most $2/K$. Or $B(z)$ picked another choice, and this has a point $y$ adjacent to another pick. This
event depends on the pick of $B(z)$ and on the picks of the blocks joined to $B(z)$ at points other than $z$. So by (T2) these events are independent for different $z$, and by (B.2) each has probability at most $2k/K$. As $|N_j(v)|\le m/K$, Hoeffding's inequality gives (c) for the colour $j$, except with probability $e^{-c'm}$.

\emph{All together.} Each requirement depends on at most a power of $m$ picks, and each pick influences at most a power of $m$ requirements. Let $\mathcal E$ be the event that all hold. By Lemma~B.1 with $\tau$ a small negative power of $m$, for large $m$,
\begin{equation}
\Pr(\mathcal E)\ge e^{-\eta W/K},\qquad \mathbb E[g\mid\mathcal E]\le(1+\eta)\,\mathbb E\,g\ \text{ for } g\ge0 \text{ depending on at most } k^2m^2+1\text{ picks}.\tag{B.3}
\end{equation}

\lead{The count.} Let $Z_j$ be the sum of $\prod e^{u(\sigma_B)}$ over all selections of choices of alive points from all open blocks, without adjacent points. So $Z_0=Z$. With $q=1/K$,
\begin{equation}
Z_j\ \ge\ \mathbb E\Bigl[\mathbf 1_{\mathcal E}\prod_{B\text{ kept in batch }j}(1-q)\frac{e^{u(\sigma_B)}}{p(\sigma_B)}\ \prod_{B\text{ dropped}}q\ \cdot Z_{j+1}\Bigr].\tag{B.4}
\end{equation}
Indeed, fix the set $L$ of dropped blocks and their picks. The picks of the kept blocks and a selection counted by $Z_{j+1}$ together form a selection counted by $Z_j$, and different ones give different selections. In the expectation the factors $p(\sigma_B)$
of the kept blocks cancel, and those of the dropped blocks add up to at most $1$. So $L$ contributes at most $q^{|L|}(1-q)^{W_j-|L|}Z_j$, where $W_j$ is the number of blocks of colour $j$. These numbers add up to $Z_j$.

\emph{Claim.} If the state before batch $j$ satisfies (a)--(c), then
\[
\log Z_j\ \ge\sum_{B\text{ of colour }l\ge j}\bigl(\log m+\bar u_B+\bar\vartheta_B\log S_l-\varepsilon_1\bigr)+\sum_{B\text{ dropped before}}(\log m-C)-\sum_{i\ge j}\frac{\eta W}K,
\]
where $\varepsilon_1=C\bigl(\eta+\frac{\log K}K\bigr)$.

\emph{Step from $j+1$ to $j$.} Apply Jensen's inequality to (B.4), conditioned on $\mathcal E$, and use the claim for $Z_{j+1}$. We need the contribution of one block $B$ of colour $j$. For its pick $\sigma$ put
\[
G=u(\sigma)-\log p(\sigma)=\log m+\log Y_B+u(\sigma)+\sum_{p\in\sigma}\log s_j(p),\qquad\text{so } |G-\log m|\le C .
\]
If $B$ is kept, it contributes $G+\log(1-q)$; if it is dropped, $\log q+\log m-C\ge G-C-\log K$. We use (B.3) twice: for $g=C-(G-\log m)$, which costs $C\eta$, and for
$g=(C+\log K)\mathbf 1[B\text{ dropped}]$, whose expectation is at most $\frac{2k}K(C+\log K)$ by (B.2). So $B$ contributes at least $\mathbb EG-C\eta-C\frac{\log K}K$. It remains to bound $\mathbb EG$. As $\log(1-\lambda x)\ge\lambda\log(1-x)$ for $0\le\lambda\le1$, we get from $1-h_i\ge1-H_i$, with $\lambda=\frac{\vartheta(p)+6\eta}{1+6\eta}$,
\[
\log s_j(p)\ \ge\ \lambda\sum_{i<j}\log\Bigl(1-\frac{1+6\eta}{2KS_i}\Bigr)=\lambda\sum_{i<j}\log\frac{S_{i+1}}{S_i}=\lambda\log S_j\ \ge\ \vartheta(p)\log S_j-C\eta .
\]
Hence $\mathbb EG\ge\log m+\log Y_B+\frac1{Y_B}\overline{M_j\,(u+\vartheta\log S_j)}-C\eta\ge\log m+\bar u_B+\bar\vartheta_B\log S_j-C\eta$ by (a).

\emph{After the last batch} only the dropped blocks are open. Let each of them pick from the law $p$ above, with $j=K$. A choice has probability at most $C/m$. By (c) a point has at most $(2k+2)m/K$ neighbours in open blocks, so the probabilities of all possible
conflicts that involve a given block add up to at most $C/K$. By Lemma~B.1 with $\tau=C_1/K$ and a larger constant $C_1$ there is no conflict with probability at least $e^{-|L|}$, where $|L|$ is the number of open blocks. Each selection has weight at least $\prod_Bp(\sigma_B)\,me^{-C}$. So $\log Z_K\ge|L|(\log m-C)$.

\emph{Conclusion.} The claim for $j=0$ gives $\log Z\ge\sum_B(\log m+\bar u_B+\bar\vartheta_B\log S_{l(B)}-\varepsilon_1)-\eta W$, where $l(B)$ is the colour of $B$. Average over the $K$ shifts of the colouring. As $S_j$ decreases, $\frac1K\sum_{j<K}\log S_j\ge\int_0^1\log(1-(1+6\eta)\frac t2)\,dt\ge-\kappa-C\eta$. Choose $\eta$ small and $K$ large.\pmark

\subsection*{The sample}

Let $f_B\le F$ be the density of $\nu_B$. We may assume $F\ge1$. In this part neighbours are always neighbours in other blocks. Call a choice of a block \emph{proper} if it has no conflict inside.

\lead{Drawing.} Put $\varepsilon_0=\varepsilon/10$ and $u(\sigma)=-\log\max(f_B(\sigma),\varepsilon_0)$, so $|u|\le U=\log(F/\varepsilon_0)$. As $x\log\max(x,\varepsilon_0)\le x\log x+\varepsilon_0$, the mean of $u$ under $\nu_B$ is at least $\operatorname H(\nu_B)-|B|\log(2d)-\varepsilon_0$.
For every block take $m$ \emph{draws}, independent with law $\nu_B$. Every draw is a new object with new points, and a point $p$ that is a copy of the label $v$ has $\vartheta(p)=\theta(v)$. Let $Z$ be the weighted count of the part on clean instances for this instance if all draws are proper, and $Z=0$ otherwise. As $f_Be^u\le1$,
\begin{equation}
\IT(G)\ \ge\ (2d)^n\,\mathbb E\bigl[Z/m^W\bigr].\tag{B.5}
\end{equation}
So it is enough that with probability at least $e^{-\varepsilon_0W}$ the instance is clean for $2\eta$, has only proper draws, and the averages of $u$ and $\vartheta$ over the draws of each block are within $\eta$ of their means under $\nu_B$. Theorem~B.2 and (B.5) then give Theorem~7.4.
The constants are chosen in the order $k,F,\varepsilon\to U\to\eta\to m\to\delta$.

\lead{Good samples.} Consider closed walks through $l\in\{2,3,4\}$ different blocks that enter the $j$-th block at a point $a_j$ and leave it at a point $b_j$ adjacent to $a_{j+1}$. If $a_j\ne b_j$, we call this a \emph{change} in the $j$-th block. We call the walk \emph{bad} if it has at least one change.
\emph{If there is no bad walk, then (T1) and (T2) hold.} Two edges between two blocks give a bad walk with $l=2$. In (T2), let a block be joined to $B_1$ at a point other than $z$ and to $B_2$ at a point other than $z'$. It is not the block of $v$, by (T1); so there is a bad walk with $l=4$. If $B_1$ and $B_2$ are joined in one of the ways excluded in (T2), there is a bad walk with $l=3$.

We use Lemma~B.1, where $I$ is the set of all $mW$ draws. For $S\subseteq I$ let $\mathcal G(S)$ be the event that all draws in $S$ are proper; that no bad walk consists of points of draws in $S$; that every point $p$ of a draw in $S$ has at most $T_p=(\vartheta(p)+2\eta)m/2$ neighbours in the draws in $S$; and that the averages of $u$ and $\vartheta$ are right for
every block whose $m$ draws are all in $S$. These events decrease as $S$ grows. Let $\tau=\varepsilon_0/m$. We add a draw $i$ of a block $X$ to $S\setminus i$ and bound the left side of (B.1).

1. \emph{The draw $i$ is not proper.} Conflicts inside a choice of positive probability are on light links. For two rows of $X$ there are at most $2d\cdot\delta d$ such conflicts, and each pair of labels has probability at most $F/(2d)^2$. So this has probability at most $C\delta$.

2. \emph{The averages of $X$ are wrong.} This concerns the $m$ draws of $X$. By Hoeffding's inequality it adds at most $e^{\varepsilon_0}\cdot4e^{-c\eta^2m}$.

3. \emph{A point has too many neighbours.} For a label $v$, the number of its neighbours in a draw is at most $k$, and the sum of its expectations over all draws is $\theta(v)m/2$. Let $E_v=\prod_De^{\lambda n_D(v)}$, where $D$ runs over draws in $S$ and $n_D(v)$ is the number of neighbours of $v$ in $D$. Write $E_v=\prod_D(1+g_D)$ with $g_D\ge0$ and expand. The products over sets of draws are
functions as in Lemma~B.1, and the weights $e^{\tau|J|}$ change the sum of their expectations to
\[
\prod_D(1+e^\tau\,\mathbb E\,g_D)\ \le\ \exp\Bigl(e^\tau\sum_D\mathbb E\bigl[e^{\lambda n_D(v)}-1\bigr]\Bigr)\ \le\ \exp\Bigl(e^{\tau+\lambda k}\,\lambda\,\theta(v)\frac m2\Bigr).
\]
With $\lambda$ a small multiple of $\eta$ this is at most $e^{\lambda T_v-c\eta^2m}$. If a point $p$ of the draw $i$ itself has too many neighbours, then $\sum_{p\in i}e^{-\lambda T_p}E_p\ge1$, and this adds at most $Ce^{-c\eta^2m}$. Otherwise some point $p$ of another draw $b$ has too many neighbours, and the
draw $i$ contains a neighbour of $p$. We use the functions $\mathbf 1[p\in b]\,\mathbf 1[i\text{ contains a neighbour of }p]\,e^{\lambda(k-T_p)}E_p$, where $E_p$ is taken over the draws other than $i$ and $b$. Their expectations add up to at most $Ce^{-c\eta^2m}$ times the sum over all $b$ and $p\in b$ of the probability that $i$ contains a neighbour of $p$. This sum is at most $m$ times the number of edges between
$X$ and other blocks, divided by $4d^2$, so at most $m\cdot2dk\cdot d/(4d^2)=km/2$.

4. \emph{There is a bad walk through a point of $i$.} We use the probabilities that the at most eight draws with the points $a_j$, $b_j$ contain a bad walk; $J$ is the set of these draws, one of which is $i$, so the weight $e^{\tau|J|}$ is at most $e^{8\tau}$.

Fix $l$ and the set of the $c\ge1$ blocks with a change. The walk has $l+c$ points. As all densities are at most $F$, given different points have given labels with probability at most $F^8(2d)^{-(l+c)}$. There are at most $m^8$ ways to number the draws. It remains to count the closed walks of labels. Let $E$ and $D$ be the matrices, indexed by all labels, with
\[
\begin{aligned}
E_{vw}&=\tfrac1{2d}\quad\text{if $v,w$ are adjacent and in different blocks,}\\
D_{vw}&=\tfrac1{2d}\quad\text{if $v,w$ are in the same block,}
\end{aligned}
\]
and $0$ otherwise. The sum of the probabilities is at most $F^8m^8\sum_xM_{xx}$, where $x$ runs over the at most $2dk$ labels of $X$ and $M$ is the product of $l$ factors $E$ and $c$ factors $D$ in the order of the walk, which we begin where it enters $X$. So every $D$ in it is followed by an $E$. The rows and columns of $E$ have sums at most $\frac12$, and those of $D$ at most $k$.
All links between different blocks are light, so
\[
(DE)_{vw}\le\frac{k\delta d}{(2d)^2}=\frac{k\delta}{4d}\qquad\text{for all }v,w .
\]
Write $M=M'(DE)M''$. Then $M_{xx}\le\frac{k\delta}{4d}\sum_vM'_{xv}\sum_wM''_{wx}\le\frac{k^4\delta}{4d}$, and the sum over $x$ is at most $k^5\delta$. So this item adds at most $Cm^8\delta$.

Altogether the left side of (B.1) is at most $C\bigl(m\,e^{-c\eta^2m}+m^8\delta\bigr)$, where $\lambda$ and $c$ depend only on $k,U,\varepsilon$. This is less than $1-e^{-\tau}$, which is at least $\varepsilon_0/(2m)$, if first $m$ is large and then $\delta$ is small. So $\Pr(\mathcal G(I))\ge e^{-\tau mW}=e^{-\varepsilon_0W}$.\pmark

\Needspace{16\baselineskip}
\parttitle{C}{Computations}

The programs are in the folder \lean{computations} of the repository. They all verify with integers or exact fractions. Only \lean{graphb.py} and the programs in \lean{few-rows/search} also use floating-point numbers, to find their certificates before they check them exactly. Some programs need NumPy or SciPy.

\begin{center}\small\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright}p{.21\linewidth}>{\raggedright}p{.32\linewidth}>{\raggedright\arraybackslash}p{.40\linewidth}@{}}
\toprule
\textsf{\textbf{Used in}} & \textsf{\textbf{Program}} & \textsf{\textbf{What it checks}}\\
\midrule
Lemma 6.3(a), three rows & \lean{three-rows/check.py} & the identity (A.10) and the signs of all coefficients, in exact fractions\\
the same & \lean{three-rows/second_check.py} & the same; a second, independent program, which also tests the estimates on random graphs\\
Theorem 9.1, the bound & \lean{few-rows/symbolic.py} & all coefficients of (9.1) for $n\le6$, from \lean{full_4.json} to \lean{full_6.json}, modulo nine primes\\
the same & \lean{few-rows/second_check.py} & the same in integers, all signs, and the two facts used for equality; an independent program\\
the same & \lean{few-rows/check_full.py} & both sides of (9.1) on random graphs; \lean{check.py} for versions with fewer terms\\
Theorem 9.1, equality & \lean{few-rows/equality.py} & all signs, and the two facts used for equality\\
Theorem 9.1, seven rows & \lean{few-rows/check_compact.py} & the calculation for seven rows, from \lean{compact_7_equality.json}; it also writes out (9.1) in full, and then the programs above apply to it\\
the same & \lean{few-rows/second_}\newline\lean{check_compact.py} & the same; an independent program\\
Section 9, one label & \lean{one-label/check_one_label.py} & (9.4), (9.5), 9.2, 9.3 on random systems\\
Section 11, weighted switches & \lean{weighted-switches/check.py} & $N_0$, $N_1$ and $S$ for the graphs with $975$ and $991$ rows\\
Section 11, deleting a row & \lean{deleting-a-row/graphb.py} & exact certificates for $392$ classes of graphs $G'$\\
\bottomrule
\end{tabular}
\end{center}

For Theorems~6.2, 6.4, 8.4 and~9.1 Lean does not rely on these programs; its kernel checks the certificates itself. The scalar inequalities of Section~4 are part of the Lean proof described there.

\parttitle{D}{Lean}\label{lean}

The theorems in the first table were proved in version~3, with Lean~4.37.1 and Mathlib~4.37.1 \cite{ML}. They depend only on the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. There is no \lean{sorry} outside the file \lean{Challenge.lean}, no added axiom and no
\lean{native_decide}. Starred theorems are restated in \lean{Challenge.lean}.

\begin{leantable}
\lean{Transversals.sparse_count}$^{*}$ & Theorem 7.1\\
\lean{Transversals.independent_half_count}$^{*}$, \lean{Half.with_correction} & Theorem 8.1\\
\lean{Transversals.coins}$^{*}$, \lean{Elimination.eliminate} & Thm.~8.2, Lem.~8.3\\
\lean{PinExample.counterexample}$^{*}$ & Theorem 10.1\\
\end{leantable}

Version~4 added the Lean proofs of Theorem~4.1, with all lemmas of Section~4 (namespace \lean{RegularPieces}), and of Theorem~8.7 (namespace \lean{RingLinks}). They depend on the same three axioms.

\begin{leantable}
\lean{pieces_version}$^{*}$, \lean{regular_version}$^{*}$ & Theorem 4.1\\
\lean{row_intact} & Theorem 4.8\\
\lean{average_version}$^{*}$, \lean{weighted_version}$^{*}$, \lean{degree_version}$^{*}$ & Theorem 8.7\\
\end{leantable}

It also added the Lean proof of Theorems~5.1 and~5.3 (namespace \lean{DenseLinks}), with the same three axioms. Lean also has a version of Theorem~5.1 in which any set of dense links may be chosen, if the components that it forms are joined along a forest (\lean{dense_links_of_subgraph}). Theorem~5.2 is formalized in a variant that serves the same induction. There labels may have mass $0$, and the row $M$ stays as a row without conflicts. The factor $2^{1-n}$ becomes $2^{-k}$, where $k$ grows by one in each merging. The step from this variant to the printed statement is not in Lean.

\begin{leantable}
\lean{dense_links}$^{*}$, \lean{dense_links_two_components}$^{*}$, \lean{dense_links_of_subgraph}$^{*}$ & Theorem 5.1\\
\lean{MeasuredGraph.GoodUpTo.of_merge} & Theorem 5.2\\
\lean{two_rows}$^{*}$ & Theorem 5.3\\
\end{leantable}

New in version~5 are the following theorems, again with the same three axioms. Those for Theorem~9.1 form a project of their own, in the folder \lean{lean-few-rows}; the names with \lean{eq_iff} are for the case of equality.

\begin{leantable}
\lean{OneFreeRow.one_free_row}$^{*}$ & Theorem 6.2\\
\lean{AverageDegree.average_degree_count}$^{*}$, \lean{average_degree_sharp}$^{*}$ & Theorem 7.2\\
\lean{NoOverlap.no_overlap}$^{*}$ & Theorem 8.5\\
\lean{four_rows}, \lean{four_rows_eq_iff}; also \lean{five}, \lean{six} & Theorem 9.1\\
\lean{four_weighted_rows}, \lean{four_weighted_rows_eq_iff}; also \lean{five}, \lean{six} & the same, weights\\
\end{leantable}

The complete project compiles with Lean~4.37.1 and Mathlib~4.37.1, and the build prints the axiom report. The file \lean{Challenge.lean} restates the starred theorems, including those for $d=2$ in~\cite{SR}. The README of the repository says which outside checkers have been run. Theorems~5.1 and~5.3 are proved by way of a stronger statement, a random transversal of bounded density. Theorem~9.1 is not among the starred ones.

\textbf{Added in versions~6 and~7.} Theorem~9.1 for seven rows is in the folder \lean{lean-few-rows} too. The other theorems are in the main project, which requires \lean{lean-few-rows} as a package for the proof of Theorem~8.4. In the variant of Lemma~5.5 labels may have mass $0$, the row $r$ stays as a row without conflicts, and the constant is $2^{-k}$ as for Theorem~5.2; the step to the printed lemma is not in Lean. In \lean{short_rows} the total number of labels is given in place of $\varepsilon$. All depend on the same three axioms.

\begin{leantable}
\lean{seven_rows}, \lean{seven_rows_eq_iff} & Theorem 9.1, $n=7$\\
\lean{seven_weighted_rows}, \lean{..._eq_iff} & the same, weights\\
\lean{ShortRows.short_rows}$^{*}$, \lean{through_every_label}$^{*}$ & Theorem 3.3\\
\lean{TwinHalves.twin_halves}$^{*}$, \lean{twin_halves_all_but_two}$^{*}$ & Theorem 5.4\\
\lean{DenseLinks.MeasuredGraph.GoodUpTo.of_split} & Lem.~5.5, variant\\
\lean{OneFreeRow.two_labels}$^{*}$ & Theorem 6.4\\
\lean{WeakLinks.bounded_density}$^{*}$ & Theorem 7.5\\
\lean{WeakLinks.blocks_with_weak_links}$^{*}$, \lean{small_groups}$^{*}$ & Theorems 7.4, 7.3\\
\lean{NestedHalves.nested_halves}$^{*}$ & Theorem 8.4\\
\lean{TwoChoices.two_choices}$^{*}$, \lean{two_solutions}$^{*}$ & Theorem E.1\\
\end{leantable}

\textbf{Added in version~9.} Theorem~8.8 is \lean{CoreRows.bound_of_core}, and its last claim is \lean{CoreRows.blocked_le}. The remark after it, which combines it with Theorems~6.2 and~9.1, is \lean{OneLinkRowsCheck.bound_of_one_link}, in the file \lean{CheckOneLinkRows.lean}, since version~13.

The ring has exactly $2d^n$ independent transversals, every label lies in $d^{n-1}$ of them, and there are two components: \lean{RingExamples.ring_count}, \lean{ring_count_through} and \lean{ring_reachable}.

\textbf{Added in version~10.} Theorem~6.6 is \lean{MergeDense.bound_of_merges}. It allows every merge by a function $\tau$ that satisfies the conditions in the proof, along any link. That the links in Table~6.1 have such functions is \lean{merge_of_complete}, \lean{merge_of_regular}, \lean{merge_of_le} (third line), \lean{merge_of_cut} and \lean{merge_of_le_three} (fourth line) and \lean{merge_of_dense} (last line). Lemma~6.5 is contained in \lean{count_merge}, and the inequalities of Lemma~6.7 are \lean{cut_min}, \lean{cut_of_eq}, \lean{cut_of_le} and \lean{cut_two_rpow}. In Lean the fourth line may also be used in trees, at cost $E-1$; by Lemma~6.7(b) this is never less than $\varphi$. Not in Lean as statements of their own are the remark that the condition on $R$ may be checked before the merges, for which Lean has the step for one merge (\lean{nbr_update_le}), and the examples in Section~6.4.

The Lean proof of Theorem~7.4 follows Appendix~B. It carries the bound $M_j(p)\le S_j^{-\lambda(p)}$ with $\lambda(p)=(\vartheta(p)+6\eta)/(1+6\eta)$ through the batches, where the text derives it at the end. For the sample it controls only the average of $u-\kappa\vartheta$, from below, and some constants differ.

\textbf{Added in version~12.} Theorems~3.1 and~3.2 with $d/10$, again with the same three axioms. The proof is in the folder \lean{ConstantTen}, and Appendix~G follows it. In Lean the stages of Section~G.5 are an induction on~$J$, and labels are counted without division by~$d$. The older names \lean{Transversals.uniform_count} and \lean{component_count} stay for the bounds with $d/20$, which are now corollaries.

\begin{leantable}
\lean{Transversals.uniform_count_ten}$^{*}$, \lean{component_count_ten}$^{*}$ & Theorems 3.1, 3.2\\
\lean{ConstantTen.Closed.direct_rule}, \lean{single_rule}, \lean{allSteps_rule} & Lemma G.1\\
\lean{ConstantTen.Closed.agree_ge} & Lemma G.2\\
\lean{ConstantTen.Closed.search} & Lemma G.3\\
\lean{ConstantTen.Closed.bad_le}, \lean{ConstantTen.exponent_le} & Lemma G.4, $E_j$\\
\lean{ConstantTen.Closed.iterate}, \lean{half_le} & Lemma G.5\\
\lean{ConstantTen.Closed.approx}, \lean{Closed.count} & Section G.6\\
\end{leantable}

All results in Table~1.1, and Theorem~E.1, are in Lean.

\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
git clone https://github.com/Sinity/independent-transversals
cd independent-transversals
lake exe cache get && lake build      # prints the axiom report
(cd lean-few-rows && lake build)      # Theorem 9.1
lake comparator --config comparator.json
\end{verbatim}
\end{minipage}

\parttitle{E}{Two choices per row}

This lemma shows in a simple case where the factor $2$ in the conjecture comes from.

\thm{E.1}{TwoChoices.two_choices, two_solutions}
A 2-CNF formula on $n\ge1$ variables, each clause on two different variables, such that every set $S$ of variables contains at most $|S|$ clauses, has at least two satisfying assignments.

More generally, let each of $n$ rows have two labels. Give every pair $e$ of labels in different rows a conflict $t_e\in[0,1]$ such that for every set $S$ of rows the conflicts inside $S$ have sum at most $|S|$. Then
$\sum_x\prod_{e\subseteq x}(1-t_e)\ge2$, where $x$ runs over the choices of one label from each row.\upr

\pf \emph{Rounding.} Call the sum $F(t)$. Among the allowed $t$ with the least $F(t)$ take one with the largest $\sum_et_e^2$. We claim that all $t_e$ are $0$ or $1$. The function $F$ is affine in each $t_e$, and its mixed second derivatives are nonnegative. So $F(t+d)+F(t-d)\le2F(t)$ if $d$ changes one $t_e$, or two of them by opposite amounts. If $t+d$ and $t-d$ are both allowed and $d\ne0$, then $F$ is least at both, and one of them has a larger sum of squares, a contradiction.

Suppose that some $t_e$ is fractional. If no set $S$ with equality contains $e$, a small change of $t_e$ alone is allowed in both directions. Otherwise take a smallest set $S$ with equality that contains a fractional $e$. The sum inside $S$ is an integer, so $S$ contains another fractional $t_f$. The sets with equality are closed under intersection. So by minimality each of them contains both $e$ and $f$ or neither, and small opposite changes of $t_e$ and $t_f$ are allowed in both directions.

\emph{Clauses.} Now each conflict $1$ is a clause that forbids one pair of labels, and we have the first form. We use induction on~$n$; for $n=1$ there is no clause. Let $n\ge2$. If a variable $r$ occurs with at most one sign, make this literal true and remove $r$ with its clauses. Otherwise all $2n$ literals occur in the at most $n$ clauses, so each occurs exactly once. Let $r\vee u$ and $\neg r\vee v$ be the clauses with~$r$.

If $u$ and $v$ have different variables, replace both clauses by $u\vee v$ and remove~$r$. A set $S$ that contains the variables of $u$ and $v$ had, together with $r$, at most $|S|+1$ clauses; it loses two and gains one. Every solution of the new formula extends to~$r$. If $u$ and $v$ have the same variable $s$, then $v=\neg u$. The two clauses have two solutions in $r$ and $s$, and no other clause contains $r$ or~$s$. If there are other variables, combine them with a solution for those.\pmark

If each label has total conflict at most $1$, the hypothesis holds, and this case also follows from Lemma~8.3. The rounding is a form of pipage rounding. We found no source for the statement, but it may be known.

\parttitle{F}{Rows that are too short: proof of Theorem 3.3}

We prove (a) with $3000$ in place of $14000$. Let $M$ be the number of independent transversals. The \emph{mass} of a set of labels is its size divided by $d$, so the neighbours of a label have mass at most $1$. Put $\alpha=\sum a_i=2-\varepsilon<2$.

\emph{Few rows.} For $n=1$ we have $M=\varepsilon d$. For $n=2$ let $a_1\ge a_2=b$. At most $(2-a_1)d\cdot d$ pairs conflict, so $M\ge(2-a_1)(1-b)d^2=(\varepsilon+b)(1-b)d^2$ with $0\le b\le1-\varepsilon/2$. This is concave in $b$ and at least $\varepsilon d^2/2$ at both ends. From now on let $n\ge3$ and $N=n-2$.

\lead{1. The algorithm.} The input is a set $P$ of \emph{marked} labels, a set $R$ of rows, and an independent set $X$ of labels, at most one in each row, with a marked label in every row outside $R$. There are two versions. In the \emph{vacant} version $X$ has no label in the rows of $R$, in the \emph{occupied} version it has an unmarked label in each of them. The algorithm wants to put marked labels into the rows of $R$.

It keeps marked labels $z_1,\dots,z_g$, the \emph{centres}, no two of them adjacent. Let $B_i$ be the set of rows in which $X$ contains a neighbour of $z_i$. The sets $B_i$ are nonempty, disjoint from each other and from $R$, and $z_i$ lies in a row of $R\cup B_1\cup\dots\cup B_{i-1}$. Put $B=\bigcup B_i$, $S=R\cup B$ and $A=\{z_1,\dots,z_g\}$, so $|A|\le|B|$. A label in a row of $S$ is \emph{covered} if it is adjacent to a centre or to a label of $X$ in the rows of $S$.

\emph{One step.} Take a marked uncovered label $y$ in a row of $S$; if there is none, stop. If $y$ has neighbours in $X$, they all lie outside $S$, and $y$ becomes the next centre. Otherwise put $y$ into $X$, in place of the label of its row. If this row is in $R$, it leaves $R$, all centres are forgotten, and a new phase begins. If it is in $B_j$, it leaves $B_j$, and the centres after $z_j$ are forgotten. If $B_j$ is now empty, then $z_j$ has no neighbour left in $X$; forget it as a centre and put it into $X$ in the same way.

\emph{It ends.} Within a phase the vector $(|B_1|,\dots,|B_g|,n+1,n+1,\dots)$ of length $n+1$ decreases lexicographically, and every phase makes $R$ smaller. When the algorithm stops with $R\ne\emptyset$, no uncovered label in $S$ is marked. The mass of the uncovered labels in $S$ is then at least
\begin{align*}
2|S|-\sum_{i\in S}a_i-|B|-|A|&=2|R|+|B|-|A|-\sum_{i\in S}a_i&&\text{(vacant)},\\
2|S|-\sum_{i\in S}a_i-|S|-|A|&\ge|R|-\alpha&&\text{(occupied)}.
\end{align*}

\lead{2. Random marks.} Mark every label independently with probability $p=1-e^{-k/(2d)}\le k/(2d)$, where $k\ge1$; call this a \emph{palette} with parameter $k$.

\emph{Claim 1. Fix the graph and, in the occupied version, the labels of $X$ in $R$. Let $t>0$. The probability that the algorithm can stop with $|A|+|B|\le m$ and uncovered mass at least $t$ is at most $e^{-kt/2}k^m(3e)^n$.}
Such a stop gives $R$, $B$, $A$ and the labels of $X$ in $B$. The labels in $A$ and of $X$ in $B$ are different, marked and covered, and at least $td$ uncovered labels are not marked. For fixed data this has probability at most $p^{|A|+|B|}e^{-kt/2}\le k^m(p/k)^{|A|+|B|}e^{-kt/2}$. Now sum over the data. A row is outside $S$, in $R$, or in $B$ with one of at most $2d$ labels; this gives at most $(2+2dp/k)^n\le3^n$. The sets $A$ give at most $(1+p/k)^{2dn}\le e^n$.

\lead{3. A first transversal.} Take two palettes $P,Q$ with parameter $64n^2$.

\emph{Claim 2. With probability at least $0.98$ we find an independent transversal whose labels lie in $P\cup Q\cup\{u\}$. Here $u$ is a random label, or absent, with $\Pr(u=v\mid P,Q)\le1/(\varepsilon d)$ for every label $v$.}
By Claim~1 with $t=\frac12$ and $m=2n$, the vacant algorithm with $P$ stops with uncovered mass at least $\frac12$ with probability at most $\exp\bigl(n(1+\log3+2\log(64n^2))-16n^2\bigr)<0.01$. Suppose that this does not happen, and start with all rows vacant. If all rows are filled, we are done.
Otherwise the algorithm stops with uncovered mass $h<\frac12$, and $2|R|+|B|-|A|\le h+\alpha<\frac52$. As $|B|\ge|A|$, we get $|R|=1$ and $|A|=|B|$. So every $B_i$ is a single row, and $h\ge2-\alpha=\varepsilon$. Choose $u$ uniformly among the $hd\ge\varepsilon d$ uncovered labels in $S$, by a choice that does not depend on $Q$.

Forget $X$ outside $S$ and put $u$ into its row. If this row is $B_j$, then $z_j$ has lost its only neighbour in $X$; put $z_j$ into its row, and go on in this way until the vacant row is filled. Now $S$ is filled with labels from $U\cup\{u\}$, where $U$ consists of $A$ and the labels of $X$ in $B$. The $2|S|-2$ labels of $U$ cover mass $2|S|-\sum_{i\in S}a_i-h$ in $S$. So their neighbours outside $S$ have mass at most $\sum_{i\in S}a_i+h-2$, and together with those of $u$ at most $\sum_{i\in S}a_i+h-1$. Delete all these neighbours. The rows outside $S$ then have total deficit at most $\alpha+h-1=1+h-\varepsilon<\frac32$. Run the vacant algorithm on them with the palette $Q$, starting with all of them vacant. This smaller graph does not depend on $Q$, so with probability at least $0.99$ the algorithm never stops with uncovered mass at least $\frac12$. But if it stops with a vacant row, the uncovered mass is at least $2-(1+h-\varepsilon)>\frac12$. So all rows are filled.

\lead{4. Smaller and smaller palettes.} For $j\ge1$ let $\delta_j=2^{-j}$, $\zeta_j=4j+20$ and $k_j=2\zeta_j/\delta_j$. Let $J\ge1$ be the least integer with $\delta_JN<1$. Then $2^J\le2N$. Start with the transversal of Claim~2. For $j=J,J-1,\dots,1$ take a new palette $P_j$ with parameter $k_j$, let $R$ be the set of rows whose label is not in $P_j$, and run the occupied algorithm as long as $|R|\ge2+\delta_jN$.

\emph{Claim 3. Given everything before it, the run for $j$ stops too early with probability at most $e^{-(j+1)N}$.}
At such a stop the uncovered mass is at least $|R|-\alpha\ge\delta_jN$, and $|A|+|B|\le2(n-|R|)\le2N$. By Claim~1 and $n\le3N$ the probability is at most $\exp\bigl(N(-\zeta_j+2\log k_j+3(1+\log3))\bigr)$. It remains to see that $2\log(8j+40)+2j\log2+3(1+\log3)\le\zeta_j-(j+1)$. For $j=1$ this is $15.43\le22$. From $j$ to $j+1$ the left side grows by less than $1.8$ and the right side by~$3$.

So with probability at least $0.98-\sum_{j\ge1}e^{-(j+1)}>\frac34$ everything succeeds. Let $c(v)$ be the least $j$ with $v\in P_j$, or $\infty$. After the run for $j$ fewer than $2+\delta_jN$ rows have a label outside $P_j$, and later runs only put in labels $v$ with $c(v)<j$. So in the final transversal fewer than $2+\delta_jN$ labels have $c>j$, for $1\le j\le J$. Leave out the two labels with the largest $c$. Among the other $N$ labels fewer than $\delta_jN$ have $c>j$, and none has $c>J$, so their values $c$ have sum at most $N+\sum_j\delta_jN\le2N$.

\lead{5. The count.} Let $T$ be an independent transversal. If it is the result, then for some two rows $r,s$ the values $c$ of the other $N$ labels of $T$ have sum at most $2N$, and $T_r$ and $T_s$ each lie in one of the palettes or are equal to $u$.
\begin{itemize}
\item For one label $\mathbb E\,6^{-c(v)}\le\sum_j6^{-j}k_j/(2d)=\frac1d\sum_j(4j+20)3^{-j}=13/d$. The marks of different labels are independent. So by Markov's inequality the first event has probability at most $6^{2N}(13/d)^N=(468/d)^N$.
\item A label lies in one of the palettes with probability at most $K/d$, where $K=64n^2+\sum_{j\le J}\zeta_j2^j\le160n^2$. Given all palettes, $u=T_r$ has probability at most $1/(\varepsilon d)$, and $T_r=T_s=u$ is impossible. So the second event contributes a factor of at most $(K^2+2K/\varepsilon)/d^2\le4K^2/(\varepsilon d^2)$, also together with the first.
\end{itemize}
Summing over $r,s$ we see that $T$ is the result with probability at most
\[
\frac{n^2}2\cdot\frac{4(160n^2)^2}{\varepsilon d^2}\Bigl(\frac{468}d\Bigr)^{n-2}=\frac{51200\,n^6\,468^{n-2}}{\varepsilon d^n}.
\]
The sum over all $M$ transversals is at least $\frac34$. As $51200/(\frac34\cdot468^2)<0.312$ and $0.312\,n^6\le6.2^n$ for $n\ge3$, we get $M\ge\varepsilon\,(d/(6.2\cdot468))^n\ge\varepsilon\,(d/3000)^n$.\pmark

\parttitle{G}{A choice in every row: proof of Theorems 3.1 and 3.2}

The proof follows the Lean proof (namespace \lean{ConstantTen}). Edges inside rows are discarded. Let $\mathcal F$ be a nonempty family of independent transversals that is \emph{closed}: a label without neighbours in $X\in\mathcal F$ may be written into its row, and the result is again in $\mathcal F$. We show $|\mathcal F|\ge(d/10)^n$. For Theorem~3.2 let $\mathcal F$ be a component of the reconfiguration graph. Theorem~3.1 follows, since there is an independent transversal by Haxell's theorem.

The \emph{mass} of a set of labels is its size divided by $d$. So a row has mass $2$, and the neighbours of a label have mass at most $1$. We write $\int f(u)\,du$ for the sum of $f$ over labels, divided by $d$. Let $\beta(u)$ be the set of the rows whose label in $X$ is a neighbour of $u$, and $b(u)=|\beta(u)|$. These rows \emph{block} $u$; the row of $u$ is never one of them. If $b(u)=0$, then $u$ is \emph{free}. A row blocks labels of mass at most $1$, so for every function $\psi\ge0$ on the rows
\begin{equation}\tag{G.1}
\int\sum_{j\in\beta(u)}\psi_j\,du\ \le\ \sum_j\psi_j ,\qquad\text{in particular}\quad\int b(u)\,du\le n .
\end{equation}

\subsection*{G.1\quad Local steps}

Let $D$ be a set of $r$ rows, the \emph{unfinished} rows, and $X_0\in\mathcal F$. Let $N_D$ be the number of $X\in\mathcal F$ that agree with $X_0$ on $D$.

\lem{G.1}{direct_rule, single_rule, allSteps_rule}
For every $D$ and $X_0$
\begin{align*}
(2r-n)\,d\,N_D&\le\sum_{i\in D}N_{D\setminus i}, &
(3r-n)\,d\,N_D&\le3\sum_{i\in D}N_{D\setminus i}, &
(4r-n)\,d\,N_D&\le\frac{99}{16}\sum_{i\in D}N_{D\setminus i}.
\end{align*}\upr

A \emph{step} from $X$ writes a new label $u$ into a row of $D$, the \emph{root}. Before that it may change the labels of one or two finished rows, the \emph{helpers}. There are four kinds (Figure~G.1).

\begin{itemize}
\item \emph{Direct}: $u$ is free.
\item \emph{Single}: $\beta(u)=\{j\}$, and $y$ is a free label of row $j$.
\item \emph{Fork}: $\beta(u)=\{j,k\}$, and $y$, $z$ are free labels of the rows $j$ and $k$.
\item \emph{Chain}: $\beta(u)=\{j\}$, $y$ is a label of row $j$ with $\beta(y)=\{k\}$, and $z$ is a free label of row $k$.
\end{itemize}
Here $j,k\notin D$, and the new labels $u,y,z$ are pairwise not adjacent. We write $z$, $y$, $u$ in this order. Each of them is free when its turn comes, so the result is in $\mathcal F$.

\fig{G.1}{\begin{tikzpicture}[x=1mm,y=1mm,every node/.style={font=\sffamily\footnotesize}]
\newcommand{\steprow}[4]{\fill[#4] (#1,#2) rectangle ++(17,5);\node[text=muted,anchor=west] at (#1+17.6,#2+2.5) {#3};}
\newcommand{\newlab}[3]{\fill[ink] (#1,#2) circle(1);\node[anchor=south,inner sep=1.4pt] at (#1,#2+2.4) {$#3$};}
\newcommand{\oldlab}[2]{\draw[clay,fill=white,line width=.8pt] (#1,#2) circle(1);}
\newcommand{\blockline}[4]{\draw[clay,line width=.8pt] (#1,#2)--(#3,#4);}
\steprow{0}{0}{root}{jade!30}\newlab{4}{2.5}{u}
\begin{scope}[xshift=36mm]\steprow{0}{0}{root}{jade!30}\steprow{0}{-13}{$j$}{thinrule!45}
\blockline{4}{2.5}{12}{-10.5}\newlab{4}{2.5}{u}\oldlab{12}{-10.5}\newlab{4}{-10.5}{y}\end{scope}
\begin{scope}[xshift=72mm]\steprow{0}{0}{root}{jade!30}\steprow{0}{-13}{$j$}{thinrule!45}\steprow{0}{-26}{$k$}{thinrule!45}
\blockline{4}{2.5}{12}{-10.5}\draw[clay,line width=.8pt] (4,2.5) .. controls (-5,-8) and (-3,-20) .. (12,-23.5);\newlab{4}{2.5}{u}\oldlab{12}{-10.5}\newlab{6}{-10.5}{y}\oldlab{12}{-23.5}\newlab{6}{-23.5}{z}\end{scope}
\begin{scope}[xshift=110mm]\steprow{0}{0}{root}{jade!30}\steprow{0}{-13}{$j$}{thinrule!45}\steprow{0}{-26}{$k$}{thinrule!45}
\blockline{4}{2.5}{12}{-10.5}\blockline{4}{-10.5}{12}{-23.5}\newlab{4}{2.5}{u}\oldlab{12}{-10.5}\newlab{4}{-10.5}{y}\oldlab{12}{-23.5}\newlab{4}{-23.5}{z}\end{scope}
\node at (8,-33) {direct};\node at (44,-33) {single};\node at (80,-33) {fork};\node at (118,-33) {chain};
\end{tikzpicture}}{The four kinds of steps. Black labels are new, white ones are old and will be replaced, and a line means that the old label blocks the new one.}

Each step gets a weight. A step with $m$ new labels has the factor $d^{-m}$ in addition to the number given below. For a label $u$ let $s_j=s_j(u)$ be the mass of its neighbours in row $j$; so $\sum_js_j\le1$.

\lead{Bounds from below.} Fix $X$, a member of $\mathcal F$ that agrees with $X_0$ on $D$. For a finished row $k$ let $\ell_k$ be the mass of its blocked labels; put $\ell_k=0$ for $k\in D$, and $L=\sum_k\ell_k$. Let $h(u)=1$ if some unfinished row blocks $u$, otherwise $h(u)=0$. Let $c(u)=\sum_{k\in\beta(u)}\ell_k$. By (G.1), $\int h\le r$ and $\int c\le L$. We write $\int_D$ and $\int_{D^c}$ for the parts of these integrals over the labels in unfinished and in finished rows. So $\int_D1=2r$. A blocked label has $b\ge1$, hence $L\le\int_{D^c}b$.

\emph{First rule.} Direct steps have weight $1$. Their total weight is at least $\int_D(1-b)\ge2r-n$.

\emph{Second rule.} Direct steps have weight $2$ and singles weight $1$. The steps with the new label $u$ in the root have total weight at least $2-b(u)-h(u)-c(u)$, apart from the factor $1/d$ for~$u$. This is clear if $u$ is free, if $h(u)=1$, or if $b(u)\ge2$. If $\beta(u)=\{j\}$ with $j\notin D$, then the labels $y$ have mass at least $2-\ell_j-s_j\ge1-\ell_j$. So the total weight is at least
\[
4r-\int_Db-\int_Dh-\int_Dc\ \ge\ 4r-\int_Db-r-L\ \ge\ 3r-\int b\ \ge\ 3r-n .
\]

\emph{Third rule.} The weights are $3$ for a direct step, $1+\frac1{2-s_j}$ for a single, $\frac2{2-s_j-s_k}$ for a fork, and $1$ for a chain. For a finished row $j$ let
\[
\omega_j=\int_{\text{row }j}\bigl(h(y)+b(y)-[\,b(y)\ge1\,]\bigr)dy,\qquad \kappa_j=\int_{\text{row }j}c(y)\,dy,
\]
and put $\omega_j=\kappa_j=0$ for $j\in D$. We claim that the steps with the new label $u$ in the root have total weight at least
\begin{equation}\tag{G.2}
3-b(u)-2h(u)-c(u)-\sum_{j\in\beta(u)}(\omega_j+\kappa_j),
\end{equation}
again apart from the factor $1/d$ for $u$. This is clear if $u$ is free, if $h(u)=1$, or if $b(u)\ge3$. The other two cases are as follows.

\emph{Two blockers $j,k\notin D$.} Put $s=s_j+s_k\le1$ and $\ell=\ell_j+\ell_k$. We show that the forks have weight at least $1-\ell$. We may assume $\ell<1$. The free labels of row $j$ that are not adjacent to $u$ have a mass $x$, those of row $k$ a mass $x'$, and we may assume $x\le x'\le2$. Then $x+x'\ge P:=4-s-\ell\ge2$. The pairs $(y,z)$ that are not adjacent have mass at least $x(x'-1)\ge(P-x')(x'-1)$. This is concave in $x'$ and $\frac P2\le x'\le2$. At the two ends it is $\frac P4(P-2)$ and $P-2$, and both are at least $\frac12(P-2)$. Finally $P-2=2-s-\ell\ge(2-s)(1-\ell)$. After multiplication by $\frac2{2-s}$ we get at least $1-\ell$.

\emph{One blocker $j\notin D$.} The singles with the weight $\frac1{2-s_j}$ alone give at least $\frac{2-\ell_j-s_j}{2-s_j}\ge1-\ell_j$. We show that singles with weight $1$ and chains together give at least $1-\omega_j-\kappa_j$. The labels $y$ of row $j$ that are not adjacent to $u$ have mass $2-s_j$. A free one counts $1$ as a single. If $y$ is blocked by an unfinished row or by at least two rows, it counts $0$, but its contribution to $\omega_j$ is at least $1$. Otherwise $\beta(y)=\{k\}$ with $k\notin D$, and the labels $z$ have mass at least $2-\ell_k-s_k(u)-s_k(y)\ge1-c(y)-s_k(u)$. So the sum over $y$ is at least
\[
2-s_j-\omega_j-\kappa_j-\int_{\text{row }j}\sum_{k\in\beta(y)}s_k(u)\,dy\ \ge\ 2-s_j-\omega_j-\kappa_j-\sum_{k\ne j}s_k(u)\ \ge\ 1-\omega_j-\kappa_j,
\]
by the argument for (G.1). This proves (G.2).

Now integrate (G.2) over the labels in $D$. By (G.1) the last sum contributes at most $\sum_j(\omega_j+\kappa_j)$. Here $\sum_j\kappa_j=\int_{D^c}c$ and $\sum_j\omega_j=\int_{D^c}h+\int_{D^c}b-L$. So the total weight of all steps from $X$ is at least
\[
6r-\int b-2\int h-\int c+L\ \ge\ 6r-n-2r-L+L\ =\ 4r-n .
\]

\lead{Bounds from above.} Now we add over all $X$ that agree with $X_0$ on $D$. A step with the root $i$ leads to some $Z\in\mathcal F$ that agrees with $X_0$ on $D\setminus i$. We fix $i$ and $Z$ and count the steps that lead there. The new label is $u=Z_i$, and the old label of row $i$ was that of $X_0$. There is at most one direct step. For a single, the old label of the helper is a neighbour of $u$, and it determines the step. For a fork, the two old labels of the helpers are neighbours of $u$ in different rows. For a chain, the old label of row $j$ is a neighbour of $u$, and the old label of row $k$ is a neighbour of $y=Z_j$. The factors $d^{-m}$ turn these numbers into masses, with one factor $1/d$ left for $u$. So $d$ times the total weight of the steps to $Z$ is at most $1$ in the first rule and $2+1$ in the second. In the third rule it is at most
\[
3+1+1+\sum_j\frac{s_j}{2-s_j}+\sum_{j\ne k}\frac{s_js_k}{2-s_j-s_k}\ \le\ 5+\frac{19}{16}=\frac{99}{16},
\]
where the last sum is over ordered pairs. To see this, use $\frac1{2-a}\le\frac{1+a}2$ for $0\le a\le1$. With $S=\sum s_j\le1$, $q=\sum s_j^2$ and $t=\sum s_j^3$ the last sum is at most
\[
\tfrac12\sum_{j\ne k}s_js_k(1+s_j+s_k)=\tfrac12(S^2-q)+Sq-t\ \le\ \tfrac12+\tfrac12q-t .
\]
It remains to see that $\frac a{2-a}+\frac{a^2}2-a^3\le\frac{11}{16}a$ for $0\le a\le1$. This holds because
\[
(2-a)\bigl(\tfrac{11}{16}-\tfrac a2+a^2\bigr)-1=(1-a)\bigl(a-\tfrac12\bigr)^2+\tfrac12\bigl(a-\tfrac7{16}\bigr)^2+\tfrac{15}{512}>0 .
\]
The bounds from below and from above together give Lemma~G.1.\pmark

\subsection*{G.2\quad Counting agreements}

For $X\in\mathcal F$ let $A_r(X)$ be the number of pairs $(D,Y)$ of a set $D$ of $r$ rows and a $Y\in\mathcal F$ that agrees with $X$ on $D$. So $A_n(X)=1$.

\lem{G.2}{agree_ge}
Let $n=24m$. Every $X\in\mathcal F$ satisfies
\[
A_{6m}(X)\ \ge\ a_m:=d^{18m}\Bigl(\frac{64}{99}\Bigr)^{6m}2^{8m}\,\frac{(6m)!\,(8m)!\,(12m)!}{(18m)!\,(4m)!^2}.
\]\upr

\pf Add the inequalities of Lemma~G.1 over all $D$ with $r$ rows. Every set of $r-1$ rows arises from $n-r+1$ sets $D$. So, with $A'=(n-r+1)A_{r-1}$,
\[
(2r-n)\,d\,A_r\le A',\qquad (3r-n)\,d\,A_r\le3A',\qquad (4r-n)\,d\,A_r\le\tfrac{99}{16}A'.
\]
Go down from $r=n$. Use the first inequality for $r>16m$, the second for $16m\ge r>12m$ and the third for $12m\ge r>6m$. The products of the factors on the left, without $d$ and after division by $3$ and $\frac{99}{16}$, are
\[
2^{8m}\frac{(12m)!}{(4m)!},\qquad \frac{(8m)!}{(4m)!},\qquad \Bigl(\frac{64}{99}\Bigr)^{6m}(6m)! ,
\]
and the factors $n-r+1$ have the product $(18m)!$.\pmark

\subsection*{G.3\quad A search for marked labels}

Let $P$ be a set of \emph{marked} labels.

\lem{G.3}{search}
For every $X\in\mathcal F$ there are a $Y\in\mathcal F$, a set $S$ of rows and a set $A\subseteq P$ with the following properties. Let $R$ be the set of the rows whose label in $Y$ is not marked.\\
\textup{(a)} $Y$ agrees with $X$ on $R$, and $R\subseteq S$.\\
\textup{(b)} A row whose label in $Y$ has a neighbour in $A$ lies in $S\setminus R$. Every row of $S\setminus R$ has a label in $Y$ with exactly one neighbour in $A$. Every element of $A$ has a neighbour in $Y$.\\
\textup{(c)} Every marked label in the rows of $S$ has a neighbour in $A$ or among the labels of $Y$ in $S$.\upr

This is a form of the alternating tree argument of Haxell and of Aharoni and Berger \cite{AB}. If $R$ is empty, the lemma holds with $S=A=\emptyset$.

\pf Consider the $Y\in\mathcal F$ that agree with $X$ in all rows where the label of $Y$ is not marked; $X$ is one of them. Let $R$ be a smallest set of unmarked rows of such a $Y$, and let $\mathcal H_0$ be the set of those $Y$ whose set of unmarked rows is $R$. We look at triples $(S,A,\mathcal H)$ with $R\subseteq S$, $A\subseteq P$ and $\emptyset\ne\mathcal H\subseteq\mathcal H_0$ such that all $Y\in\mathcal H$ have the same labels in $S$, all satisfy (b), and
\begin{itemize}
\item[$(*)$] whenever $Y\in\mathcal H$ and $v$ is a marked label that is free for $Y$ and has no neighbour in $A$, then its row is not in $S$, and writing $v$ into $Y$ gives an element of $\mathcal H$ again.
\end{itemize}
The triple $(R,\emptyset,\mathcal H_0)$ is one: writing $v$ into a row of $R$ would make the set of unmarked rows smaller. Take a triple with $|S|$ as large as possible, and any $Y\in\mathcal H$. We claim (c).

Suppose that a marked label $a$ in a row of $S$ has no neighbour in $A$ or among the common labels in $S$. Choose $Z\in\mathcal H$ such that $a$ has as few neighbours in $Z$ as possible, and let $Q$ be the set of their rows. By $(*)$, $Q$ is not empty, and it is disjoint from $S$. Let $\mathcal H'$ be the set of all $Y\in\mathcal H$ that agree with $Z$ on $Q$ and in which the neighbours of $a$ lie exactly in the rows of $Q$. Then $(S\cup Q,A\cup\{a\},\mathcal H')$ is a larger triple. Property (b) holds, because the labels of $Y$ in $Q$ have no neighbour in $A$. For $(*)$ let $v$ be marked, free for $Y\in\mathcal H'$ and without a neighbour in $A\cup\{a\}$. Its row is not in $S$, and writing $v$ gives $Y'\in\mathcal H$. As $v$ is not adjacent to $a$, the neighbours of $a$ in $Y'$ lie in the rows of $Q$ other than that of $v$. By the choice of $Z$, the row of $v$ is not in $Q$. So $Y'\in\mathcal H'$. This contradicts the choice of $S$.\pmark

\subsection*{G.4\quad Random marks}

Let $k\ge11$. Mark every label independently with probability $p=1-e^{-k/(2d)}$; then $2dp\le k$. Let $0<\delta<1$. A \emph{stage} with the parameters $k$ and $\delta$ starts with some $X\in\mathcal F$ that does not depend on these marks. It \emph{succeeds} if there is a $Y\in\mathcal F$ that agrees with $X$ in all rows where the label of $Y$ is not marked, and there are at most $\delta n$ such rows.

\lem{G.4}{bad_le}
A stage fails with probability at most $e^{nE}$, where
\[
E=-\frac{k\delta}2+(1-\delta)\log\frac{k^2}2+\delta\log\frac{51}{50}+1+\frac1k .
\]\upr

\pf Suppose that it fails, and take $Y,R,S,A$ from Lemma~G.3. Then $|R|>\delta n$. Let $B$ be the set of the labels of $Y$ in $S\setminus R$, and $b=|B|$. Let $f$ map every element of $A$ to the set of its neighbours in $Y$, and every other label to the empty set. By (b) the sets $f(a)$ with $a\in A$ are nonempty and form a partition of $B$; so $|A|\le b$. Labels in $A$ have neighbours in $Y$ and labels in $B$ do not, so $A$ and $B$ are disjoint. The $|A|+b$ labels of $A\cup B$ are marked. The rows of $S$ have $2d(|R|+b)$ labels, and at most $d(|R|+b+|A|)\le d(|R|+2b)$ of them have a neighbour in $A$ or among the labels of $Y$ in $S$. So at least $d|R|$ labels in $S$ have none. By (c) they are not marked. None of them is in $A\cup B$, since labels in $A$ have neighbours in $B$ and conversely.

All these sets are determined by $R$ and $f$, since $Y=X$ on $R$. So for given $R$ and $f$ the probability is at most $p^{|A|+b}(1-p)^{d|R|}=p^{|A|+b}e^{-k|R|/2}$. We add over all pairs $(R,f)$ that arise in this way from some set of marks. For these, $B$ consists of $b$ labels in $b$ different rows outside $R$, and $|R|>\delta n$. Put $\lambda=k^2/102\ge1$. As $|R|\ge\delta n$ and $b\le n-|R|\le(1-\delta)n$,
\[
e^{-k|R|/2}\ \le\ e^{-k\delta n/2}\,50^{|R|-\delta n}\,\lambda^{(1-\delta)n-b}.
\]
For given $f$ the set $R$ avoids the $b$ rows of $B$, so the sum of $50^{|R|}$ is at most $51^{n-b}$. Since $51\lambda=k^2/2$, the sum of all bounds is at most
\[
e^{-k\delta n/2}\,50^{-\delta n}\lambda^{(1-\delta)n}\,51^n\sum_fp^{|A|+b}\Bigl(\frac2{k^2}\Bigr)^b .
\]
Here $f$ maps every label $v$ to a subset of its at most $d$ neighbours, $A$ is the set of labels with $f(v)\ne\emptyset$, and $b=\sum_v|f(v)|$. We may let $f$ run over all functions of this kind, since the additional terms are not negative. Then the last sum is a product over the $2dn$ labels, and it is at most
\[
\Bigl(1+p\Bigl[\Bigl(1+\frac{2p}{k^2}\Bigr)^d-1\Bigr]\Bigr)^{2dn}\le\exp\bigl(2dnp\,(e^{2dp/k^2}-1)\bigr)\le\exp\bigl(nk(e^{1/k}-1)\bigr)\le e^{n(1+1/k)} .
\]
Finally $\lambda^{1-\delta}\,51\cdot50^{-\delta}=(k^2/2)^{1-\delta}(51/50)^\delta$.\pmark

\subsection*{G.5\quad All stages}

For $j=0,1,2,\dots$ let
\[
\delta_j=\frac1{12\cdot3^j},\qquad z_0=10.53,\quad z_j=3j+10.75\ (j\ge1),\qquad k_j=\frac{2z_j}{\delta_j}=24\cdot3^jz_j ,
\]
and let $E_j$ be the exponent $E$ for $\delta_j$ and $k_j$. Then $E_j\le-(j+1)/250$. For $j=0$ and $j=1$ the values are about $-0.017$ and $-0.010$. For $j\ge2$ we have $\log(k_j^2/2)\le z_j-1.03-(j-2)/250$: for $j=2$ this is $15.694\ldots<15.72$, and from $j$ to $j+1$ the left side grows by $2\log\bigl(3(1+3/z_j)\bigr)<2.56$ and the right side by more than $2.99$. The other terms are $\delta_j\log\frac{51}{50}+1+1/k_j<1.002$.

Now let $n\ge500$. Then stage $j$ fails with probability at most $e^{-2(j+1)}\le4^{-(j+1)}$. Fix a large number $J$ and run the stages $j=J-1,\dots,1,0$ with independent marks. The first starts with any element of $\mathcal F$, each later one with the result of the one before. If a stage succeeds, its result is a $Y$ as above, chosen by a fixed rule from $X$ and the marks of this stage; if it fails, its result is $X$. So the start of a stage depends only on the marks of the stages before it, and Lemma~G.4 applies. All succeed with probability at least $1-\sum_j4^{-(j+1)}\ge\frac23$.

Give every label the \emph{score} $w(v)=11^{-\sigma(v)}$, where $\sigma(v)$ is the least $j$ such that $v$ was marked in stage $j$, or $J$ if there is none. So the scores are $1$ at the start, and every stage sets the scores of the marked labels to $1$ and divides the others by $11$. If a stage succeeds, the product of the scores of the current transversal loses at most a factor $11^{\delta_jn}$: a marked label has the score $1$ afterwards, and the at most $\delta_jn$ rows without a mark keep their labels, whose scores are divided by $11$. As $\sum_j\delta_j=\frac18$, the final transversal $X$ satisfies $\prod_iw(X_i)\ge11^{-n/8}$, if all stages succeed.

\Needspace{9\baselineskip}
\lem{G.5}{iterate, half_le}
Let $n=24m\ge500$. Then
\[
\tfrac12a_m\ \le\ 11^{n/8}\,|\mathcal F|\,\binom n{6m}\Bigl(\frac{193.3}d\Bigr)^{6m}.
\]\upr

\pf Let $\Psi=\sum_{Y\in\mathcal F}\sum_{|D|=6m}\prod_{i\in D}w(Y_i)$. If all stages succeed, keep only the pairs in which $Y$ agrees with $X$ on $D$. All scores are at most $1$, so $\Psi\ge A_{6m}(X)\prod_iw(X_i)\ge a_m11^{-n/8}$ by Lemma~G.2. Hence the mean of $\Psi$ is at least $\frac23a_m11^{-n/8}$.

The scores of different labels are independent. Stage $j$ marks $v$ with probability at most $k_j/(2d)$, so
\[
\mathbb E\,w(v)\ \le\ 11^{-J}+\frac1d\sum_{j\ge0}\frac{k_j}{2\cdot11^j}=11^{-J}+\frac{12}d\Bigl(10.53+\sum_{j\ge1}(3j+10.75)\Bigl(\frac3{11}\Bigr)^j\Bigr)=11^{-J}+\frac{193.2975}d .
\]
For large $J$ this is at most $193.3/d$. So the mean of $\Psi$ is at most $|\mathcal F|\binom n{6m}(193.3/d)^{6m}$.\pmark

\subsection*{G.6\quad The end of the proof}

Let $n=24m\ge500$. Insert $a_m$ into Lemma~G.5 and use $\binom{24m}{6m}(6m)!\,(18m)!=(24m)!$. This gives
\[
d^{24m}\Bigl(\frac{64}{99}\Bigr)^{6m}2^{8m}\,(6m)!^2\,(8m)!\,(12m)!\ \le\ 2\cdot11^{3m}\cdot193.3^{6m}\,(24m)!\,(4m)!^2\,|\mathcal F| .
\]
Use $(k/e)^k\le k!\le ek\,(k/e)^k$ for every factorial. The powers of $m/e$ cancel, and we get
\[
\Bigl(\frac d{10}\Bigr)^{24m}\theta^m\ \le\ 768\,e^3m^3\,|\mathcal F|,\qquad
\theta=\frac{10^{24}\,(64/99)^6\,2^8\,6^{12}\,8^8\,12^{12}}{11^3\cdot193.3^6\cdot24^{24}\cdot4^8}=1.0025\ldots
\]

It remains to remove the error factor. Now let $n\ge1$ be arbitrary, and suppose that $|\mathcal F|<(d/10)^n$. Take $24s$ disjoint copies of $G$ and the family of all choices of one element of $\mathcal F$ in every copy. This family is closed. It has $24sn$ rows and $|\mathcal F|^{24s}<(d/10)^{24sn}$ elements. The last inequality with $m=sn$ gives $\theta^{sn}\le768\,e^3(sn)^3$ for all large $s$. This is false, since $\theta>1$.\pmark

The same proof gives the constant $9.99895$ in place of $10$.

\references
\bibentry{AB}{R.~Aharoni and E.~Berger, \href{https://doi.org/10.1090/S0002-9947-06-03833-5}{\emph{The intersection of a matroid and a simplicial complex}}, Trans.\ Amer.\ Math.\ Soc. \textbf{358} (2006), 4895--4917.}
\bibentry{AO}{N.~Anari and S.~Oveis Gharan, \emph{A generalization of permanent inequalities and applications in counting and optimization}, \href{https://arxiv.org/abs/1702.02937}{arXiv:1702.02937}, 2017.}
\bibentry{AT}{N.~Alon and M.~Tarsi, \href{https://doi.org/10.1007/BF01204715}{\emph{Colorings and orientations of graphs}}, Combinatorica \textbf{12} (1992), 125--134.}
\bibentry{BKO}{P.~Buys, R.~J.~Kang and K.~Ozeki, \emph{Reconfiguration of independent transversals}, Random Structures Algorithms \textbf{67} (2025), e70025, \href{https://doi.org/10.1002/rsa.70025}{doi:10.1002/rsa.70025}; \href{https://arxiv.org/abs/2407.04367}{arXiv:2407.04367}.}
\bibentry{BW}{BeiningWu, notes 2903030, 2903033 and 2903175 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 19~December 2026.}
\bibentry{CHKW}{W.~Cames van Batenburg, P.~Haxell, R.~J.~Kang and R.~Wdowinski, \emph{Supersaturation and reconfiguration diameter of independent transversals}, \href{https://arxiv.org/abs/2611.21966}{arXiv:2611.21966}, 2026.}
\bibentry{CK}{B.~Cuckler and J.~Kahn, \href{https://doi.org/10.1007/s00493-009-2360-2}{\emph{Hamiltonian cycles in Dirac graphs}}, Combinatorica \textbf{29} (2009), 299--326.}
\bibentry{CL}{Cameron-Lyons, notes 2918993 and 2919008 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 20~December 2026.}
\bibentry{CN}{P.~Csikv\'ari and Z.~L.~Nagy, \emph{The density Tur\'an problem}, \href{https://arxiv.org/abs/1407.7873}{arXiv:1407.7873}; Combin.\ Probab.\ Comput. \textbf{21} (2012), 531--553.}
\bibentry{Cs}{P.~Csikv\'ari, \emph{Matchings in vertex-transitive bipartite graphs}, \href{https://arxiv.org/abs/1407.5409}{arXiv:1407.5409}, 2014.}
\bibentry{CSV}{R.~Cominetti, J.~A.~Soto and J.~Vaisman, \emph{On the rate of convergence of Krasnosel'ski\u{\i}--Mann iterations and their connection with sums of Bernoullis}, \href{https://arxiv.org/abs/1206.4195}{arXiv:1206.4195}; Israel J.\ Math.\ \textbf{199} (2014), 757--772.}
\bibentry{CR}{Sinity, \emph{Clear rows: a counting conjecture for independent transversals}, 2026, \href{https://github.com/Sinity/independent-transversals/blob/master/paper/clear-rows.pdf}{paper and code}; \href{https://hexagonmath.org/2612.06839}{Hexagon 2612.06839}.}
\bibentry{CsL}{P.~Csikv\'ari, \href{https://doi.org/10.4171/jems/706}{\emph{Lower matching conjecture, and a new proof of Schrijver's and Gurvits's theorems}}, J.\ Eur.\ Math.\ Soc. \textbf{19} (2017), 1811--1844; \href{https://arxiv.org/abs/1406.0766}{arXiv:1406.0766}.}
\bibentry{FS}{H.~Fleischner and M.~Stiebitz, \href{https://doi.org/10.1016/0012-365X(92)90588-7}{\emph{A solution to a colouring problem of P.~Erd\H{o}s}}, Discrete Math. \textbf{101} (1992), 39--48.}
\bibentry{GH}{A.~Graf and P.~Haxell, \emph{Finding independent transversals efficiently}, \href{https://arxiv.org/abs/1811.02687}{arXiv:1811.02687}, 2020.}
\bibentry{Go}{C.~D.~Godsil, \href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v2i1r8}{\emph{Algebraic matching theory}}, Electronic Journal of Combinatorics \textbf{2} (1995), R8.}
\bibentry{GS}{S.~Glock and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2022.01.004}{\emph{An average degree condition for independent transversals}}, J.\ Combin.\ Theory Ser.~B \textbf{154} (2022), 370--391; \href{https://arxiv.org/abs/2003.01683}{arXiv:2003.01683}.}
\bibentry{Gu}{L.~Gurvits, \emph{Unleashing the power of Schrijver's permanental inequality with the help of the Bethe approximation}, \href{https://arxiv.org/abs/1106.2844}{arXiv:1106.2844}, 2011.}
\bibentry{H01}{P.~Haxell, \href{https://doi.org/10.1017/S0963548301004758}{\emph{A note on vertex list colouring}}, Combin.\ Probab.\ Comput. \textbf{10} (2001), 345--347.}
\bibentry{HS}{D.~G.~Harris and A.~Srinivasan, \emph{Algorithmic and enumerative aspects of the Moser--Tardos distribution}, ACM Trans.\ Algorithms \textbf{13} (2017), no.~3, 33; numbers as in \href{https://arxiv.org/abs/1507.02674}{arXiv:1507.02674v4}.}
\bibentry{HWc}{P.~Haxell and R.~Wdowinski, \emph{Constructing graphs with no independent transversals}, \href{https://arxiv.org/abs/2309.12150}{arXiv:2309.12150v2}, 2026.}
\bibentry{He}{K.~He, L.~Li, X.~Liu, Y.~Wang and M.~Xia, \emph{Variable version Lov\'asz local lemma: beyond Shearer's bound}, \href{https://arxiv.org/abs/1709.05143}{arXiv:1709.05143}, 2017.}
\bibentry{Hj}{hjamet, note 2885512 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 19~December 2026.}
\bibentry{HL}{O.~J.~Heilmann and E.~H.~Lieb, \href{https://doi.org/10.1007/BF01877590}{\emph{Theory of monomer-dimer systems}}, Comm.\ Math.\ Phys.\ \textbf{25} (1972), 190--232. Cited after \cite{Cs,Go}.}
\bibentry{Ho}{W.~Hoeffding, \href{https://doi.org/10.1214/aoms/1177728178}{\emph{On the distribution of the number of successes in independent trials}}, Ann.\ Math.\ Statist.\ \textbf{27} (1956), 713--721. Cited after \cite{CSV}.}
\bibentry{KK}{R.~J.~Kang and T.~Kelly, \href{https://doi.org/10.1002/rsa.21051}{\emph{Colorings, transversals, and local sparsity}}, Random Structures Algorithms \textbf{61} (2022), 173--192; \href{https://arxiv.org/abs/2003.05233}{arXiv:2003.05233}.}
\bibentry{LaS}{M.~Laurent and A.~Schrijver, \href{https://doi.org/10.4169/000298910X523380}{\emph{On Leonid Gurvits's proof for permanents}}, Amer.\ Math.\ Monthly \textbf{117} (2010), 903--911.}
\bibentry{Le}{M.~Lelarge, \href{https://doi.org/10.1137/1.9781611974782.146}{\emph{Counting matchings in irregular bipartite graphs and random lifts}}, Proc.\ 28th ACM--SIAM Symposium on Discrete Algorithms, 2017, 2230--2237; \href{https://arxiv.org/abs/1507.04739}{arXiv:1507.04739}.}
\bibentry{LS}{P.-S.~Loh and B.~Sudakov, \href{https://doi.org/10.1016/j.jctb.2007.02.003}{\emph{Independent transversals in locally sparse graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{97} (2007), 904--918; \href{https://arxiv.org/abs/0706.2124}{arXiv:0706.2124}.}
\bibentry{LTS}{Left to Solve, \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Independent transversals: count at twice the maximum degree}, problem statement and Lean formalization, 2026.}
\bibentry{ML}{The Lean community, \href{https://github.com/leanprover-community/mathlib4}{\emph{Mathlib}}; L.~de Moura and S.~Ullrich, \href{https://doi.org/10.1007/978-3-030-79876-5_37}{\emph{The Lean~4 theorem prover and programming language}}, CADE~28, LNCS, Springer, 2021, 625--635.}
\bibentry{OAI}{OpenAI, \href{https://github.com/openai/math/tree/main/preprints/Integral-and-fractional-expectation-thresholds-are-equivalent-September-23-2026}{\emph{Integral and fractional expectation thresholds are equivalent}}, preprint, 2026, §1.2.}
\bibentry{Ra}{A.~A.~Razborov, \href{https://doi.org/10.2178/jsl/1203350785}{\emph{Flag algebras}}, J.\ Symb.\ Log. \textbf{72} (2007), 1239--1282.}
\bibentry{Sch}{A.~Schrijver, \href{https://doi.org/10.1006/jctb.1997.1798}{\emph{Counting 1-factors in regular bipartite graphs}}, J.\ Combin.\ Theory Ser.~B \textbf{72} (1998), 122--135. Cited after \cite{Gu}.}
\bibentry{SPa}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/275}{pull request \#275} (merged; \lean{PROGRESS.md}, \lean{DENSE_CLUSTER.md} and \lean{all-cactus}), 2026.}
\bibentry{SPb}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/288}{pull request \#288} (merged; folders named in the text), 2026.}
\bibentry{SPc}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/296}{pull request \#296} (open; \lean{apex-forest-bound} and \lean{seven-rank-cycle-disconnected}), 2026.}
\bibentry{SPd}{science-prince, open-math-agents, \href{https://github.com/lefttosolve2/open-math-agents/pull/330665}{pull request \#330665} (merged; conditional Lean proof with hypotheses H1 and H2), 2026.}
\bibentry{SPe}{science-prince, ai-math-research-2026, folder \href{https://github.com/science-prince/ai-math-research-2026/tree/main/research/independent-transversals}{\lean{research/independent-transversals}} (notes of 21~December, named in the text without the date), 2026.}
\bibentry{SR}{Sinity, \emph{Counting independent transversals: maximum degree two, or at most seven rows}, 2026, \href{https://github.com/Sinity/independent-transversals/blob/master/paper/degree-two-or-seven-rows.pdf}{paper and code}; \href{https://hexagonmath.org/2612.06302}{Hexagon 2612.06302}.}
\bibentry{TZ}{Y.~Tang and Y.~Zhao, \href{https://doi.org/10.1017/fms.2026.10314}{\emph{Number of independent transversals in multipartite graphs}}, Forum Math.\ Sigma \textbf{14} (2026), e157; \href{https://arxiv.org/abs/2504.03950}{arXiv:2504.03950}.}
\bibentry{TZb}{Y.~Tang and Y.~Zhao, \emph{Factors of independent transversals in locally sparse multipartite graphs}, \href{https://arxiv.org/abs/2612.33973}{arXiv:2612.33973}, 2026.}
\bibentry{UC}{Sinity, \emph{Independent transversals under a union condition}, 2026, \href{https://github.com/Sinity/independent-transversals/blob/master/paper/union-transversals.pdf}{paper and code}; \href{https://hexagonmath.org/2612.06339}{Hexagon 2612.06339}.}
\bibentry{W}{R.~Wdowinski, \emph{Tight constructions for reconfigurations of independent transversals}, \href{https://arxiv.org/abs/2604.21576}{arXiv:2604.21576}, 2026.}
\bibentry{WW}{I.~M.~Wanless and D.~R.~Wood, \href{https://doi.org/10.1137/21M1421015}{\emph{A general framework for hypergraph coloring}}, SIAM J.\ Discrete Math. \textbf{36} (2022), 1663--1677; \href{https://arxiv.org/abs/2008.00775}{arXiv:2008.00775}.}
\provenance{Sinity directed the project. The mathematics, the Lean formalization, the
computations and this text were produced by AI systems working as coordinated
agents: OpenAI Codex (GPT-6.3 Astra) developed most proofs of the earlier versions, the Python checkers
and the uniform-count formalization; Anthropic Claude Fable~5.2 contributed
exploration, critical review and the merging argument; Anthropic Claude Opus agents wrote further proofs, Lean code and this paper. No human mathematical review has taken place.
Table~1.1 says for each theorem what it rests on. Code is released under Apache-2.0 and this paper
under CC~BY~4.0.}
\vspace{6pt}
{\small\sffamily\color{muted}\textbf{MSC 2020:} 05C69 (primary); 05C35, 05C30, 05D40, 68V15, 68V05.\quad
\textbf{Keywords:} independent transversal, counting, maximum degree, reconfiguration, Lean, computer-assisted proof.\par}
\end{document}